\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{url}
\hypersetup{pdftitle={Rare Distances in Finite Planar Point Sets and Erd\H{o}s Problem \#132},
 pdfauthor={Jiacheng Shi},pdfsubject={Distance multiplicities and Erdos problem 132},
 pdfkeywords={discrete geometry, rare distances, diameter graphs, Lean 4}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N}
\newcommand{\CC}{\mathbb C}
\newcommand{\TT}{\mathbb T}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\ind}{\mathbf 1}

\newcommand{\nn}[1]{\lVert#1\rVert}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\mcode}[1]{\texttt{\detokenize{#1}}}

\newcommand{\DD}{\mathcal D}
\newcommand{\FF}{\mathcal F}

\newcommand{\MM}{\mathcal M}

\newcommand{\ang}{\angle}
\numberwithin{equation}{section}
\title[Rare distances and Erd\H{o}s problem \#132]{Rare distances in finite planar point sets\\ and Erd\H{o}s problem \#132}
\author{Jiacheng Shi}
\thanks{Copyright 2026 Jiacheng Shi. This manuscript is licensed under CC BY 4.0.}
\date{December 13, 2026}
\begin{document}
\begin{abstract}
Call a distance \emph{rare} in a set of $n$ points if it occurs between
at least one and at most $n$ unordered pairs of distinct points.
We prove the first assertion of Erd\H{o}s problem \#132. Every set
of $n\ge5$ points in the Euclidean plane determines at least two rare
distances, and the threshold is sharp.
The proof assumes that only the diameter is rare and first excludes
cycles in the diameter graph. For the resulting forest we count pairs
at the second and third largest distances together. Comparing the
two successive gaps between the three largest distances leads to
two configurations, one containing a path of four diameter edges
and the other consisting of three disjoint diameters with a common
circle through one endpoint of each. Both are impossible.
We also prove that the minimum number of rare distances tends to
infinity with $n$. This second assertion follows from incidence bounds
for distance sets on convex chains. Both proofs have been formalized
in Lean~4.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{sec:intro}
For a finite set $X\subset\RR^2$ write $xy=\nn{x-y}$ and let $\DD(X)$
be the set of positive distances determined by $X$. For $d>0$ put
\[
 M_X(d)=\#\bigl\{\{x,y\}\subseteq X:xy=d\bigr\}.
\]
Following the terminology of the problem, call $d$ \emph{rare} in $X$ if
$1\le M_X(d)\le |X|$. Write
\[
 \rho(X)=\#\{d\in\DD(X):M_X(d)\le |X|\},\qquad
 f(n)=\min_{\substack{X\subset\RR^2\\|X|=n}}\rho(X).
\]
For $|X|\ge2$ the diameter is rare by the theorem of Hopf and Pannwitz~\cite{hp}.
Erd\H{o}s~\cite{erdos84} conjectured that there must be a second
rare distance as soon as there are five points. Our main result proves
this conjecture.

\begin{theorem}\label{th:finite}
Every set of $n\ge5$ points in the Euclidean plane determines a positive
distance smaller than its diameter which occurs between at most $n$
unordered pairs. In particular, $f(n)\ge2$ for every $n\ge5$.
\end{theorem}

The threshold cannot be lowered. Two unit equilateral triangles on
opposite sides of a common edge give four points with five distances
equal to $1$ and one equal to $\sqrt3$. Already for five points the
bound can be attained, as the regular pentagon shows.

The second question of Erd\H{o}s and Pach~\cite{ep,problem} concerns
the behaviour of $f$ at infinity. We prove the following assertion.

\begin{theorem}\label{th:growth}
For every positive integer $k$ there is an $N(k)$ such that every
planar set of at least $N(k)$ points determines at least $k$ rare
distances. Equivalently,
\[
                           \lim_{n\to\infty} f(n)=+\infty .
\]
\end{theorem}

These are the two assertions of Erd\H{o}s problem~\#132~\cite{problem}.
Theorem~\ref{th:growth} gives Theorem~\ref{th:finite} for sufficiently
large $n$. The proof of Theorem~\ref{th:finite} given here is independent
of any asymptotic estimate.

\subsection{Previous work}
Erd\H{o}s and Fishburn~\cite{ef} established the assertion for $n=5,6$.
Clemen, Dumitrescu and Liu~\cite[Theorems 1.2 and 1.3]{cdl}
proved it for sets in convex position and for sets satisfying certain
bounds on the sizes of the first two convex layers. Their
Proposition~1.5 exhibits the difficulty with choosing a second
distance in advance. The minimum and the second largest distance
can \emph{both} have multiplicity greater than $n$.
Jones~\cite{jones} gave a further sufficient condition involving the
convex layers and studied the smaller of these two multiplicities.
For proofs and computations concerning small values of $n$, see
also~\cite{marchetto,beller,tarlowski,wang}. The argument for diameters
with a common endpoint owes its starting point to~\cite{common}.
Kawane~\cite{kawane} has also studied this case.

A difficulty with a proposed energy argument for the finite
assertion~\cite{thanh} is that the sum of squares of the multiplicities
of distances from the convex hull vertices to the interior points need
not be $O(n^{5/2})$. Take two concentric regular $m$-gons of radii
$1$ and $1/3$, where $m\ge4$. By rotational symmetry the $m^2$ pairs
joining the two polygons determine at most $m$ distances. The sum in
question is therefore at least $m^3=n^3/8$ by Cauchy--Schwarz.

Gupta~\cite{gupta} developed an argument for two rare distances
when $n$ is sufficiently large. An explicit sufficient condition
$n\ge10^{19}$ has been proposed in~\cite{cutoff}. For the second
question, see~\cite{plasma} for the case of strictly convex position.
Our proof of Theorem~\ref{th:growth} builds on Gupta's use of ordered
blocks and rotations with a common centre. We give finite incidence
arguments for the estimates on circles and noncircular conics needed
here. The proof uses no bound for the number of solutions of a unit
equation.

Our Lean proof of Theorem~\ref{th:growth} was made public on
1 December 2026~\cite{shi-dec1}. Although the target R1.H2 on Left to
Solve imposed the additional condition
$\lvert\DD(X)\rvert+2\le\lfloor n/2\rfloor+k$, the original file
proves the unrestricted limit before deducing the special case.
A separate proof of R1.H2 followed later that day~\cite{demirbas}.
Mehta's proof of the limit~\cite{mehta-note} is dated 2 December,
and his Lean formalization~\cite{mehta} appeared on 6 December.
For proposed quantitative lower bounds see~\cite{davis,power}.

Our proof of Theorem~\ref{th:finite} appeared on 13 December 2026
in a Lean formalization of both assertions~\cite{shi-dec13}.
To the best of our knowledge, the 1 December submission gives the
first public proof of the unrestricted limit and the 13 December
submission gives the first public proof of the finite assertion
for all $n\ge5$.

\subsection{The finite argument}
Suppose only the diameter is rare. Let $D>s>t$ be the three largest
distinct distances, once their existence has been established. For
any set of $m$ points of diameter at most $s$ there are at most $m$
pairs at distance $s$. Thus deleting all endpoints of diameters
makes a second application of the diameter theorem possible. It also
removes some pairs at distance $s$, and a main difficulty is to count
these pairs without losing the saving from the deletion.

Our starting point is that a pair of length $D$ and a pair of length
$s$ surviving the deletion must cross. Consequently their endpoints
admit one cyclic order. In this order an edge of length $s$ or $t$
can be located by looking at just the preceding and succeeding
farthest neighbours. The gain from considering the two lengths
together comes from the strict inequality
\[
                       ab+px>pb+ax
\]
when $ab$ and $px$ are crossing diagonals. If $pb=D$ and $ax\ge t$,
then $D+t\ge2s$ forces at least one diagonal to be a diameter.
For the other inequality $D+t<2s$, two consecutive contacts on a
circle of diameter partners are severely restricted instead.

After excluding cycles we exploit the first inequality to reduce to
a tree with three vertices of degree at least two. In the second
case the count forces precisely three isolated diameters. Each of
these diameters has one endpoint at distance $t$ from a single
point, and the cyclic order prescribes two distances $s$ for each
pair of diameters. Section~\ref{sec:finish} shows how these incidence
conditions alone lead to a contradiction.

The proof is computer-assisted. We give the geometric and counting
arguments in the text, with subsidiary cases in the appendices. For
several long case distinctions we state the precise intermediate
conclusions and give the reductions and principal calculations.
The complete proofs, including those case distinctions, are part
of the accompanying Lean development~\cite{artifact}.
Section~\ref{sec:formal} specifies the formal assertions and
Appendix~\ref{app:correspondence} identifies the relevant declarations.

\subsection{Guide to the proof}
For a first reading of the finite argument, the common cyclic order
and the frame inequality in Section~\ref{sec:counting} explain the
split at $D+t=2s$. The conclusions of the two branches are
Propositions~\ref{prop:large} and~\ref{prop:small}.
The final six-point argument in Section~\ref{sec:finish} can be read
on its own. The proof of Theorem~\ref{th:growth} begins in
Section~\ref{sec:divergence} and is independent of these branches.
The first four appendices contain subsidiary arguments for
Theorem~\ref{th:finite}.

\section{Diameter pairs and the order of chords}\label{sec:diameter}
For $A\subseteq X$ write $M_A(d)$ for the multiplicity in $A$, and
abbreviate $M_X$ to $M$. For disjoint $A,A'$ put
$M_{A,A'}(d)=\#\{(a,a')\in A\times A':aa'=d\}$. The \emph{$d$-graph}
has one edge for each pair at distance $d$. Edges are disjoint if they
have no common endpoint. Their segments may cross.

\subsection{Two supporting disks}
We will use the following observation repeatedly. Suppose that $x,y,z$
occur in this order on an arc of angular length less than $\pi$ of
a circle of radius $r$ about $p$. If a closed disk of radius $r'\le r$
about $w\ne p$ contains $x,z$, its interior contains $y$. Indeed, take
$p=0$ and write $y=\alpha x+\beta z$ with $\alpha,\beta>0$.
Strict convexity of the disk gives $\alpha+\beta>1$. Both $2w\cdot x$
and $2w\cdot z$ are at least $\nn w^2+r^2-(r')^2>0$, so the inequality
is strict at $y$. We call this the \emph{arc observation}.
In particular it applies to any three points on the circle whose
pairwise distances are at most $r$. Such points lie on an arc of
angular length at most $\pi/3$.

A point on the boundary of a disk containing a finite set is exposed
in that set, by the tangent line. We will also use the strict inequality
\begin{equation}\label{eq:monge}
       ac+bd>\max\{ab+cd,ad+bc\}
\end{equation}
for the vertices $a,b,c,d$ of a strictly convex quadrilateral in
boundary order. This follows by applying the triangle inequality at
the intersection of the diagonals. In particular disjoint diameters
of a planar set cross.

\begin{lemma}[Hopf--Pannwitz {\cite{hp}}]\label{lem:hp}
If $A$ has diameter at most $r$, where $r>0$, then $M_A(r)\le |A|$.
\end{lemma}
\begin{proof}
If some $p$ has at least three $r$-neighbours, a middle neighbour
on their short arc has no other $r$-neighbour by the arc observation.
Delete it and use induction. Otherwise the degree sum is at most $2|A|$.
\end{proof}

\begin{lemma}\label{lem:two-colour}
If $r>0$ and every distance between $A$ and $A'$ is at most $r$, then
$M_{A,A'}(r)\le |A|+|A'|$.
\end{lemma}
\begin{proof}
In the bipartite graph of pairs at distance $r$, successively delete
vertices of degree at most one. In the graph that remains, take any
vertex $p$. Each of its neighbours has another neighbour. The disk
of radius $r$ about any such other neighbour contains all neighbours of
$p$, which therefore lie on an open semicircle about $p$.
The arc observation precludes three neighbours, since the middle one
also has a second neighbour. Sum the degrees and restore the deleted
vertices.
\end{proof}

\subsection{Ranks in convex position}
A pair $x,y$ in a set $A$ is a \emph{mutual farthest pair} if
$\max\{xz,yz\}\le xy$ for all $z\in A$. For a set of $m$ positive
distances the rank of a member is its position in increasing order,
starting with $1$.

\begin{lemma}\label{lem:rank}
Let $A$ be in strictly convex position, and let $x,y$ be a mutual
farthest pair. On either of the two boundary chains from $x$ to $y$,
a chord spanning $i$ steps has rank at least $i$ in $\DD(A)$, except
possibly for $xy$ itself.
\end{lemma}

\begin{proof}
Take $x=(0,0)$ and $y=(L,0)$, and consider the upper chain. All
intermediate points project strictly between $x$ and $y$. Their
abscissae increase strictly, and their heights form a strictly
concave polygonal line. Take three points $a,b,c$ in this order
on the chain with $ac$ different from the whole chord $xy$.
We claim that if $a$ is no higher than $c$, then $bc<ac$.

Let $p,q$ be the horizontal distances from $b$ to $x,y$, respectively,
$P,Q$ those from $b$ to $a,c$, and $B$ the height of $b$.
Write $B-u,B-v$ for the heights of $a,c$. Concavity gives
\[
      u>0,\qquad v\le u,\qquad pu\le PB,\qquad qv\le QB,
\]
with at least one of the last two inequalities strict. Since $by\le L$,
we have $B^2\le p^2+2pq$. For $v>0$ it follows that
\[
 B^2uv\le (p^2+2pq)uv\le (pu)^2+2(pu)(qv)
                    <(P^2+2PQ)B^2.
\]
Thus $2uv-u^2\le uv<P^2+2PQ$, an inequality which also holds for
$v\le0$. Equivalently, $Q^2+v^2<(P+Q)^2+(u-v)^2$, as claimed.
The reflected assertion holds when $c$ is lower. In a proper
interval of the chain, delete the lower of its two endpoints, breaking
ties arbitrarily. The chord strictly shortens. Iteration proves
the rank bound.
\end{proof}

\begin{proposition}[Convex distance bound and equality]\label{prop:altman}
Let $A$ be a set in strictly convex position with $m$ distinct distances.
Then $|A|\le2m+1$. If $|A|\ge2m$ and $|A|\ge2$, every point of $A$
belongs to a mutual farthest pair.
\end{proposition}

\begin{proof}
For the first assertion, the bound of Altman~\cite{altman}, fix a
diameter. Each of its two open sides has at most $m$ vertices by
Lemma~\ref{lem:rank}. If one side has $m$, its last vertex and the
initial endpoint are also a diameter pair, again by the rank bound.
Replacing the diameter by this pair adds a vertex on the other side.
Thus the other side had at most $m-1$ vertices.

Index the vertices cyclically by $p_i$. Each diameter spans at most
$m+1$ steps in either direction. Whenever it spans $m+1$, deleting
either endpoint of this interval gives another diameter. For $2m+1$
vertices, starting from an interval of $m+1$ steps, apply this rule
and take the complementary interval. Repeating gives all chords
spanning $m$ steps as diameters, since $\gcd(m,2m+1)=1$.

Now suppose $|A|=2m$, with $m\ge2$. Every diameter endpoint is
paired by a diameter with the opposite vertex. Denote the two largest
lengths in $A$ by $L>L'$, and put $l_i=p_i p_{i+m}$. A chord of
length $l_i=L'$ is a mutual farthest pair since neither endpoint can
be on a diameter. Whenever $l_i\in\{L,L'\}$ the two chords
$p_{i+1}p_{i+m}$ and $p_i p_{i+m+1}$ have rank at least $m-1$.
Hence \eqref{eq:monge} gives
\begin{equation}\label{eq:opp}
                        l_i+l_{i+1}>2L'.
\end{equation}
In particular $l_i=L'$ implies $l_{i+1}=L$.

Suppose $l_i=L$ but $l_{i+1}<L'$, so $m\ge3$. If
$p_i p_{i+m-1}<L$, then both $p_i p_{i+m-1}$ and
$p_{i+1}p_{i+m}$ are at most $L'$ because $p_{i+1}$ is on no
diameter. Applying \eqref{eq:monge} inside the first chain gives
\[
               L+p_{i+1}p_{i+m-1}<2L'< L+l_{i+1}.
\]
The inner chord already has rank at least $m-2$, which is impossible.
Consequently $p_i p_{i+m-1}=L$. Shifting the indices by $m$ gives
$p_{i+m}p_{i-1}=L$, a disjoint diameter which does not cross the
preceding one. This proves that $l_i=L$ implies $l_{i+1}\ge L'$.
Starting at a diameter endpoint proves the result. The case $m=1$
is immediate.
\end{proof}

\begin{corollary}\label{cor:twocontacts}
If $A$ satisfies the equality hypothesis of Proposition~\ref{prop:altman}
and $\diam A\le r$, a circle of radius $r$ centred outside $A$
contains at most two members of $A$.
\end{corollary}
\begin{proof}
A middle member on a short arc would be supported by a second disk of
radius at most $r$ centred in $A$, contrary to the arc observation.
\end{proof}

\section{Reductions at the two largest distances}\label{sec:prelim}
Suppose, until the conclusion of Section~\ref{sec:finish}, that $n=|X|\ge5$
and the diameter $D$ is the only rare distance. Equivalently,
\begin{equation}\label{eq:bad}
               M(d)\ge n+1\qquad(d\in\DD(X),\ d<D).
\end{equation}
Put $q=|\DD(X)|$ and $\delta=\min\DD(X)$. Counting all pairs gives
\begin{equation}\label{eq:pair}
  (q-1)(n+1)+M(D)\le\binom n2,\qquad
                  (2q-n)(n+1)\le 2-2M(D).
\end{equation}
In particular $2q\le n$, strictly if there is more than one diameter.
There is a second largest distance $s$ since $\binom n2>n$.
We will call two disjoint diameters \emph{separated} if all four
distances between their endpoints are less than $D$.

\begin{proposition}\label{prop:prelim}
Under \eqref{eq:bad} there are two separated diameters. Moreover,
\[
              4\le q<n/2,\qquad s^2+2\delta^2\le D^2<2s^2 .
\]
In particular $n\ge9$, and the third largest distance $t$ satisfies
$\delta<t<s$.
\end{proposition}

\subsection{Common endpoints}
Let $V$ be the set of endpoints of diameters and put
\begin{equation}\label{eq:V}
 B=X\setminus V,\qquad W=\{x\in B:\exists y\in X,\ xy=s\},
       \qquad U=B\setminus W.
\end{equation}
We use lower case letters for cardinalities, for example $v=|V|$,
$w=|W|$ and $u=|U|$. All points of $V$ are exposed in $X$. All points
of $W$ are exposed in $B$, since every disk of radius $s$ centred
in $X$ contains $B$.

\begin{lemma}\label{lem:hub}
No point lies on all the diameter edges as a common endpoint.
\end{lemma}
\begin{proof}
Suppose all diameter edges have the endpoint $p$. Put $S=X\setminus\{p\}$,
let $A$ consist of the endpoints of the $s$-edges in $S$, and put
$P=\{x\in S:px=s\}$. Since $\diam S\le s$, the arc observation
gives $|A\cap P|\le2$. Indeed, a point in this intersection has a
second supporting disk centred in $S$. By Lemma~\ref{lem:hp},
\[
 n+1\le M(s)=M_S(s)+|P|\le |A|+|P|\le |S|+2=n+1.
\]
Consequently
\begin{equation}\label{eq:saturated}
             S=A\cup P,\quad |A\cap P|=2,\quad M_S(s)=|A|.
\end{equation}
Every diameter partner of $p$ belongs to $A$. Applying the arc
observation on the circle of radius $D$ about $p$ gives at most
two such partners. The two equality cases of \eqref{eq:saturated}
are excluded in Lemma~\ref{lem:one-two} of Appendix~\ref{app:saturation}.
\end{proof}

\subsection{Two consequences of high multiplicity}
\begin{lemma}\label{lem:zig}
If $r>0$ and $M(r)>n$, then $r^2+2\delta^2\le D^2$.
\end{lemma}
\begin{proof}
Delete vertices of degree at most one from the $r$-graph. The remaining
graph still has more edges than vertices, hence a vertex $a$ with at
least three neighbours. Among three of the rays to these neighbours
there is a ray $ab$ whose line weakly separates the other two.
If the three rays lie in a closed semicircle, take the middle one.
Otherwise all three angular gaps are less than $\pi$ and any ray works.
Choose an $r$-neighbour $y\ne a$ of $b$ and choose one of the other
two neighbours $x$ of $a$ on the side opposite $y$, allowing equality
on the line. Then $xa=ab=by=r$.

Put $A=bx^2$, $B'=ay^2$, interchanging the ends of the path if
necessary so that $A\le B'$. Projecting onto $ab$ and using the signs
of the two heights gives
\[
 2r^2(xy^2-r^2)=AB'+\sqrt{A(4r^2-A)B'(4r^2-B')}
                  \ \ge\ AB'+A(4r^2-B')=4r^2 A.
\]
The last inequality follows from $A(4r^2-B')\le B'(4r^2-A)$.
Since $A\ge\delta^2$, this proves the claim.
\end{proof}

Write $F=M_V(s)$ and $J=\{a\in V:\exists z\in W,\ az=s\}$.
\begin{lemma}\label{lem:rim}
If $M_B(s)=0$, then $n+1\le F+|J|+w$. If in addition
$n\ge F+2|J|$, then $w\le n-6$.
\end{lemma}
\begin{proof}
The first inequality is Lemma~\ref{lem:two-colour} between $J$ and
$W$. Under the second hypothesis some $a\in J$ has three contacts
in $W$. Since $W$ determines at most $q-2$ distances, Corollary~\ref{cor:twocontacts}
gives $w<2(q-2)$. Now $2q<n$ by Lemma~\ref{lem:hub}.
\end{proof}

\subsection{Triangles and the distance spectrum}
We record a useful uniqueness property. Fix $a,b$ with $ab=D$.
There is at most one ordered pair $x,y$ for which
\begin{equation}\label{eq:fan}
                  ax=by=D,\quad xy=s,\quad x\ne b,\quad y\ne a .
\end{equation}
In fact the crossing of $ax$ and $by$ puts $x,y$ on the same side
of $ab$, with their directions about $a$ in the order $b,x,y$ or
its reverse. If another diameter partner $z$ of $a$ lies between
$b$ and $x$ in this order, \eqref{eq:monge} gives $zy>xy$ from
$ax+zy>az+xy$. Then $zy=D$, giving a four-cycle of diameters.
Such a cycle is impossible since both opposite edge pairs would
have to cross. Thus $x$ must be the first partner after $b$ on that side.
The argument at $b$ fixes $y$. Solutions on opposite sides would
give disjoint diameters on opposite sides of $ab$.

\begin{lemma}\label{lem:notriangle}
The diameter graph has no triangle.
\end{lemma}
\begin{proof}
Suppose that $a,b,c$ form a diameter triangle. Every other diameter
has one endpoint in the triangle, since its line cannot separate the
ends of all three sides. Nor is there an $s$-edge inside $B$. Such
an edge would have to cross each of the three sides, by applying
\eqref{eq:monge} to the four exposed endpoints. Here the endpoints
in $B$ are exposed in $X$ by their mutual disks of radius $s$.
Each vertex outside the triangle in $V$ has just one diameter partner,
by Lemma~\ref{lem:hp}. It lies strictly between the two triangular
partners on that partner's short arc. The arc observation gives
$J\subseteq\{a,b,c\}$.

Every $s$-edge in $V$ is accounted for by \eqref{eq:fan} on one of
the three sides. The only obstruction would be two leaves with the
same diameter partner and mutual distance $s$. A disk of radius $s$
about either leaf contains the other two triangle vertices and cannot
support the second leaf between them. Thus $F\le3$. If $n\ge9$,
Lemma~\ref{lem:rim} gives $n+1\le 3+3+n-6$, a contradiction.

Suppose $n\le8$, so $q\le3$. Each pair of triangle vertices has
at most one common $s$-neighbour in $B$. Of the two possible circle
intersections, the one opposite the third vertex has distance
$\sqrt3D/2+\sqrt{s^2-D^2/4}>s$ from it. With no leaves we get
$M(s)\le w+3\le n$. If there is a leaf, all distances within $W$
and from $W$ to this leaf lie below $s$. Since there is at most one
such distance, $w\le2$. The common-neighbour bound gives at most
four edges from $W$ to the triangle. Thus $M(s)\le7$, impossible
for $n\ge7$. For $n=5,6$ we have $q\le2$, forcing $W$ empty in
the presence of the leaf, again impossible.
\end{proof}

We shall use two planar identities. For any four points,
\begin{equation}\label{eq:four}
 ab^2+cd^2+\nn{a+b-c-d}^2=ac^2+ad^2+bc^2+bd^2 .
\end{equation}
The second identity will also be useful in Section~\ref{sec:finish}.

\begin{lemma}\label{lem:equi}
Let $a,b,c$ form an equilateral triangle of side $s$, and put
$(P,Q,R)=(xa^2,xb^2,xc^2)$. Then
\begin{equation}\label{eq:equi}
 (P-Q)^2+(Q-R)^2+(R-P)^2=2s^2(P+Q+R-s^2).
\end{equation}
Two distinct points whose triples are cyclic permutations of one
another are at squared distance $P+Q+R-s^2$.
\end{lemma}
\begin{proof}
Put the centroid at the origin. The vertex vectors $v_i$ satisfy
$\sum v_i=0$, $\nn{v_i}^2=s^2/3$ and
$\sum v_i v_i^{\mathsf T}=(s^2/2)I$. Substituting
$\nn x^2+s^2/3-2x\cdot v_i$ gives \eqref{eq:equi}.
The triple determines $x$ by subtraction. Cyclic permutations
rotate $x$ by multiples of $120^\circ$, and a nonzero displacement
has square $3\nn x^2=P+Q+R-s^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:prelim}]
A family of pairwise incident edges without a common endpoint is a
triangle. Thus Lemmas~\ref{lem:hub} and~\ref{lem:notriangle} give
disjoint diameters $ab,cd$. At most one of the four cross pairs
is a diameter, since otherwise there would be a triangle or a
four-cycle. Hence \eqref{eq:four} gives $2D^2\le D^2+3s^2$.
Equality would give common midpoints, forcing equal opposite sides
with exactly one side of length $D$. Consequently
\begin{equation}\label{eq:gap}
                  s^2+2\delta^2\le D^2<3s^2
\end{equation}
by Lemma~\ref{lem:zig}. In particular $\delta<s$.

If $q=3$, put $d=\delta^2$, $S=s^2$, $L=D^2$.
Thus $0<d<S$ and $S+2d\le L<3S$. There is a point with three $s$-neighbours.
Unless there is an equilateral triangle of side $s$, the mutual squared
distances of these neighbours lie in $\{d,L\}$, so two coincide.
Write $A$ for the repeated squared length and $B$ for the remaining one.
The circumradius formula gives $S(4A-B)=A^2$. If $A=L$, the left
side is at least $3SL>L^2$. If $A=d$, the choice $B=d$ is impossible,
and $B=L$ gives $S(4d-L)-d^2\le -(S-d)^2<0$.

Fix such an equilateral triangle. Substituting in \eqref{eq:equi} leaves
the following possibilities for an additional point, up to cyclic
permutation.
\[
 (d,d,d),\quad (d,d,S),\quad (d,S,L),\quad (d,L,S),\quad (d,L,L).
\]
For example $(d,d,L)$ would require
$L(L-S-2d)+(S-d)^2=0$, and $(S,S,L)$ would require $L=3S$.
The first two displayed types cannot coexist, as they require $S=3d$
and $S^2-4dS+d^2=0$, respectively. The third and fifth cannot coexist
either, by subtraction of their identities, which would give $d(L-S)=0$.
For each of the last three types two different representatives would
have squared distance greater than $L$. For the second type they would
have squared distance $2d$, excluded by its equation and $L\ge S+2d$.
Thus there are at most three further points. This contradicts $2q<n$
when $q=3$.

We have proved $q\ge4$, whence $n\ge9$ by \eqref{eq:pair}.
Suppose now that every two disjoint diameters have a diameter joining
their endpoints. All edges lie in one component. A path of four
edges must close to a pentagon, since the end edges must be joined
and there is no triangle or four-cycle. No extra edge can be
attached to such a pentagon. Indeed an edge from a new vertex to a
cycle vertex would have to be linked to the opposite side, producing
a triangle or four-cycle. In the absence of a four-edge path, the
component is a double star, since we already have a three-edge path.
Lemma~\ref{lem:barefive} below excludes the pentagon without leaves,
and Lemma~\ref{lem:bridge} of Appendix~\ref{app:saturation} excludes
the double star. Thus separated diameters exist.

For separated diameters \eqref{eq:four} gives $2D^2\le4s^2$.
Equality requires coincident midpoints and four equal sides, hence
a square. Lemma~\ref{lem:square} of Appendix~\ref{app:saturation}
excludes equality.
\end{proof}

\begin{lemma}\label{lem:width}
If the diameter graph is not bipartite, then $\diam B\le 2s-D$
whenever $B$ is nonempty.
\end{lemma}
\begin{proof}
Here $2s>D$ follows already from \eqref{eq:gap}. If $x,y\in B$ have
$xy>2s-D$, extend $xy$ equally at both ends to length $D$. Each new
endpoint is at distance at most $s+(D-xy)/2<D$ from every old point.
Every old diameter must cross this new diameter. Its endpoints
are therefore separated by the line $xy$, giving a two-colouring.
\end{proof}

\begin{lemma}\label{lem:barefive}
The diameter graph on $V$ cannot be a pentagon.
\end{lemma}
\begin{proof}
Write $t$ for the third largest distance. We use only \eqref{eq:gap}
and the already established inequalities $4\le q<n/2$.
By Lemma~\ref{lem:width}, all $s$-edges from $W$ go to $V$.
The contact calculation of Lemma~\ref{lem:pentagonsupport}
in Appendix~\ref{app:odd} gives $F\le2$ and $t>2s-D$ in this case.
Thus $B$ uses at most $q-3$ distances. Now $w\le2(q-3)+1$
by Proposition~\ref{prop:altman}. Equality is impossible.
Indeed $W$ would be an odd extremal polygon in the set $B$,
which is strictly larger since $n-5>2(q-3)+1$.
The odd equality argument of Lemma~\ref{lem:oddextension}
excludes such an extension. Hence $w\le n-7$, whereas
$n+1\le F+w+|J|\le2+w+5$ by Lemma~\ref{lem:rim}.
\end{proof}

\begin{lemma}\label{lem:oddextension}
Let $A$ be a strictly convex set of $2m+1$ points with $m\ge1$
distinct distances. No further point can be added without increasing
the number of distances.
\end{lemma}
\begin{proof}
Write the vertices as $p_i$ in cyclic order. In the proof of
Proposition~\ref{prop:altman} we saw that the chords of span $m$
are diameters of $A$. For $0<j<k\le m$ apply \eqref{eq:monge}
to the indices $0,j,k,k+m$. Since $p_k p_{k+m}$ is a diameter,
$p_0p_j<p_0p_k$. Thus the list of $m$ lengths in either direction
from each vertex is precisely the increasing list of distances.
In particular the sum of squared distances from a vertex to all
vertices is constant. Subtracting the corresponding sum from the
centroid shows that $A$ is cocircular.

Any added point would be equidistant from at least three vertices
and hence would be the centre. If the radius were one of the $m$
distances, each vertex would have both its rotations by $\pm\pi/3$
in $A$, in particular its antipode. The largest distance would then
occur just once at that vertex, a contradiction.
\end{proof}

\section{Cycles of diameters}\label{sec:cycle}

\begin{proposition}\label{prop:forest}
Under \eqref{eq:bad} the diameter graph is a forest.
\end{proposition}
Suppose that $m$ vertices form a simple cycle of diameters and
denote their set by $C_0$. We use both their order on the convex
hull and their order in the cycle. In the latter order the vertices
other than the ends of any given edge alternate between the two open
sides of that edge. If $m$ were even, each edge would therefore join
opposite vertices in convex order, impossible at a vertex of degree
two. If $m=2k+1$, each edge joins vertices $k$ steps apart in one of
the two directions. All such chords occur.

Every further diameter has an endpoint in $C_0$, since otherwise its
line would two-colour this odd cycle. A new vertex cannot have two
partners on the cycle, by Lemma~\ref{lem:hp} applied to $m+1$ points.
Consequently the other $r_0=v-m$ vertices of $V$ are leaves.
Write $b_0$ for the number of cycle vertices bearing leaves. No
assumption is made about the number of points in $B$.

\subsection{Contacts on the cycle}
By Lemma~\ref{lem:width}, all $s$-neighbours of points of $W$
are in $V$. At each cycle vertex $a$ the two cycle partners
$b,c$ are the extreme diameter partners. Otherwise one of them
would be interior to the short arc and have no other diameter
partner. Thus no leaf can meet a point of $W$ at distance $s$,
again by the arc observation.

Let $z_a$ be the nearer to $a$ of the two intersections of the
circles of radius $s$ about $b,c$. Call $a$ \emph{marked} if
$z_a\in B$. Put $h_a=bc$ and $d_a=az_a$. The two heights on
the perpendicular bisector give
\begin{equation}\label{eq:inset}
 d_a=\sqrt{D^2-h_a^2/4}-\sqrt{s^2-h_a^2/4},\qquad
 (D^2-s^2-d_a^2)^2=(4s^2-h_a^2)d_a^2 .
\end{equation}

\begin{lemma}\label{lem:marks}
Every $z\in W$ has at most two $s$-neighbours. Double contacts
are precisely the $z_a$ at the marked vertices and are distinct.
If $e$ vertices are marked, and $k_0$ distinct values of $h_a$ occur
there, then
\begin{gather}
 m+r_0+u+1\le F+e,\qquad
 F\le\min(m,M_{C_0}(s)+2b_0),\qquad e+b_0\le m, \label{eq:marks}\\
 t>2s-D,\qquad s^2(D^2-s^2)<4D^2(s^2-t^2),\qquad
                        2k_0+1\le q .              \label{eq:wheelgap}
\end{gather}
\end{lemma}
\begin{proof}
We use the disk and chord comparisons of
Lemma~\ref{lem:wheelcontacts} in Appendix~\ref{app:odd}. The two
possible ends of the contact arc at each vertex give exactly
the asserted double contacts. Thus $M(s)=F+w+e$, giving the
first inequality. Each $s$-edge within $V$ occurs as $xy$ on a
walk $x,a,a',y$ of diameters with $a,a'\in C_0$. By
\eqref{eq:fan} at most one such edge uses each middle edge $aa'$.
If a leaf occurs then $a$ or $a'$ bears a leaf. This proves both
bounds on $F$. Each vertex of $V$ has at most two
$s$-neighbours in $V$, one just beyond each extreme diameter
partner in cyclic order, by the comparison in
Lemma~\ref{lem:frame} applied to $V$ alone. If all these edges
avoided the marked vertices, we would have $F\le v-e$.
Thus an $s$-edge is incident to a marked vertex, which gives $t>2s-D$ by the contact
comparison. Hence all distances in $B$ are strictly below $t$.

The second bound in \eqref{eq:wheelgap} follows by also counting
the contacts at $t$, as in Lemma~\ref{lem:wheelcontacts}. It
implies that a marked vertex cannot bear a leaf. Finally $d_a$
is strictly increasing in $h_a$, and the offsets $d_a$ of marked
vertices are smaller than every distance in $C_0$. Counting the
widths, the offsets and $D$ proves the last inequality.
\end{proof}

\begin{lemma}\label{lem:five}
The cycle has at least seven vertices.
\end{lemma}
\begin{proof}
Triangles were excluded in Lemma~\ref{lem:notriangle}. Suppose $m=5$.
The $s$-edges on $C_0$ form a matching, so $M_{C_0}(s)\le2$.
By \eqref{eq:marks},
\[
                   r_0+u\le\min(4-b_0,1+b_0)\le2 .
\]
The case $r_0=0$ was excluded in Lemma~\ref{lem:barefive}.
Lemma~\ref{lem:pentagonsupport} gives $q\le6$ and excludes
$b_0=1$, $r_0+u=2$ by finding three different marked widths.
Consequently $u=0$ and $1\le r_0=b_0\le2$.

Now $W=B$ and $w=n-5-r_0\ge 2(q-3)$. The shortest-distance
bounds of Lemma~\ref{lem:pentagonsupport} give
\[
 M(\delta)\le w+1+e+r_0+\binom{r_0}{2}
 \le w+1+5+\binom{r_0}{2}\le w+5+r_0=n,
\]
contrary to \eqref{eq:bad}.
\end{proof}

\subsection{The sum of the openings}
Let $\theta_a$ be the angle between the two cycle partners at $a$.
Each angle is positive and at most $\pi/3$. We have
\begin{equation}\label{eq:turn}
      \sum_{a\in C_0}\theta_a=\pi,\qquad
      2D\cos(\pi/m)\le D+s .
\end{equation}
Indeed the step-$k$ traversal of the convex $(2k+1)$-gon has
turning number $k$. This follows, for instance, by recording the
direction of each secant between vertices $k$ steps apart. As the
starting vertex goes round the boundary once in boundary order,
these directions make one full turn. In step-$k$ order they
therefore turn through $2k\pi$, each local turn being
$\pi-\theta_a$. Choose two successive openings in diameter order
with sum at most $2\pi/m$. The sum of the first and last vectors
of the corresponding three-edge walk has norm
$2D\cos((\theta_a+\theta_{a'})/2)$. It is the difference of the
three-edge chord and the middle vector. The chord is at most $s$,
since it cannot be a diameter. This proves \eqref{eq:turn}.
In particular $s>4D/5$ for $m\ge7$.

\subsection{Counting two lengths on the same cycle}
For an oriented cycle edge $ab$ put
\[
     S_{ab}=\{(z,y)\in W\times V:az=s,\ by=D,\ zy=t\}.
\]
Let $i_a$ be the number of nonempty $S_{ab}$ as $b$ ranges over
the two cycle neighbours of $a$, and let $j_a$ count the points
of $W$ whose only contact at distance $s$ is $a$. Call $a$
\emph{full} if $i_a=2$ and $j_a=0$. Put
\[
 K=\#\{a:a\text{ is full}\},\qquad
 L=\#\{a:i_a\le j_a\},\qquad
 U_i=\{z\in U:\#\{a\in C_0:za=t\}=i\}.
\]

\begin{lemma}\label{lem:joint}
One has
\begin{equation}\label{eq:full}
                2+L+|U_1|+2|U_0|\le K .
\end{equation}
There are angles $\alpha,\beta$ such that the openings at the
predecessor, the vertex itself and the successor of any full vertex
are $\alpha,\beta,\alpha$, respectively. Put
\[
 h=2D\sin(\alpha/2),\quad P=\sqrt{D^2-h^2/4},\quad Q=\sqrt{s^2-h^2/4}.
\]
Then
\begin{align}
 D^2-s^2&=2D^2\big(\cos\alpha+\cos\beta-\cos(\alpha+\beta)-1\big),
                                                       \label{eq:deficit}\\
 D^2-2s^2+t^2&=2(P-Q)h\sin(\alpha+\beta)>2(P-Q)^2,\qquad
 \delta\le P-Q .                                    \label{eq:profile}
\end{align}
\end{lemma}
\begin{proof}
Here are the terms of the joint count. For an oriented edge $ab$
write $E_{ab}=1$ if there are $x,x',y$ with $ax=ax'=by=D$,
$xy=s$ and $x'y=t$, with $x,x'\ne b$ and $y\ne a$.
Otherwise put $E_{ab}=0$. Let $E=\sum E_{ab}$ and let $E'$ count
the orientations for which $|S_{ab}|=2$. The local comparisons
of Lemma~\ref{lem:cyclecost} give
\begin{align*}
 M_V(s)+M_V(t)&\le m+E,& E+E'&\le 2r_0,\\
 M_{W,V}(t)&\le \sum_{a\in C_0} i_a+E',&
 M_{U,V}(t)&=2u-|U_1|-2|U_0|.
\end{align*}
There are no $s$- or $t$-edges in $B$. The contribution
$M_{W,V}(s)$ is $2w-\sum j_a$. Add the four edge counts and
use $M(s)+M(t)\ge2n+2$ and $n=m+r_0+w+u$. This gives
\[
           m+2+|U_1|+2|U_0|\le\sum_{a\in C_0}(i_a-j_a)
                              \le m+K-L,
\]
as asserted.

At a full vertex the two contributing $s$-contacts are double
contacts. The adjacent vertices are marked, and the corresponding
three-edge chords have length $s$. Squaring the sum of the three
edge vectors gives \eqref{eq:deficit} for the central opening
and each adjacent one. The right side strictly increases with either
angle in the range in question, since
$\sin(x+y)-\sin x=2\sin(y/2)\cos(x+y/2)>0$ in the interior.
Thus the two adjacent angles agree. Projection of either contact
on the bisector gives the first equality in \eqref{eq:profile}.
The comparison of two such projections in Lemma~\ref{lem:cyclecost}
shows that $h$ is the same at all full vertices and gives the
strict inequality. Then \eqref{eq:deficit} also fixes $\beta$.
The last bound follows from \eqref{eq:inset} at a marked neighbour.
\end{proof}

\begin{lemma}\label{lem:seven}
The pattern of Lemma~\ref{lem:joint} satisfies
\[
                  s^2-t^2+\delta^2\le\sqrt3\,s\delta,\qquad m=7 .
\]
\end{lemma}
\begin{proof}
Apply the shortest-distance count of Lemma~\ref{lem:angles} in
Appendix~\ref{app:odd}. In the opposite range, points of $U$
at distance $\delta$ from corners belonging to different neighbours
of full vertices must be more than $\delta$ apart. The degree count
then requires at least fourteen such cycle neighbours.
Thus $\alpha\le\pi/14$ by \eqref{eq:turn}. Substitution in the
corner comparison strengthens the separation to more than $2\delta$,
so no point of $U$ can be a shortest neighbour of two such points.
This violates the same degree count. In the remaining range,
Lemma~\ref{lem:angles} excludes $m\ge9$. Now use Lemma~\ref{lem:five}
and oddness.
\end{proof}

\subsection{Closing the seven-edge walk}
\begin{proof}[Proof of Proposition~\ref{prop:forest}]
Use Lemma~\ref{lem:seven}. Set $w_0=2\sin(\alpha/2)$ and
$A=D^2-s^2$, $A'=s^2-t^2$. By the opening estimates in
Lemma~\ref{lem:angles} we have
\begin{align}
 &\alpha+\beta<\pi/2,\quad 6\delta<7(D-s),\label{eq:sevenaux}\\
 &\alpha=\beta\quad\Longrightarrow\quad 0.349\le\alpha<\pi/7,
   \qquad
 \alpha\ne\beta\quad\Longrightarrow\quad 2t^2-t\delta\le D^2.
                                                        \label{eq:sevenscale}
\end{align}
All terminating decimals used in inequalities denote rationals.
Write the directed unit edge vectors in the order of the diameter
cycle, with successive turns $\pi-\theta_i$. Their sum is zero.
For five successive openings $\alpha,\beta,\alpha,\beta,\alpha$,
group the corresponding six vectors into three consecutive pairs.
Each pair has resultant of length $w_0$ and the successive resultants
turn by $-(\alpha+\beta)$ modulo $2\pi$. Thus
\begin{equation}\label{eq:sevenalt}
                w_0(1+2\cos(\alpha+\beta))=1 .
\end{equation}

Suppose first that $\alpha=\beta$. The two full vertices give
at least four consecutive equal openings. If there are five, multiply
\eqref{eq:sevenalt} by $\cos(\alpha/2)$ to obtain
$\sin(3\alpha)=\cos(\alpha/2)$, contrary to \eqref{eq:sevenscale}.
For four such openings, both flanking openings $x,y$ therefore
differ from $\alpha$. Each of the associated three-edge chords
has length at most $t$, by strict monotonicity in \eqref{eq:deficit}.
In \eqref{eq:profile} use $h\le0.449D$, $P\ge0.974D$,
$Q\ge0.767D$ and $\sin(2\alpha)\le0.8$. We obtain
\[
             (A-A')/A=2h\sin(2\alpha)/(P+Q)<0.42 .
\]
For fixed $\alpha$, the right side of \eqref{eq:deficit} as a
function of the other angle is concave and vanishes at zero.
It is at least $A+A'>1.58A$ at $x$ and $y$, whence
$x,y>1.58\alpha$. Projection of the five vectors through the
four equal openings on their middle vector gives
$1-2\cos\alpha+2\cos(2\alpha)$. The other two vectors have
resultant of length at most the remaining opening $\eta$. Hence
\[
 \pi>7.16\alpha+1-2\cos\alpha+2\cos(2\alpha)
       =7.16\alpha+1-3w_0^2+w_0^4>\pi ,
\]
where the last inequality follows from
$0.34\le w_0\le\alpha$ and $0.349\le\alpha\le0.449$.

Now $\alpha\ne\beta$, so no two full vertices are consecutive.
Suppose that two are at separation two. The five openings in
\eqref{eq:sevenalt} occur, and each of the two others is at least
$\beta$, by \eqref{eq:deficit}. Thus $4(\alpha+\beta)-\alpha\le\pi$.
In succession this gives $\alpha+\beta\le\pi/3$, $w_0\le1/2$,
$\alpha\le\pi/6$, $\alpha+\beta\le0.917$ and $w_0\le0.46$.
Now $P\ge0.97D$, $Q\ge0.76D$, $\sin(\alpha+\beta)\le0.8$,
so \eqref{eq:profile} gives $27A<50A'$.

In these ranges a vertex between two full vertices contributes to
$L$. Indeed, the two slots at this vertex, if occupied, require
single contacts. If their number exceeds that of single contacts,
both use the same point $z$. With $d,b,a,c,u'$ the five successive
cycle vertices and $a$ the middle one, this requires
\[
     az=s,\qquad zd=zu'=t,\qquad ad=au',\qquad cd=bu'=s .
\]
The perpendicular bisector comparison in
Lemma~\ref{lem:cyclecost} gives $50A'\le27A$.
Consequently $L\ge1$. If $p$ is the size of the union of the
neighbour sets of full vertices, counting these neighbours with
multiplicity gives $2K\le p+L$. But $K\ge L+2$ by \eqref{eq:full},
so $p\ge K+2$ and $p+K\ge8$, impossible.

It remains to consider separation three. Six consecutive openings
are $\alpha,\beta,\alpha,\alpha,\beta,\alpha$.
Project the seven vectors on the central vector. We obtain
\[
 2\cos(2\alpha+\beta)-2\cos(\alpha+\beta)+2\cos\alpha-1=0,
 \qquad 1-w_0^2=2w_0\sin(3\alpha/2+\beta).
\]
The adjacent $\alpha$'s give $t\ge D(1-w_0^2)$ by the three-edge
chord formula and $\alpha\ne\beta$. If $w_0\le0.47$, then
$t\ge0.779D$ and $\delta\le0.234D$ by \eqref{eq:sevenaux},
contrary to \eqref{eq:sevenscale}. Otherwise put
$\phi=3\alpha/2+\beta<\pi/2$. The sine equation gives
$\cos\phi\ge0.558$. Eliminating $\sin\phi$ in \eqref{eq:deficit}
gives, for $0.47\le k'\le w_0$,
\begin{align*}
 A/D^2&=(1-w_0^2)\cos\alpha-2w_0\cos\phi\sin\alpha-w_0^2\\
      &\le(1-k'^2)(1-k'^2/2)-1.966k'^2 .
\end{align*}
At $k'=0.47$ this gives $s\ge0.86D$. If $w_0\le0.5$ then
$t\ge0.75D$. Otherwise take $k'=0.5$, obtaining $s\ge0.9D$ and
$t>2s-D\ge0.8D$. In either case $6\delta<D$ and
$t(2t-\delta)>D^2$. This last contradiction proves the proposition.
\end{proof}

\section{Counting the two longest non-diameter lengths}\label{sec:counting}

In the forest case it is important to distinguish a point which participates
in an $s$-edge inside $B$ from one which merely has an $s$-neighbour in $V$.
Put
\[
 R=\{x\in B:\exists y\in B,\ xy=s\},\quad
 Y=W\setminus R,\qquad C=V\cup R,\quad T=Y\cup U.
\]
Throughout the forest argument write $r=|R|$, $y=|Y|$, $c=|C|$.
All $s$-neighbours of points of $Y$ lie in $V$.
Every point of $U$ is at distance at most $t$ from every point of $X$.
In particular $\diam T\le t$. Call $C$ the outer set and $T$ the inner
set. These names refer to the partition just defined. Some points of $T$
could be extreme in $X$.

Let $j$ be the number of components of the diameter graph on $V$, $I$
the number consisting of a single edge, and $H$ the vertices of degree
at least two. Write $h=|H|$ and call these vertices hubs. Basic identities
for the forest are
\begin{equation}\label{eq:forest}
 M(D)=v-j,\qquad M_H(D)=h+I-j,\qquad E:=v-2j-h\ge0 .
\end{equation}
Indeed each nontrivial tree on at least three vertices leaves a tree
on its hubs after the leaves have been deleted, possibly a single vertex.
Each tree on at least two vertices has at least two leaves. Thus $E$
counts leaves in excess of two per component.

\subsection{A common cyclic order}
A \emph{base} in $C$ is a pair of mutual farthest points. Every point
of $V$ has a diameter partner and every point of $R$ has an $s$-partner
in $R$. As each partner supports a disk containing $X$, all of $C$ is
in strictly convex position. Its bases are exactly the $D$-edges of $V$
and the $s$-edges of $R$. Disjoint bases cross. Otherwise the two
diagonals in the quadrilateral would each have length at most that of
the shorter base, even though their sum exceeds the sum of the bases.
Every base has a disjoint base. For a base in $R$ any diameter works.
No diameter can meet both of the separated diameters from
Proposition~\ref{prop:prelim}. In particular no base is a side of $C$.

Fix a direction of traversal around $C$. For every $a\in C$ denote by
$f(a)$ its last base partner and by $f^-(a)$ its first, encountered
starting at $a$. If $p$ immediately follows $a$, set $b=f(a)$ and
$x=f^-(p)$. When $b\ne x$ we call the step a \emph{jump}.
Then $x$ immediately follows $b$ and the two bases $ab,px$ cross.
We associate the ordered jump with the cross pair $ax$. Exchanging the
two sides gives its partner jump with cross pair $bp$.

\begin{lemma}\label{lem:jumps}
If $m_R=M_B(s)=M_R(s)$, the number of directed jumps is
$2j+2r-2m_R$.
\end{lemma}
\begin{proof}
List the $c$ ordered pairs $(a,f(a))$ and their reversals.
Every oriented base occurs in their union. If $b$ were not last at
$a$ and $a$ were not last at $b$, two base edges continuing past those
ends would be disjoint and fail to cross. For the same reason the
ordered bases common to the two lists are precisely those followed
by a jump. Indeed if the next base starts at $p$ and again ends at $b$,
then $a$ is not last at $b$. Conversely, if $a$ is not last at $b$,
the next vertex $p$ has to be a partner of $b$ by the crossing rule.
The intersection thus has size $2c-2(M(D)+m_R)=2j+2r-2m_R$.
\end{proof}

\subsection{Frames}
Call an $s$- or $t$-edge a long pair in this section. For an oriented
base $pb$, let $a$ immediately precede $p$ and $x$ immediately follow
$b$. A \emph{frame} at $pb$ has long pair $ax$ and two diagonals
$ab,px$. Each diagonal is a base or has length $s$ past the last base
partner in the relevant direction. In particular its length is $D$
or $s$. The order fixes $a,x$ once $p,b$ are given.

\begin{lemma}[Three possible locations]\label{lem:frame}
A long pair in $C$ is an $s$-edge of $R$, a cross pair of a jump, or
the long pair of a frame.
\end{lemma}

\begin{proof}
Orient a nonbase $ax$ so that $x$ comes after some base partner
$u$ of $a$ in the order starting at $a$. This is possible by the
crossing rule. Indeed every base partner of $x$ is on the arc
from $a$ to $x$ through $u$. Thus the same situation is obtained
at $x$ in reverse order. Let $p$ follow $a$ and $b$ precede $x$.

If $ab$ is not a base, we have the order $a,u,b,x$.
A base partner $v'$ of $b$ lies between $a$ and $u$ or equals $u$.
Using \eqref{eq:monge} for $a,v',b,x$ gives
\[
                 ab+v'x>ax+bv'\ge ax+v'x.
\]
Thus $ab>ax$, and the same argument applies to $px$ in reverse
order. In particular for a nonbase of length $s$ both the indicated
diagonals are bases. For a pair of length $t$, if $ab$ is not a
base then $ab=s$, since $ab=D$ would make it a base. Applying the
result just proved to $ab$ gives the base $pb$. The same conclusion
holds if $px$ is not a base. Finally if $pb$ is not a base then
$ab,px$ are bases and $ax,pb$ are not. The crossing rule at the
two consecutive steps makes this precisely a jump.
\end{proof}

Let $P_0$ count directed jumps whose associated pair has length less
than $t$. Write $B_D$ for the number of oriented diameter bases used
by frames. Let $Z$ and $A_2$ count the \emph{unoriented} $s$-bases
in $R$ used by frames in neither direction or in both directions,
respectively. Then
\begin{equation}\label{eq:outer}
      M_C(s)+M_C(t)+P_0+Z\ \le\ 2j+2r+B_D+A_2.
\end{equation}
Indeed the three classes in Lemma~\ref{lem:frame} contribute at most
\[
      m_R,\qquad 2j+2r-2m_R-P_0,\qquad B_D+m_R-Z+A_2 ,
\]
respectively.

\subsection{The two directions of a base}
The transition at $D+t=2s$ can already be seen in one frame.
Its diagonals have sum strictly larger than $pb+ax$. If $pb=D$ and
$t\ge 2s-D$, at least one diagonal must itself be a diameter. This
also applies at equality. For an $s$-base one needs an additional
observation.

\begin{lemma}[A doubly used $s$-base]\label{lem:double}
If $A_2>0$, there are numbers $0<l_1,l_2\le s$ such that, with
$\Delta=D^2+t^2-2s^2$,
\begin{align}
 s^2\Delta&=l_1^2l_2^2,\label{eq:d1}\\
 (D^2-s^2)^2&=\Delta(4s^2-l_1^2-l_2^2+D^2-s^2).\label{eq:d2}
\end{align}
\end{lemma}

\begin{proof}
Write $a,p,z$ and $y',b,x$ for the two triples of consecutive
vertices around the ends of the doubly used base $pb$. All four
wings $ab,zb,py',px$ have length $s$ since $p,b\in R$.
If $ab$ is a base then $py'$ cannot be one as they do not cross. In this case $py'$ goes beyond a partner in the forward order
from $y'$ and the reverse order from $p$. Its two adjacent bases
include $ay'$. All of $a,p,b,y'$ would then belong to $R$,
with $ab=pb=py'=ay'=s$. The diagonals of $a,p,y',b$ are $ay',pb$,
contrary to \eqref{eq:monge}. Thus both wings are nonbases, and
the same argument applies on the other side. Their ends in
$\{a,y',z,x\}$ lie in $V$. The length-$s$ case gives
$ay'=zx=D$, and $ax=y'z=t$ since neither can have length $s$
with a nonbase wing.

Subtracting the squared equalities $ay'=zx$ and $ax=zy'$ shows
that the line of the midpoints of $az$ and $y'x$ is perpendicular
to both segments. The midpoints differ, by convexity. Since $b$
is equidistant from $a,z$ and $p$ from $y',x$, this line is $pb$.
Put $l_1=ap$, $l_2=y'b$. In coordinates $p=(0,0)$, $b=(s,0)$
we have
\[
 a=(l_1^2/(2s),u_1),\qquad y',x=(s-l_2^2/(2s),\ \pm u_2),
 \qquad 4s^2u_i^2=l_i^2(4s^2-l_i^2),
\]
with the signs chosen so that $a,y'$ are on opposite sides.
Adding the expressions for $ay'^2$ and $ax^2$ gives \eqref{eq:d1}.
Squaring their difference and using \eqref{eq:d1} gives
\eqref{eq:d2}.
\end{proof}

In particular $\Delta>0$. Since
$(s^2-l_1^2)(s^2-l_2^2)\ge0$, one has $l_1^2+l_2^2\le s^2+\Delta$.
The factor in parentheses in \eqref{eq:d2} is at least
$4s^2-t^2>3s^2$. As $(D+s)^2<6s^2$ by Proposition~\ref{prop:prelim}, we obtain
\[
       \Delta<\frac{(D-s)^2(D+s)^2}{3s^2}<2(D-s)^2 .
\]
Equivalently, $t^2<(2s-D)^2$, and $D<2s$. Thus a doubly used
$s$-base requires $t<2s-D$.

\begin{proposition}\label{prop:outerhigh}
When $t\ge2s-D$, one has
\begin{equation}\label{eq:outerhigh}
   M_C(s)+M_C(t)+P_0+Z+j+h+I\le2c.
\end{equation}
\end{proposition}
\begin{proof}
The previous calculation gives $A_2=0$. On $V$ there are $2M(D)-v$
oriented diameters that are not last at their starting vertex. There
are equally many in the other direction. A used diameter frame has a
diameter diagonal, so its base belongs to the union of the first list
and the reversals of the second list. Each diameter joining two hubs
contributes at least one overlap. Indeed such a diameter is last at
at least one end for each direction of traversal, but it cannot be
both first and last at either hub. The selected ends for the two
directions must therefore be different. Consequently
\[
 B_D\le 2(2M(D)-v)-M_H(D)=M(D)+E-I .
\]
Substitution in \eqref{eq:outer} proves the proposition.
\end{proof}

\subsection{Interior edges}
For $z\in T$ let $d_z$ be its $t$-degree in $T$. One repeatedly needs
a sharper estimate than $M_T(t)\le |T|$.
\begin{lemma}\label{lem:inner}
\begin{equation}\label{eq:innershare}
 2M_T(t)\le\sum_{z\in Y}\min(2,d_z)
                  +2\sum_{z\in U}\ind_{\{d_z>0\}} .
\end{equation}
\end{lemma}
\begin{proof}
Set $K=Y\cup\{z\in U:d_z\ge2\}$. Every $z\in T$ has at most two
$t$-neighbours in $K$. Otherwise choose three, $a,x,b$, in this order
on a short arc of the circle with centre $z$ and radius $t$.
Such an arc exists since $\diam T\le t$. The middle point cannot
have another $t$-neighbour in $T$, by the disk observation. Thus
$x\in Y$. It has an $s$-neighbour $v_0\in V$.

Take $z$ as origin. Since $v_0x=s$ and $v_0a,v_0b\le s$, we have
\[
 v_0\cdot x=L=\tfrac12(\nn{v_0}^2+t^2-s^2),\qquad
 v_0\cdot a,\ v_0\cdot b\ge L.
\]
Write $x=\alpha a+\beta b$ with $0<\alpha,\beta<1$ and
$\alpha+\beta>1$. The upper bounds follow from the sine rule on the
arc of angle at most $\pi/3$. If $L>0$ there is already a contradiction.
Otherwise at least one of $v_0a,v_0b$ is at most $t$, since two
different circles cannot meet in three points and there is no
distance between $t$ and $s$. Say $v_0a\le t$. Then
$v_0\cdot a\ge\nn{v_0}^2/2>0$, and $v_0\cdot x>\beta L\ge L$,
again impossible.

Summing degrees into $K$ gives at most $\sum_{z\in T}\min(2,d_z)$.
The omitted ends are precisely the $U$-vertices with $d_z=1$,
each counted once. Adding them gives \eqref{eq:innershare}.
\end{proof}

\section{The case of the larger third distance}\label{sec:large}
The purpose of this section is to show that
\begin{equation}\label{eq:high}
                            D+t\ge2s
\end{equation}
leaves just one short path to examine. We prove the following
proposition in Section~\ref{sec:three}.

\begin{proposition}\label{prop:large}
Conditions \eqref{eq:bad} and \eqref{eq:high} are incompatible.
\end{proposition}

Continue to use $A=D^2-s^2$ and $A'=s^2-t^2$.
At a hub $a$, its diameter partners lie on a short arc.
Call the first and last its \emph{extreme partners}, and the
others its \emph{middle partners}. A middle partner is a leaf
by the arc observation. Delete all middle partners and denote by
$V_0$ the remaining set. The diameter graph on $V_0$ is the
union of $j$ paths, since every hub has two remaining partners.
In particular
\begin{equation}\label{eq:spine}
          |V_0|=h+2j,\qquad M_{V_0}(D)=h+j,\qquad |V\setminus V_0|=E .
\end{equation}
Call this system of paths the \emph{spine}. Single edges are allowed.
Write $\nu$ for the minimum number of vertices covering all its edges.

\subsection{A first count and an angular bound}
A point $z\in B$ with $zb=zc=s$ at two diameter partners of $a$
will be called a \emph{fixed corner} at $a$. These partners are
extreme by the arc observation, and the corner is unique since
the two circle intersections are more than $s$ apart. In particular
it satisfies \eqref{eq:inset}, with $h_a=bc$, and
\begin{equation}\label{eq:corner}
              D-s<az,\qquad az^2+\sqrt3s\,az\le A .
\end{equation}
Let $h_f$ be the number of hubs admitting a fixed corner.

For a fixed orientation count jumps according to the types of
the two consecutive vertices in the step. Let $o,b_*,i_*$ count
steps of types $VV,VR,RR$ respectively. There are also $b_*$
of type $RV$, by pairing jumps and reversing the orientation.
A step of type $VV$ is called open, since it contains no intervening
vertex of $R$. If $a,p$ are its two vertices, a point of $Y$
at distance $s$ from both, on the prescribed side of $ap$,
is an open corner. Let $o_*$ count the open steps so occupied.

\begin{lemma}\label{lem:scount}
With the above notation,
\begin{align}
 o+b_*&=2j,\qquad i_*+b_*=2r-2m_R,                    \label{eq:opens}\\
 M_V(s)&\le M_H(D)+o,\qquad M_{V,R}(s)\le2b_*,          \label{eq:vvvr}\\
 M(s)&\le M_V(s)+M_{V,R}(s)+m_R+y+h_f+o_* .           \label{eq:cornercount}
\end{align}
In particular $u+E+1\le h+j+I$.
\end{lemma}
\begin{proof}
An ordered base $ab$ followed by a jump is last at both ends.
For $a,b\in V$ this property is unchanged on deleting $R$.
Apply Lemma~\ref{lem:jumps} to $V$ and then to $C$. Reversing
a jump corresponds to traversing the same gap backwards, so
the two mixed counts agree. This proves \eqref{eq:opens}.
An $s$-edge which is not a base has both diagonals in
Lemma~\ref{lem:frame} as bases by its proof. If it has both
ends in $V$, a frame thus uses a hub-to-hub diameter, in at most
one direction by \eqref{eq:fan}. A jump for such a pair has type
$VV$. A mixed pair cannot come from a frame since all vertices
of that frame would belong to the same part. It uses one of the
mixed steps. This proves \eqref{eq:vvvr}.

A point $z\in Y$ has at most two $s$-neighbours in $V$.
Here is the disk comparison used to locate them. If $za=zp=s$
and $x\in V$ lies in the cap of this disk cut off by the chord
$ap$ on the side away from $z$, every diameter partner of $x$
must have distance $D$ to both $a,p$. This is the disk cap
lemma \mcode{Top.cap_both}. Its proof compares the disk at $z$
with the disk of radius $s$ through $x$ obtained by moving a
diameter partner towards $x$ on the bisector of two partners.
If one of $a,p$ were at distance at most $s$ from that partner,
the two disk inequalities at $a,p$ would place $x$ strictly
inside the new disk. Three $s$-neighbours would lie on an arc of angle less than $\pi/2$ since $D<\sqrt2s$,
and the middle one would give three intersections of circles
of radii $D$ and $s$.

For two contacts $a,p$ either they are extreme partners of a hub
or there is no intervening vertex of $V$ in this cap. In the
latter case there is no vertex of $R$ there either, by applying
the arc comparison to its mutual $s$-pair and using $z\in Y$.
Thus $a,p$ are consecutive in $C$. A step without a jump has
a common partner, so the step here is open. Each hub and each
open step account for at most one corner by uniqueness on the
indicated side of the chord. This gives $M_{Y,V}(s)-y\le h_f+o_*$.
Combining the bounds and using \eqref{eq:forest} gives
\begin{equation}\label{eq:shortage}
 u+E+1+\mu_1+\mu_2+\tfrac12(i_*+o)
                   \le I+h_f+o_*,
\end{equation}
where
\[
       \mu_1=M_H(D)+o-M_V(s),\qquad
       \mu_2=2b_*-M_{V,R}(s).
\]
Use $o_*\le o\le2j$ and $h_f\le h$.
\end{proof}

Write $\theta_a$ for the opening of the diameter fan at $a$,
putting $\theta_a=0$ at a leaf.
\begin{lemma}\label{lem:span}
The openings and the number of jumps satisfy
\begin{align}
 D\sum_{a\in H}\theta_a+2j\sqrt A&\le\pi D,             \label{eq:span}\\
                  (2j+0.707M_H(D))\sqrt A&\le\pi D .   \label{eq:spread}
\end{align}
\end{lemma}
\begin{proof}
Traverse $V$ alone. At a jump with bases $ab,pq$ on the
successive steps $a,p$ and $b,q$, let
$\gamma=\pi-\ang pab-\ang apq$. It is the angle between the
vectors $b-a,q-p$. The order gives $\gamma>0$, and
\[
 \tfrac12\nn{(b-a)+(q-p)}
      \le\tfrac12(aq+pb)\le s .
\]
Hence $D\gamma\ge2\sqrt A$. On going around the boundary,
the two extreme partner directions at each vertex turn through
$\theta_a$. At a step with a common partner the turn between
the two directions to this partner is part of the fan at that
partner. These parts partition each such fan. At a jump the
turn is $\gamma$. The sum of exterior angles of the polygon
is therefore $2\sum\theta_a+\sum\gamma=2\pi$, the last sum
over the $2j$ jumps. This proves \eqref{eq:span}.

If $a,b$ are adjacent hubs, let $c,d$ be their other extreme
partners. Since $cd\le s$, the identity
\[
        2(c-b)\cdot(d-a)=ac^2+bd^2-cd^2-ab^2
\]
gives $2bc\cdot ad\ge A$. Thus
$D(\theta_a+\theta_b)\ge bc+ad\ge\sqrt{2A}$.
Each opening is used at most twice, proving \eqref{eq:spread}.
\end{proof}

\subsection{Where a surplus can occur}
Let $\tau,\lambda$ count the points of $U$ with respectively
zero and one $t$-neighbours in $X$. Here degrees are taken in
$X$, a change from the cycle argument. We describe the repeated
use of a fan that is possible in the joint count at $s,t$.
A direction $(u,a)$ is a hub $u$ with an extreme partner $a$.
It is terminal if $a$ is a leaf. There are $2(j-I)$ terminal
directions. Say that $z\in X$ uses $(u,a)$ if
\begin{equation}\label{eq:use}
 za=s,\quad zu\le s,\qquad
       \max_{\substack{b\in X:\,ub=D\\ b\ne a}}zb=t .
\end{equation}
The maximum is over a nonempty set. Let $\mathcal K$ consist
of the hubs $a$ with two distinct neighbouring hubs $u,v$
such that each of $(u,a),(v,a)$ is used by a point of $Y$
with at least two $s$-contacts. Let $\mathcal P$ be their
neighbouring hubs, $K=|\mathcal K|$, $p=|\mathcal P|$.
We will always specify the argument when using the same
letters for these counts and their cycle analogues.

At a terminal direction $(a,b)$ write $c$ for the other
extreme partner of $a$. For $S\subseteq X$ let $\mathcal C(S)$
consist of those terminal directions which are used and for which
there exist a fixed corner $z$ at $a$ and $y'\in S$ with
\begin{equation}\label{eq:way}
       ay'=s,\qquad zy'=t,\qquad by'\le cy',
\end{equation}
where the pair $zy'$ is not already counted by \eqref{eq:use}.
In other words there is no direction $(u,v)$ used by $z$
with $uy'=D$. The two sets $\mathcal K$ and $\mathcal C(X)$
measure the double counting at internal and terminal directions.

\begin{lemma}\label{lem:highjoint}
Suppose \eqref{eq:high} holds and either $j\ge3$ or $\nu\ge4$.
Then, with a nonnegative integer $L_0$ specified in
Appendix~\ref{app:estimates}, we have
\begin{equation}\label{eq:highjoint}
 \begin{split}
   2(M(s)+M(t))+4\tau+2\lambda+2Z+2L_0\\
                     {}\le 4n+2K+|\mathcal C(X)|+|\mathcal C(C)|.
 \end{split}
\end{equation}
In particular a fixed corner $z$ at some $a$ and a point $y'\in X$
exist with $ay'=s$, $zy'=t$. We have
\begin{equation}\label{eq:clash}
       D(D-s)<A',\qquad 3(D-s)<2(D-t),\qquad
                            \delta^2+\sqrt3s\delta\le A .
\end{equation}
Every hub with a fixed corner has degree two.
\end{lemma}
\begin{proof}
The count is proved in Lemma~\ref{lem:direction} of
Appendix~\ref{app:estimates}. Since $M(s)+M(t)\ge2n+2$,
it gives
\begin{equation}\label{eq:highloss}
                  2+2\tau+\lambda+Z+L_0\le K+|\mathcal C(X)|.
\end{equation}
A member of $\mathcal C(X)$ gives the stated points directly.
Otherwise take $a_0\in\mathcal K$. For its neighbouring hubs
$u,v$, a corner using $(v,a_0)$ is fixed at $u$, and its
$t$-neighbour in the fan at $v$ is at distance $s$ from $u$.
These local comparisons are included in
Lemma~\ref{lem:direction}. The bisector comparison there gives
$D\cdot az<A'$. Apply \eqref{eq:corner} and
$A'=(s+t)(s-t)<2D(s-t)$ to obtain \eqref{eq:clash}.
Any middle partner of a hub $a$ with fixed corner $z$ is
strictly inside the disk of radius $s$ about $z$, hence at
distance at most $t$ from $z$. But \eqref{eq:corner} gives
$az<7(D-s)/6<D-t$, impossible.
\end{proof}

\subsection{The reduction to three hubs}
The following estimates are the main uses of the shortest
distance in this range. We give the auxiliary counting arguments
in Appendices~\ref{app:estimates} and~\ref{app:components}.
\begin{lemma}\label{lem:manypaths}
If \eqref{eq:high} holds, then $j\le2$ and $\nu\le3$.
\end{lemma}
\begin{proof}
Suppose $j\ge3$. By Lemmas~\ref{lem:widefield}
and~\ref{lem:multicount} in Appendix~\ref{app:estimates},
$\mathcal K\ne\varnothing$. The openings at a vertex of
$\mathcal K$ and its two neighbouring hubs are
$\alpha,\beta,\alpha$ in path order, with $\alpha\ne\beta$.
As in the cycle argument, put
\[
             G=W\cup\{z\in U:\#N_t(z;X)\ge2\},
       \qquad B_0=|G|-M_G(\delta),
\]
where $N_d(z;S)=\{x\in S:zx=d\}$. The following are the
bounds established in Lemma~\ref{lem:multicount}. Write $N$
for the number of exceptional three-vertex stars defined
there, and $J_2$ for the number of hubs with two neighbours
in $\mathcal K$. Then $B_0\ge0$, $K<p$, and
\begin{gather}
 K+B_0<L_0+N+3\lambda+\binom{\lambda}{2}+5\tau,       \label{eq:manyshort}\\
 2+2\tau+\lambda+L_0+N\le K+d_0,                      \label{eq:manylong}
\end{gather}
where $d_0=0$ or $1$ and $d_0=1$ implies $K\le1$.
If $d_0=1$, all terms after 2 on the left of
\eqref{eq:manylong} vanish, contradicting \eqref{eq:manyshort}.
Thus $d_0=0$. The same comparison excludes $K=2,3$.
We have $K\ge4$, and the refined estimates give
\begin{equation}\label{eq:manyjoint}
                 p\le9,\quad 2K\le p+J_2,\quad
               2+2\tau+\lambda+L_0+N+J_2\le K .
\end{equation}
Write $v_0=2\tau+\lambda+L_0+N$. These inequalities give
$v_0\le2$, since $K\ge4$, $v_0\le K-2$, and
$K+v_0\le p-2\le7$. If $v_0\le1$ the right side of
\eqref{eq:manyshort} is at most three, so $v_0=2$.
Consequently $p\ge8$ and $B_0<4$.
But each of the $p$ hubs in $\mathcal P$ has a distinct fixed
corner in $G$ of shortest degree at most one in $G$.
All other degrees in that graph are at most two.
This gives $2B_0\ge p$, a contradiction.

Now suppose $j\le2$ and $\nu\ge4$. The same argument applies
to the unequal openings in the absence of a nonfixed centred
contact. The equal-opening case and the case of such a contact
are excluded in Lemma~\ref{lem:coverlarge}. Thus $\nu\le3$.
\end{proof}

A cover of the spine by at most three vertices has at most
six incident edges counted with multiplicity, losing at least
one for each isolated edge. From \eqref{eq:spine} and
Lemma~\ref{lem:scount} we obtain
\begin{equation}\label{eq:pocket}
                 h+j+I\le6,\qquad u+E\le5 .
\end{equation}

\begin{lemma}\label{lem:threepath}
Under \eqref{eq:high}, $j=1$ and $h=3$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:pocketscale} in Appendix~\ref{app:components},
$t>0.58D$ and $A'\le\sqrt3t\delta+\delta^2$.
Lemma~\ref{lem:disconnect} excludes $j=2$. As $j=1$,
the two separated diameters of Proposition~\ref{prop:prelim}
force a path of at least four edges. Indeed, the shortest path
containing both has at least two edges between them. Thus
$h\ge3$. By \eqref{eq:pocket} we have $h\le5$.
Lemma~\ref{lem:fourfive} excludes four and five.
\end{proof}

\section{The path on five vertices}\label{sec:three}
By Lemma~\ref{lem:threepath} the spine has the form
\begin{equation}\label{eq:barepath}
                         b,\ u,\ a,\ v,\ c
\end{equation}
in path order. Thus $bu=ua=av=vc=D$.
There may still be middle partners. The terminal directions are
$(u,b)$ and $(v,c)$. In particular $K\le1$, since only $a$ has
two hub neighbours. We first show that the extra vertices of the
outer set $C$ are absent.

\begin{lemma}\label{lem:wet}
In \eqref{eq:barepath}, $R=\varnothing$.
\end{lemma}
\begin{proof}
Suppose $R\ne\varnothing$. The two jumps on $V$ alone are paired.
In the order on $C$ there is a transition from $V$ to $R$, and
its opposite transition also goes from $V$ to $R$. Thus no
open step remains, by \eqref{eq:opens}. Every double $s$-contact
in $Y$ is a fixed corner. The local ray conditions of
Appendix~\ref{app:components} hold here. In particular if $z\in T$
has an $s$-contact at one end of a diameter, equality at $t$ at
the other end would force a second $s$-contact. The resulting
fixed corner would require an $s$-chord in a diameter fan,
whereas all fan chords are at most $t$ in the presence of $R$
(\mcode{HighThird.wet_local}).

By \eqref{eq:localtwo}, $K=1$ and both terminal directions
must be retained. Consequently $a\in\mathcal K$,
$uc=bv=s$, $ab=ac$, and $uv\cdot bc=A$.
Choose orientation so that the step following $u$ is $u,x$
and the paired step is $b,y'$, with $x,y'\in R$. The last
step before $v$ on the opposite side supplies $p\in R$.
In units with $s=1$ the contacts give
\begin{align}
 bx=cp=xy'=uy'&=1,\qquad ax=ap=t,\qquad xv\ge t,\notag\\
 xp&=1,\qquad ay'=bc,                                  \label{eq:wetcontacts}\\
 mu&=1,\qquad mx=mv=t\quad\text{for some }m\in T.\notag
\end{align}
To see the effect of retaining the directions, the base opposite
$ub$ has length $s$, so there must be a centred contact on $ub$.
The only partner of $a$ other than $u$ available to the central
ray is $v$. This gives $m$ and the equalities at $x$ in
\mcode{WetThree.marker} and \mcode{WetThree.other_offset}.
Reflecting the argument gives the contacts at $p$. If the
$s$-partner of $p$ at the opposite step is $x$, then $xp=1$.
Otherwise the crossing inequality with this partner and $v$
gives $xp>t$ from $xv\ge t$ and hence $xp=1$.
The witness in \eqref{eq:way} must be $y'$ by the order of the
two steps. Together with $c$ it is on the circles of radii
$1,t$ at $u$ and its fixed corner. Reflection in the line of
these centres exchanges $a,b$ and $c,y'$, giving $ay'=bc$.
These are the two comparisons in \mcode{WetThree.across_inner}
and \mcode{WetThree.across_tip}.

Let $g=uv$, $k=bc$, $\eta=t^2$ and $\xi=xv^2$ in these units.
The trapezoid is symmetric about the perpendicular bisector
of $uv$, which contains $a$. The two points $x,p$ are reflections
of one another in this line, by $ax=ap$ and $bx=cp$ and the
side condition at the two steps (\mcode{WetThree.reflected}).
Since $xp=1$,
\[
             D^2=1+gk,\quad ux^2=\xi-g,\qquad
             0<g<1,\quad k>0,\quad 0<\eta<1 .
\]
Either $\xi=\eta$ or $\xi=1$. In the latter case $p$ and $y'$
are both at distance one from $u$ and $x$. Their two possible
positions are more than one apart since $ux\le1$, while
$p,y'\in B$. Thus $p=y'$ and $\eta=k^2$.

Here is a short elimination using only four planar determinants.
Write
\[
 \begin{split}
 \Delta(Q,L,H,B',C',E')&=
  4QLH+XYZ-QZ^2-LY^2-HX^2,\\
 X&=Q+L-B',\quad Y=Q+H-C',\quad Z=L+H-E'.
 \end{split}
\]
For the six squared distances $12,13,14,23,24,34$ of four
planar points this is four times a Gram determinant, hence zero.
Put $h'=1+gk$ and $l=\xi-g$. The quadruples
$(u,v,x,a)$, $(u,v,x,b)$, $(u,v,x,m)$ and $(u,x,a,y')$ give
respectively the four vanishing polynomials
\begin{align*}
 P_1&=\Delta(g^2,l,h',\xi,h',\eta),&
 P_2&=\Delta(g^2,l,h',\xi,1,1),\\
 P_3&=\Delta(g^2,l,1,\xi,\eta,\eta),&
 P_4&=\Delta(l,h',1,\eta,1,k^2).
\end{align*}
If $\xi=\eta$, then $P_3=-\eta(\eta-1+g-g^2)(\eta-(1+g)^2)$,
so $\eta=1-g+g^2$. We now have the following two computations
in $\mathbb Q[g]$. Write $R_{ij}=\operatorname{Res}_k(P_i,P_j)$,
taking the resultant after substitution.
\[
\begin{array}{@{}llc@{}}
\toprule
 \text{substitution} &\text{resultants}&\text{monic gcd}\\
\midrule
 \xi=\eta=1-g+g^2 & R_{12},R_{14}&g^8(g-1)^4\\
 \xi=1,\ \eta=k^2 & R_{12},R_{13}&g^8\\
\bottomrule
\end{array}
\]
These entries may be obtained by the Sylvester determinant and
ordinary polynomial division. A common root would make the
corresponding gcd vanish, impossible for $0<g<1$.
For an independent check, the formal proof uses explicit polynomial
combinations giving $11692361g^4k(1-g)^3=0$ and $83g^3k^4=0$,
respectively. The calculation of the two gcds is included in
\mcode{finite_checks.py}.
\end{proof}

\subsection{The count when the outer set consists of diameter endpoints}
We now have $C=V$, $T=B$. The local count must be modified since
a fan can have a chord of length $s$. We give the version needed
in the proof, retaining the equality information at the two jumps.

\begin{lemma}\label{lem:drybudget}
For the path \eqref{eq:barepath} with $C=V$,
\begin{equation}\label{eq:drybudget}
 \begin{split}
  2(M(s)+M(t))+4\tau+2\lambda+2L_0
                \le4n+2K+|\mathcal C(X)|+|\mathcal C(V)|.
 \end{split}
\end{equation}
If equality holds, the sum of the weights at each step in
the table of Lemma~\ref{lem:direction}, with the enlarged sector
of Appendix~\ref{app:components}, is at least two.
\end{lemma}
\begin{proof}
We indicate precisely which geometric tests replace the local
ray conditions. The two end chords $ab,ac$ are at most $t$
by the comparison at a diameter leaf (\mcode{BareThree.ab_t}).
Among $u,v,b,c$ at most three non-diameter edges have length
$s$. Otherwise $uv\cdot bc=D^2-s^2=s^2$, impossible.
Consequently $M_V(s)\le v-2$ when $v=5$, and the same bound
holds for $v\ge6$ by \eqref{eq:vvvr}. As
$M(s)\le M_V(s)+y+h_f+o_*$, we have
\begin{equation}\label{eq:dryfloor}
                            u+3\le h_f+o_* .
\end{equation}
Here and below $u$ in a cardinality expression means $|U|$.

For a point with only one $s$-neighbour, the opposite end of
any diameter through that neighbour has distance strictly less
than $t$. The middle-ray test (ii) of Appendix~\ref{app:components}
is needed only for points with at most one $s$-contact and
extreme rays whose targets do not form a diameter. These two
restrictions are proved by projecting at a partner of the middle
point on the fan. In the case when two partners themselves are
at distance $s$ the two ordered comparisons are
\mcode{Top.dry_tilt} and \mcode{Top.dry_down}.

The remaining test concerns $z\in U$ with $za'=zb'=t$ and
$a'b'=D$. No third point of $X$ is at distance $t$ from $z$.
Indeed any third ray would be strictly between the two, in
a sector of angle less than $2\pi/3$, since $t>0.58D$.
If its target belongs to $B$, the order and the disk at its
$s$-contact, when present, exclude it (\mcode{unused_edge}).
For a target in $V$, the projection prohibits a common
$s$-neighbour in $B$ on the corresponding pair of endpoints
(\mcode{unused_miss}). Applying this on the two sides of the
fan contradicts \eqref{eq:dryfloor}. This is the count in
\mcode{unused_three}. In particular such a pair at $z$ creates
no additional term in the first row of the weight table.

With these tests, the demand and the bounds
\eqref{eq:band}--\eqref{eq:seat} apply with the enlarged sector.
For the two $s$-contacts one uses the fixed-corner comparison
directly, and for a single $s$-contact the restricted middle-ray
test suffices. The resulting bounds are \mcode{HighThird.dryReserve},
\mcode{DryRay.seat_and_arm} and \mcode{DryRay.debt_total}.
Summation gives \eqref{eq:drybudget}, with $Z=0$. In the
equality case the table has total weight $4j+2P_0$, equal
to the sum of the step bounds in \eqref{eq:band}. Each bound
is therefore attained. Both endpoints of every step are in $V$,
so each step receives at least two.
\end{proof}

\subsection{Equality at both ends}
\begin{proof}[Proof of Proposition~\ref{prop:large}]
Suppose \eqref{eq:high} holds. By Lemmas~\ref{lem:threepath}
and~\ref{lem:wet} we have the path \eqref{eq:barepath} with
$C=V$. Orient the order so that the jump has steps $u,c$ and
$b,v$, with bases $ub,cv$. These steps are determined by the
two extreme leaves, since middle partners occur strictly inside
their fans. Let $y'$ be the witness in \eqref{eq:way} for
$(u,b)\in\mathcal C(X)$, and let $w'$ use this direction.
The possible pairs $(y',w')$ satisfy one of the three conditions
\begin{equation}\label{eq:threeplaces}
\begin{array}{ll}
 y'=v,\quad w'=c,&\\
 y'=v,\quad w'\in Y,\quad w'b=w'v=s,&\\
 w'=c,\quad y'\in Y,\quad y'u=y'c=s.&
\end{array}
\end{equation}
Indeed $y'w'>t$ by the opposite signs of the two determinants
at the fixed corner (\mcode{Way.dry_apart}). Since $\diam B\le t$,
one lies in $V$. The order at the step then determines which
of $v,c$ it is. If the other is in $B$, the strict lower bound
on their distance forces equality at $s$. This proves
\eqref{eq:threeplaces}. In particular, if $uv\ne s$, only the
last case is possible. It gives $bc=s$ and $ac=t$, since
the fixed fan at $u$ has no middle partner and $c$ uses $(u,b)$.

Suppose first $K=1$. By \eqref{eq:drybudget} at least one
terminal direction lies in $\mathcal C(X)$, say $(u,b)$.
The double use at $a$ gives
\[
             uc=bv=s,\quad ab=ac,\quad uv\cdot bc=A
\]
as in Lemma~\ref{lem:wet}. The corner $z$ at $u$ has $zc=t$.
If $uv=s$, then $zv\le t$, since $z$ already has its two
$s$-contacts. With origin $u$, the bisector $z$ is a positive
multiple of $a+b$, but
\[
 z\cdot v\ge z\cdot c,\qquad
 (a+b)\cdot v=(D^2+s^2)/2<D^2\le(a+b)\cdot c .
\]
This excludes $uv=s$. Therefore $bc=s$ and $ac=t$ by
\eqref{eq:threeplaces}.

Put $b,c$ at $(\pm s/2,0)$. The bases of the isosceles trapezoid
have lengths $s,A/s$, so the other two vertices have height
\[
                   H'=\sqrt{D^2-D^4/(4s^2)}>D/\sqrt2
\]
above this axis. The point $a$ lies on the bisector. Its ordinate
is $H'-\sqrt{D^2-(A/(2s))^2}$ since the other intersection
would have distance greater than $D$ from $b$. Its absolute
value is at most $0.293D$. Consequently
\[
            ac^2\le s^2/4+(0.293D)^2<(0.58D)^2<t^2,
\]
a contradiction. This proves $K=0$.

Now both terms $|\mathcal C(X)|,|\mathcal C(V)|$ in
\eqref{eq:drybudget} are at most two. Thus equality is
necessary, both terms are two, and in particular \eqref{eq:threeplaces}
can be applied at each end with the witness in $V$. We obtain
\begin{equation}\label{eq:gate}
 uv=s,\qquad
        bc=s\quad\text{or there are double $s$-corners
                         at both steps }u,c\text{ and }b,v .
\end{equation}

We spell out how the equality in the weight count is used at
the step $u,c$. The first row is excluded because $v$ is at
distance at least $s$ from both targets, by the disk comparison
in \mcode{DryRay.clear_s}. The reversed mixed row would require a
centred contact, since $vu=s$. The opposite endpoint $v$ would
then be a leaf, impossible. An open double contact contributes
at most one since $vu=s$. Thus there must be a forward mixed
row. In general such a row either requires $bc<s$ with no
open corner on $u,c$, or gives a centred contact
(\mcode{DryBand.center_or}). The former is excluded by
\eqref{eq:gate}. The centred contact supplies $z',x$ with
\[
        z'u=s,\qquad z'c=z'x=t,\qquad bc=bx=s,
\]
and $z'u$ strictly between $z'x$ and $z'c$. Its weight is at
most one since $bc=s$. Equality in the step bound therefore
also gives $w'\in Y$ with $w'u=w'c=s$ and an inner $t$-neighbour.

Now both cross pairs are of length $s$. The inner neighbour of
$w'$ has distance $s$ from both $b,v$ by the two disk comparisons
at $w'$ (\mcode{DrySlot.hit}). The paired-corner inequality
gives $12A'\le7A$ (\mcode{DrySlot.squeeze}). If $xc\ne D$,
then $xc\le s$ and the sector between $z'x,z'c$ is acute in
the mixed-row comparison, which gives $12A'>7A$.
Thus $xc=D$ by \mcode{DryCenter.skew}. Since $c$ is a leaf,
$x=v$, and so $bv=s$. Reversing the path gives $uc=s$.
We have proved $uv=bc=bv=uc=s$. The trapezoid product yields
$D^2-s^2=s^2$, contrary to Proposition~\ref{prop:prelim}.
\end{proof}

\section{The case of the smaller third distance}\label{sec:small}
We now suppose that
\begin{equation}\label{eq:low}
                          D+t<2s .
\end{equation}
In this range an $s$-edge entering a fan is expensive in terms
of the shortest distance. We first use this to rule out every
fixed corner. Thereafter the decisive count is at the other end of
the scale, on circles of radius $t$.

\begin{proposition}\label{prop:small}
Under \eqref{eq:bad} and \eqref{eq:low}, $C=V$ consists of the six
endpoints of three disjoint diameters. For each two of the diameters,
the two sides of their quadrilateral which are not sides of the
hexagon have length $s$. Some $z\in U$ is at distance $t$ from
exactly one endpoint of each diameter.
\end{proposition}

\subsection{Isolation}
\begin{lemma}\label{lem:isolation}
With the notation of \eqref{eq:shortage},
\begin{equation}\label{eq:isolation}
 h_f=0,\qquad u+E+\mu_1+\mu_2<I,\qquad
 D-s<\delta,\qquad A<\delta^2+\sqrt{4s^2-t^2}\,\delta .
\end{equation}
Moreover, if $ab=D$, then $\min(ax,bx)\le t$ for every $x\in X$.
If $ax=s$ and $x\in T$, then $bx<t$. In particular $D^2\le s^2+t^2$.
\end{lemma}

\begin{proof}
The two steps of a paired open jump cannot both have open corners.
Indeed the two corners stand on opposite sides of the common diameter
line, at distance $s$ from the respective ends. Their distance is at
least $2s-D$ by the cosine rule (the minimum for the two directed
radii occurs when both point along the diameter towards one another).
This contradicts $\diam T\le t$. Thus $2o_*\le o$ and
\eqref{eq:shortage} will give the strict inequality as soon as
$h_f=0$.

Here are the shortest-distance estimates for this step. Call the
inequality
\begin{equation}\label{eq:lowthin}
                    \delta^2+\sqrt3s\delta\le A
\end{equation}
the smallness condition. We show that it implies
\begin{equation}\label{eq:rim}
                       A'\le\sqrt3t\delta+\delta^2 .
\end{equation}
We detail the count, specifying the local angle tests used in it.
Under \eqref{eq:lowthin}, $t+\delta<D$ and $2\delta<s$. At $a\in V$
the numbers of $\delta$-neighbours in $V,B$ and of $s$-neighbours
in $C$, respectively, satisfy
\[
  d_\delta(a,V)+2d_\delta(a,B)+2d_s(a,C)
                    +2\ind_{\{a\text{ has a fixed corner}\}}\le4 .
\]
For clarity, the local tests here are as follows. A shortest neighbour
in $V$ forces $a$ to be a leaf with no shortest neighbour in $B$,
with at most two in $V$ and at most one $s$-neighbour in $C$.
With a shortest neighbour in $B$ there is at most one such neighbour,
and either $a$ is a leaf with at most one $s$-neighbour in $C$ or it
has a fixed corner and none in $C$. In the remaining case use
$d_s(a,C)\le2$ and the absence of such neighbours at a fixed hub.
The projection tests for these alternatives are
\mcode{LowSmall.pin_spend} and its preceding lemmas.
Summing and using the $s$-count with $2o_*\le o$ gives
\[
 M_V(\delta)+M_{V,B}(\delta)+2u+2+h\le v+h_f,\qquad
 M_B(\delta)\ge w+3u+3 .
\]
The second inequality uses \eqref{eq:bad} at $\delta$.

Two points of $W$ at distance $\delta$ have a common $s$-neighbour.
Each has at most two shortest neighbours in $W$, and at most one in
$U$. At $x\in U$ the six vertices of a regular hexagon of radius
$\delta$ about $x$ cannot all belong to $W$. These are the short
chord and hexagon tests in \mcode{RimGap}. Consequently $u\ge2$,
since for $u\le1$ we would have $M_B(\delta)\le w+5u$.
Also $u<j$ by the first $s$-count with $2o_*\le o$ and
$h_f\le h$ (use the two available outer $s$-incidences per vertex,
both absent at a fixed hub). Hence $j\ge3$.

Let $W_1$ consist of the points of $W$ with a unique $s$-neighbour,
and let $h_1$ count the different neighbours so obtained.
When $j\ge3$ both ends of a shortest pair in $W$ belong to $W_1$,
by the common-support comparison \mcode{RimGap.short_one}.
On each supporting circle the points in question are in a short arc,
and shortest pairs are consecutive. Thus $M_W(\delta)+h_1\le|W_1|$.
For $x\in U$ write $i_x=d_\delta(x,U)$, $j_x=d_\delta(x,W_1)$,
and let $U_*=\{x\in U:j_x\ge2\}$. We have
\[
             i_x+2j_x\le 6+j_x\ind_{\{x\in U_*\}} .
\]
Only $j_x=1$ needs checking. If $i_x=5$ the hexagon would give
the point of $W_1$ a second shortest neighbour in $U$. Adding and
using $M_{W\setminus W_1,U}(\delta)\le w-|W_1|$ gives
\begin{equation}\label{eq:multiu}
                    M_{U_*,W_1}(\delta)\ge2h_1+6 .
\end{equation}

For the opposite bound, suppose \eqref{eq:rim} fails. For a fixed
support $p$, consider the paths $x,w',p$ with $x\in U_*$,
$w'\in W_1$, $xw'=\delta$, $w'p=s$. The angle comparison in
\mcode{SupportPath.orientation} places every other first vertex
on the same strict side of $xp$, with the side depending on $x$.
Here the strict inequality being used is
$s^2-t^2>\sqrt3t\delta+\delta^2$.
There are at most two choices of $x$, since all such rays at $p$
are then extreme. More explicitly, the comparison assigns a sign
to each $x$ and two points with the same sign contradict antisymmetry
of oriented area. The same comparison of the two circles at $x,p$
gives at most one $w'$ for each $x$. This gives at most $2h_1$
paths, contradicting \eqref{eq:multiu}. This proves \eqref{eq:rim}.

Put $d=D-s$. From \eqref{eq:low},
\[
                 A'>(3s-D)d=A-2d^2>\sqrt3td+d^2 .
\]
If $\delta\le d$, \eqref{eq:lowthin} holds and \eqref{eq:rim} fails.
Thus $\delta>d$. Moreover
$\sqrt{4s^2-t^2}>\sqrt3t+2d$ by squaring. Together with
\eqref{eq:rim} this gives $A<\delta^2+\sqrt{4s^2-t^2}\,\delta$
in the small case, and the same conclusion is immediate otherwise.
A fixed corner at $a$ with partners $b,c$ would satisfy
\eqref{eq:lowthin} by \eqref{eq:corner}, so $j\ge3$ and $bc\le t$
by the common-partner bound. But then
$A=az^2+az\sqrt{4s^2-bc^2}$ contradicts the strict bound just obtained.
This proves \eqref{eq:isolation}.

In particular there is an isolated edge, and $j\ge2$ since there
are separated diameters. The remaining local comparisons are
\mcode{LowThird.mixed} and \mcode{LowThird.opposite}.
The first excludes $ab=D$, $ax=s$, $bx>t$.
For $j\ge3$ this follows from the comparison with a third component.
For $j=2$ one distinguishes $R\ne\varnothing$ and $R=\varnothing$,
in the latter case using the spine according as it has at least
eight vertices or fewer. Together with the bound $bx\le t$ for two
diameter partners of $a$, this proves the minimum assertion.
For $x\in T$ equality in the mixed comparison is excluded by
looking on the side of $ab$ facing $x$. A vertex of $C$ on the
opposite arc must be at distance $s$ from $x$ by disk support,
and comparison at the extreme partner excludes equality.
Finally apply \eqref{eq:four} to two separated diameters. At least
two of the four sides have length at most $t$ and the others have
length at most $s$. Thus $2D^2\le2t^2+2s^2$.
\end{proof}

\subsection{Pairs on one side of a diameter}
We give the count which replaces Proposition~\ref{prop:outerhigh}.
Its purpose is to leave only points of $U$ with at least two outer
contacts to be considered. Throughout, $\sum_{ab}$ denotes a sum over
\emph{ordered} diameters. A side of $ab$ means the side containing
the open arc from $a$ to $b$ in a specified direction $e$ around $C$.
Switching $e$ to $-e$ reverses the order.

Make a list of pairs $(z,w)$ on this side with $zw\in\{s,t\}$.
For the first column require one of the following conditions.
\begin{enumerate}[label=(\roman*),nosep]
\item $z$ immediately precedes $b$ in $C$ and $az\in\{s,D\}$.
\item $z\in Y$, $az=s$, and either $b$ is the first diameter
partner at $a$ or it is the last and $az$ lies strictly between
two diameter rays at $a$.
\end{enumerate}
For $w$ impose the reversed conditions at $(b,a,-e)$.
If $az=s$, keep only a closest choice to $b$ among all points
of $T$ on this side at distance $s$ from $a$ and the immediate
predecessor of $b$ if eligible by length. Apply the same rule in
the other column. By strict order on a circle each column of the
retained list has at most one entry of each length.

Call a point of $Y$ with one $s$-neighbour a singleton. If $(z,w)$
was discarded because of the test at $w$, then $z$ is a singleton
and determines $a,b,e,w$ uniquely, by \mcode{LowExtra.unique}.
Include all such $z$ in a set $Q_0$, allowing both directions.
Let $Q$ be $Q_0$ together with the singletons whose $s$-ray at
their neighbour is strictly between two diameter rays. Let $P$ be
the remaining singletons. Write $L_e(a,b)$ for twice the size
of the retained list less one for each column using a point of
$Q\setminus Q_0$ with the intervening ray just specified. Put
\[
              r_{ab}=4-L_e(a,b)-L_e(b,a).
\]
This is independent of $e$ and nonnegative. In fact the four
combinations of lengths cannot all occur on one side
(\mcode{LowRow.no_rectangle}). If a column changes length the other
side is empty. If both columns change length both deductions
apply. Thus three rows cost at most four, as do two rows. With
both sides occupied each has at most one row.

Let $N$ count unordered $t$-edges meeting $T$ which occur on
any of the original lists. Diameter frames also occur on these
lists. Counting the retained entries and using uniqueness for
the discarded entries gives
\begin{equation}\label{eq:lowrows}
        4N+4B_D+\sum_{ab}r_{ab}\le8M(D)+4|Q|.
\end{equation}
In this sum each list occurs twice. A singleton with an intervening
ray has only the two extreme partners available in the second
rule, so that its deductions total at most four. The full incidence
count is \mcode{LowThird.pay_sum}.

For $z\in T$ write $O_z$ and $L_z$ for the sets of $t$-neighbours
in $C$ and $T$ after removing the $N$ edges. For $z\in Q$ both
are empty. For $z\in U$ no edge was removed. Say that $z$ is
extreme if it is never strictly between two other members on the
short arc occupied by some $L_x$. Put
\[
 \sigma_z=\begin{cases}
      \min(2,|L_z|)&\text{if $z$ is extreme},\\
      2\ind_{\{L_z\ne\varnothing\}}&\text{otherwise}.
 \end{cases}
\]
As in Lemma~\ref{lem:inner}, $\sum|L_z|\le\sum\sigma_z$. Indeed
each $L_z$ contains at most two extreme points, and a nonextreme
point has degree one. Write $S=\{z\in P:O_z=L_z=\varnothing\}$
and set
\[
 n_z=\max\{0,\ \sigma_z+2|O_z|-2\ind_{\{z\in P\}}
                                  -4\ind_{\{z\in U\}}\}.
\]
Define $d_z=n_z$, except that if $n_z>0$ and some $w\in L_z\cap P$
has $O_w=\varnothing$ and $|L_w|=1$, decrease $d_z$ by one.
Such a $w$ is extreme by the support comparison in
Lemma~\ref{lem:inner}, and serves only one $z$. Hence
\[
 \sum_{T}(\sigma_z+2|O_z|)+2|S|\le\sum_T d_z+2|P|+4u .
\]
Combining this with \eqref{eq:outer}, \eqref{eq:lowrows},
$M(s)=M_C(s)+2y-|P|-|Q|$ and \eqref{eq:bad} gives
\begin{equation}\label{eq:invoice}
 8+4|S|+\sum_{ab}r_{ab}+4P_0+4Z\le4A_2+2\sum_T d_z .
\end{equation}

\subsection{The contribution of a jump}
For $z\in U$, call a pair $a,b\in O_z$ enclosing if $L_z$ is
nonempty and all rays from $z$ to $L_z$ are strictly between
$za,zb$ in a sector of angle at most $\pi/2$. Put
\[
 \Omega=\{z\in U:d_z>0\}\setminus
 \{z\in U:|O_z|\le2\text{ and some pair is enclosing}\}.
\]
A point of $\Omega$ has $|O_z|\ge2$ since $\sigma_z\le2$.

\begin{lemma}\label{lem:residual}
There are nonnegative integers $m_{ab}=m_{ba}$, defined below,
such that
\begin{equation}\label{eq:residual}
                  8+\sum_{ab}m_{ab}\le2\sum_{\Omega}d_z .
\end{equation}
In particular $u\ge1$ and $I\ge2$.
\end{lemma}

\begin{proof}
We give the local inequalities and their summation. For a jump with
steps $(a,b),(p,q)$ and bases $ap,bq$, let $J_e(a,b)$ consist of
the following contributions.
\begin{itemize}[nosep]
\item Include $d_z$ for $z\in T$ on the inner side of $ab$ with
$a\in V$, $za=s$, $zb=t$ and $pb\le t$. Include also the reversed
term at $(b,a,-e)$ with $aq\le t$.
\item Include $d_z$ for an open corner on $ab$.
\item Include $\sigma_z$ for each $z\in U$ enclosed by $a,b$
in the indicated order.
\end{itemize}
Here ``inner side'' means the side containing the remaining
vertices of $C$. Every positive term outside $\Omega$ is covered
by these sums over steps. For a singleton an unlisted outer
$t$-contact has to be next to its $s$-neighbour, since passing a
farthest partner would put that pair on a list. Without an outer
contact $\sigma_z\le2$ suffices. A double contact is an open corner
since $h_f=0$. For an enclosing pair choose the bounding rays
next to the inner contacts. Disk support makes these a jump.
These are the three alternatives in \mcode{LowThird.total_cover}.

Let $\chi_e(a,p)$ be one if this jump has $a,b\in V$,
$aq,pb\le t$, with $pb=t$ if there is a corner on $ab$ and $aq=t$
if there is a corner on $pq$. Set it to zero otherwise. The
comparison for paired steps is
\begin{align}
 J_e(a,b)+J_e(p,q)
 &\le 2\bigl(\ind_{\{aq<t\}}+\ind_{\{pb<t\}}\bigr)
                     +\chi_e(a,p)+\chi_{-e}(b,q). \label{eq:lowpair}
\end{align}
We recall the division into cases in \mcode{Jump.low_pair}.
If $aq=s$, the left side is at most $2\ind_{\{pb<t\}}$.
The case $pb=s$ is symmetric. Otherwise both cross pairs are at
most $t$. On either side a singleton with $za=s$, $zb=t$ and
$L_z\ne\varnothing$ forces $pb<t$ and excludes a corner on that
side. Indeed a second point of $T$ at distances at least $s,t$
from $a,b$ would be more than $t$ from the inner neighbour of $z$.
An enclosing pair excludes both sorts of marks by the same
middle-ray comparison. If there is a corner, the opposite side
has none. In counting a corner against an enclosing pair one
uses the one-unit decrease in the definition of $d_z$ when the
inner edge has a free singleton at its other end. The inequalities
for the cases with and without a corner are
\mcode{Jump.low_corner_pair} and \mcode{Jump.low_plain}.

Sum \eqref{eq:lowpair} over all directed steps and use the pairing
in Lemma~\ref{lem:jumps}. From \eqref{eq:invoice} we obtain
\begin{equation}\label{eq:afterjumps}
 8+4|S|+\sum_{ab}r_{ab}
 \le\sum_{ab}(\chi_e(a,b)+\chi_{-e}(a,b))+4A_2+2\sum_\Omega d_z .
\end{equation}
Suppose $j,r\le2$. The bounds
\mcode{LowThird.room_of_unused} and \mcode{LowThird.tiny_limit}
give $U=\varnothing$ and $\sum(\chi_e+\chi_{-e})\le\sum r_{ab}$.
But $A_2\le1$, which is impossible.

For $j\ge3$ or $r\ge3$ use the configuration of
Lemma~\ref{lem:double}. In the notation there, put $\eta_e(a,y')=1$
if $a,p,z$ and $y',b,x$ occur as the two consecutive triples for
such a configuration, with the two jumps on either side of $pb$.
Otherwise put $\eta_e(a,y')=0$. Each doubly used $s$-base gives
at least four terms in $\sum_{ab}(\eta_e+\eta_{-e})$.
The two steps of a jump determine one another, so the base is
recovered from the specified oriented end and direction.
For a leaf $a$ put $\lambda_a=1$ if $az=s$ for some $z\in S$,
and set $\lambda_a=0$ in all other cases. Define
\[
 m_{ab}=r_{ab}+2(\lambda_a+\lambda_b)
   -\sum_{f\in\{e,-e\}}(\chi_f(a,b)+\eta_f(a,b)).
\]
This expression is symmetric. The local bound $m_{ab}\ge0$
is \mcode{LowThird.pay_ticket}. We include the projection argument
for the exceptional case of that bound.

A term of type $\eta$ leaves at least two units of $r_{ab}$.
The same bound suffices for type $\chi$ when neither first
column changes length on the two sides, after allowing reversal.
When a column changes length only one unit is required. The
possible failure of the bound with $\lambda$ omitted gives,
after relabelling, a jump $(a,b),(p,q)$, with a point $z$ between
diameter rays at $a$ and two points $w',x$ giving respectively a
retained and a discarded pair with $z$. Here $p$ is a leaf.
If $\lambda_p=0$, the consecutive contacts force
\[
 ap=bq=D,\quad aq=t,\quad pb,ab,pq\le t,\quad
 pw'=px=qx=s,\quad zw'=zx=qw'=t,\quad az=s.
\]
In fact $w'$ has no remaining inner neighbour. Unless $qw'=t$
it belongs to $S$. The order then gives $qx>qw'$, hence $qx=s$,
and the corner on $pq$ forces $aq=t$.

Use $p$ as origin, and put $c_0=pq$, $l=pz$, $P'=D^2-t^2$,
$A_0=q\cdot a$, $F=a\cdot z$, $V'=q\cdot z$. With the prescribed
orientation $Y'=[q,a]>0$ and $S'=[a,z]>0$. Projection on $pq$
gives $2A_0=c_0^2+P'$ and $P'\le c_0t$, the latter by comparing
$a,b$. Since $c_0\le t$ this gives $D^2\le2t^2$ and
$2A_0^2\le c_0^2D^2$ by expanding $(t-c_0)(c_0t-P')\ge0$.
Thus $Y'\ge0.70Dc_0$. By \eqref{eq:isolation} and $l\ge\delta$,
\[
        (A+l^2)^2<(4D^2-t^2)l^2 .
\]
Indeed this is equivalent to $(A-l^2)^2<(4s^2-t^2)l^2$,
using $l\le t$ for the negative side. Hence $S'>tl/2$ and
$F<0.94Dl$. The common chord $w'x$ gives
\[
 (A'+l^2)V'=l^2(c_0^2+A'/2).
\]
As $A'+l^2\le2sl$ and $sP'\le2DA'$ by \eqref{eq:low}, this
gives $DV'\ge l(c_0^2/2+P'/8)$. On the other hand,
\[
 D^2V'=A_0F-Y'S'<Dl(0.94A_0-0.35c_0t)
                  \le Dl(c_0^2/2+P'/8),
\]
a contradiction. This is the last case of the bound on $m_{ab}$.

Since each $z\in S$ has one $s$-neighbour and a leaf has one
diameter partner, $\sum_{ab}2(\lambda_a+\lambda_b)\le4|S|$.
Substitution in \eqref{eq:afterjumps} proves \eqref{eq:residual}.
Now $\Omega\ne\varnothing$, so \eqref{eq:isolation} gives $I\ge2$.
\end{proof}

\subsection{Three contacts on a circle}
Fix $z\in U$. A \emph{contact} is a point of $X$ on the circle
of radius $t$ about $z$. Call $x\in O_z$ a middle contact if there
are contacts $p,q$ with $x$ strictly on their minor arc and
$\angle pzq\le\pi/2$. The following rule will be used twice.

\begin{lemma}\label{lem:mid}
A middle contact belongs to $V$ and has only one neighbour at
distance $t$ in $U$. If $pq\le t$, every diameter $xa$ satisfies
$m_{xa}\ge1$, and $m_{xa}\ge2$ when $p,q\in C$. For middle
contacts witnessed by such short chords, the two ends of a
diameter cannot both be middle contacts, even for different $z$.
\end{lemma}

\begin{proof}
For a supporting neighbour of $x$ the disk comparison used in
Lemma~\ref{lem:inner} forces both $p,q$ to be at distance greater
than $t$ from that neighbour. If the support is at distance $s$
and is a mutual farthest neighbour, we obtain three intersections
of two different circles. Thus $x\in V$. Applying the arc
observation with a second centre of radius $t$ proves uniqueness.
For a diameter $xa$, the lengths $ap,aq$ are in $\{s,D\}$ and
at least one is $s$, again by intersection of circles.
An $s$-neighbour $b$ of $x$ must have $bp=D$ or $bq=D$ by
the same comparison. Suppose $bq=D$. The middle-ray comparison
gives $bp\le t$, since otherwise $bx>s$.

Here is the calculation which makes the restriction $pq\le t$
useful. Suppose also $aq=s$. The equal diagonals $ax=bq=D$
and the equal sides $aq=bx=s$ give reflection symmetry in the
perpendicular bisector of $xq$. With $z$ as origin put
\[
 U'=[x,q],\qquad V'=[p,x],\qquad W'=[p,q],
\]
all positive. We have $V'q+U'p=W'x$. Taking the scalar product
with $x$ gives $W'<V'+U'$. Squaring, using $2p\cdot q\ge t^2$,
gives $W'^2\ge V'^2+U'^2+U'V'>V'^2+U'W'$.
Write $B'=a\cdot x=b\cdot q$, $A''=a\cdot q=b\cdot x$.
Then $A''>B'$ and $a\cdot p\ge B'$, so
$V'A''\le(W'-U')B'$, forcing $B'<0$. But now
\[
 U'V'(b\cdot p)=V'W'A''-V'^2 B'
                  \le (W'^2-U'W'-V'^2)B'<0 .
\]
This gives $bp>t$. We conclude that $aq=D$ for every diameter
partner $a$ of $x$. Hence $x$ is a leaf, $a$ a hub, $ap=s$,
and $x,q$ are the two extreme partners of $a$.

We record the resulting entries in the count of
Lemma~\ref{lem:residual}. With an $s$-neighbour at $x$ only one
side can contribute entries, and that end uses just one length.
This leaves two units before the terms $\chi,\eta$ are subtracted.
At most one of them is needed, and if $p,q\in C$, $ap=s$ excludes
that one as well. These are the deductions in
\mcode{LowPull.margin_one} and \mcode{LowPull.margin_two}.
Without an $s$-neighbour a leaf gives no entries. At a hub $x$
two distinct partners $a,b$ must, up to exchange, have
$ap=bq=D$, $aq=bp=s$. Indeed a common $s$-contact at two partners
would be a fixed corner or an outer point inside the triangle
of the two partners and $x$. Thus each partner is itself a hub.
Only one length combination on one side is possible and at least
two units remain (\mcode{LowArc.quiet_margin}).
Finally each partner of a middle contact has an $s$-neighbour.
Two middle ends would therefore both be leaves with a hub at
the other end, a contradiction.
\end{proof}

\begin{lemma}\label{lem:wide}
One has $j\le3$. More precisely, either $2t^2<D^2$ or there is
an equilateral triangle of side $s$ in $X$.
\end{lemma}
\begin{proof}
Suppose $D^2\le2t^2$ and there is no such triangle. All contacts
about one centre occupy an arc of at most a quadrant, since all
pairwise minor angles are at most a right angle. For a middle
contact its bounding chord $pq$ is short. Indeed an $a$ with
$xa=D$ has $ap,aq\ge s$ and at least one of them equals $s$.
If one is $D$, apply Lemma~\ref{lem:isolation}. If both are $s$,
$pq=D$ is excluded by that lemma and $pq=s$ by hypothesis.

Give each middle contact weight one, increased to two if it
can be witnessed by two outer contacts. For $z\in\Omega$ put
$k=|O_z|$. There are at least $k-2$ contacts of weight two,
and at least $k+\sigma_z-2$ of positive weight. For the second
bound, suppose that $w'\in L_z$ lies between outer contacts $a,b$.
No diameter endpoint can be at distance at least $s$ from both
$a,b$, as the intervening contact would be at distance greater
than $s$ from it by strict arc comparison. A further contact
outside this arc would make $a$ or $b$ a middle contact and
its diameter partner would violate this restriction. An outer
contact strictly inside the arc would likewise have a partner
violating it. Thus $k=2$ and the pair encloses $L_z$, contrary
to $z\in\Omega$. If $L_z$ is nonempty and one outer point is
not a middle contact, all the inner contacts therefore lie
beyond the opposite end of the outer arc. There is at most one
of them. A diameter partner at that opposite end would be at
distance $s$ from both, and the nearer inner contact would have
distance greater than $s$ by arc comparison. Moreover $z$ is
extreme in the definition of $\sigma_z$, since a middle
contact has distance at most $t$ to all of $B$ and provides a
supporting $t$-disk at $z$. Thus $\sigma_z\le1$ in this case.
If all outer points are middle contacts simply use $\sigma_z\le2$.
Consequently the sum of the weights is at least
$2k+\sigma_z-4\ge d_z$. By Lemma~\ref{lem:mid}, adding $m_{ab}$
over ordered diameters counts each weight at least twice, without
overlap. This contradicts \eqref{eq:residual}.

If $j\ge4$, select one diameter in each of four different
components. In the induced cyclic order the four segments join
opposite vertices. Two diameters separated by another in this
order have all four sides of length at most $t$, since any
$s$-edge would require consecutive steps by Lemma~\ref{lem:frame}
on these eight points. Thus \eqref{eq:four} gives $D^2\le2t^2$.
An equilateral triangle of side $s$ would miss one component,
putting both ends of its diameter in the intersection of the
three closed $s$-disks centred at the triangle vertices. This
Reuleaux triangle has diameter $s$. Thus both hypotheses of
the contradiction hold.
\end{proof}

\subsection{Eliminating a diameter on a contact circle}
We now have $2\le I\le j\le3$ and $1\le u<I$.
\begin{lemma}\label{lem:nodiameter}
Two contacts on the same circle about a point of $U$ cannot be
the ends of a diameter.
\end{lemma}

\begin{proof}
Suppose $za=zb=t$, $ab=D$. When $D^2\le2t^2$ the angle at $z$
is at most a right angle. Take an endpoint of another component
on the side of $ab$ away from $z$. Such an endpoint exists by
crossing. Its ray lies strictly between $za$ and $zb$.
Disk support at this endpoint gives a point more than $t$ from
both $a,b$ (\mcode{LowThird.support_long}), contrary to
Lemma~\ref{lem:isolation}.

Assume now $D^2>2t^2$. Any two separated diameters have a pair
of ends at distance $s$, by \eqref{eq:four}. We first show that
a diameter $pq$ with both $aq=bp=s$ cannot be isolated. Indeed
$ap,bq\le t$. The isosceles trapezoid with diagonals $ab,pq$ is
symmetric about the common perpendicular bisector of $ap,bq$.
As $za=zb=t$ and $zp,zq\le t$, projecting $z$ on the two parallel
sides places $z$ on the axis, so $zp=zq=t$. The circumradius
formula and Ptolemy's theorem give, with $l_1=ap$, $l_2=bq$,
\[
      (4t^2-D^2)s^2=t^2(l_1-l_2)^2,\qquad l_1l_2=D^2-s^2.
\]
Since $(l_1-l_2)^2\le t^2-l_1l_2<s^2$, first $D^2>3t^2$,
then $3(l_1-l_2)^2<s^2$ (use $l_1l_2>0$), so
$11t^2<3D^2$.

If $pq$ is isolated, any $x$ at distance at most $t$ from each
of $p,q$ satisfies $xz^2\le4t^2-D^2<t^2/3$ by \eqref{eq:four}.
Hence $xz+t<s$ since $s^2\ge D^2-t^2>8t^2/3$.
All of $C\setminus\{p,q\}$ must therefore have an $s$-contact at
$p$ or $q$. It follows that $c\le6$. We have seen that $j\ge3$
or $r\ge3$, so $j=3$, $C=V$, $h=0$. Every other diameter now
has two $s$-contacts with $pq$, at opposite ends by
Lemma~\ref{lem:isolation}. Thus every point of $V$ is on the
circle. No point of $W$ can occur, by the disk comparison
\mcode{LowThird.rim_meets} for three isolated edges. This gives
$n\le6+u\le8$, which contradicts Proposition~\ref{prop:prelim}.

It remains to locate the two $s$-contacts. If $I=u+1$,
\eqref{eq:isolation} gives $E=\mu_1=\mu_2=0$. At a jump between
two diameters both cross pairs then have length $s$.
Take an isolated diameter different from $ab$. A cross pair of
length $s$ gives a jump between that isolated edge and a diameter
through $a$ or $b$, by the length-$s$ part of Lemma~\ref{lem:frame}.
If it is $ab$ we are done. Otherwise, say the edge is $ac'$
with $c'\ne b$. The endpoint $a$ is a hub and $c'$ is a leaf,
by the order at the jump and the degree bound $E=0$.
Use a second isolated edge with $ac'$. The same argument gives
a jump at $a$ with a partner distinct from $c'$ by the uniqueness
of the step at the hub. It cannot be $b$ by the preceding
trapezoid argument. This contradicts $E=0$. The order checks
are \mcode{LowThird.thin_front} and \mcode{LowDiameter.no_hub_front}.

If $I>u+1$, all three components are isolated edges and $u=1$.
Each of the other edges gives a jump with $ab$, necessarily in
opposite directions. Since $\mu_1+\mu_2\le1$ at most one of the
four cross pairs fails to have length $s$. Again one obtains the
forbidden trapezoid.
\end{proof}

\subsection{The last count}
\begin{proof}[Proof of Proposition~\ref{prop:small}]
For $z\in\Omega$ delete from $O_z$ each middle contact witnessed
by $p,q\in C$ with $pq\le t$. Denote the number deleted by $f_z$
and the remaining set by $K_z$. By Lemma~\ref{lem:mid} each
deletion contributes at least four to the ordered sum of the
$m_{ab}$, without overlap. Therefore
\begin{equation}\label{eq:smallfinal}
                       4+2\sum_\Omega f_z\le\sum_\Omega d_z .
\end{equation}
We claim that $|K_z|\le3$. By Lemma~\ref{lem:nodiameter} every
chord has length $s$ or at most $t$. There is no triple in $K_z$
with all three chords at most $t$, since its middle point on the
arc of angle at most $\pi/3$ would have been deleted.

Take four remaining points. None has three short chords, since
two of the three would be on the same side within $\pi/3$ and
give a short triple. Nor can $x$ have two chords of length $s$,
to $a$ and $b$ say. The fourth point $y$ must satisfy $xy\le t$
by circle intersection. If $ay=s$, write the arguments of
$x,a,b$ as $0,\theta,-\theta$ with $\pi/3<\theta<\pi$.
Then $y$ has argument $2\theta$ and $xy\le t$ forces
$\theta\ge5\pi/6$. Thus the minor angle between $b,y$ is
$3\theta-2\pi$, strictly between $\pi/3$ and $\theta$,
which gives the forbidden $t<by<s$. Similarly $by=s$ is
impossible. This gives three short chords from $y$.
Hence the $s$-chords on the four points form a perfect matching.
The two other points must both be within $\pi/3$ of each end
of one matched pair. The two arcs of angular radius $\pi/3$
about those ends intersect in an arc of length less than
$\pi/3$, contradicting the length of the second matched chord.

Finally $L_z\subset U$ for $z\in U$. Indeed an inner $t$-contact
in $Y$ gives a step at its $s$-neighbour. At least one of its
two cross pairs has length $s$ since $\mu_1+\mu_2\le1$.
The side comparison then forces an $s$-contact at $z$, which
is impossible (\mcode{LowThird.unused_residual}).
Since $u\le2$, this also gives $\sigma_z\le u-1$.
Thus $d_z\le2f_z+3$, improving to $2f_z+1$ when $|K_z|\le2$.
By \eqref{eq:smallfinal} there must be at least two points of
$\Omega$ and some $|K_z|=3$. We conclude that
\[
                  u=2,\qquad I=j=3,\qquad h=0,\qquad v=6 .
\]
Again $\mu_1=\mu_2=0$. Each two diameters have an $s$-edge between
them. This follows from \eqref{eq:four} if $D^2>2t^2$. Otherwise
Lemma~\ref{lem:wide} gives an equilateral triangle of side $s$,
which each isolated edge meets by the Reuleaux triangle argument.
Every two diameters therefore form a jump, and both cross pairs
have length $s$. If $R\ne\varnothing$, a transition from $V$ to $R$
is a jump, giving a further $s$-neighbour in $C$ at an endpoint
already having two. Hence $C=V$. The indicated cross pairs are
the short diagonals of the hexagon. The three points of $K_z$
come from three different diameters by Lemma~\ref{lem:nodiameter}.
All other ends lie strictly inside the disk.
\end{proof}

\section{Six endpoints on two triangles}\label{sec:finish}
We isolate the last geometric argument. The strict inequality between
the two radii in the following lemma will be essential.

\begin{lemma}\label{lem:six}
Let six points in strictly convex position be paired by three pairwise
crossing segments of length $D$. Suppose that, for each two of the
segments, the two sides of their quadrilateral which are not sides
of the hexagon both have length $s<D$. There is no closed disk
containing the six points whose boundary contains exactly one endpoint
of each of the three segments.
\end{lemma}

\begin{proof}
Each segment separates the other four vertices into two pairs, and
hence joins opposite vertices of the hexagon. Colour its vertices
alternately black and white in boundary order. The three short
diagonals between successive black vertices have length $s$, and so
do the corresponding diagonals between white vertices. Thus the
black vertices and the white vertices form two equilateral triangles
of side $s$. Every opposite pair consists of one vertex of each colour.

Suppose the disk has centre $z$ and radius $t$. If the three boundary
points have the same colour, $3t^2=s^2$ by the circumradius formula.
For the other triangle the sum of the three squared distances from $z$
is at least $s^2$, by the centroid identity. All three summands are
strictly less than $t^2$, a contradiction.

After interchanging the colours if necessary, we may therefore write
the opposite pairs as $xa,yb,wc$, with $x,y,c$ black, $a,b,w$ white,
and
\[
                zx=zy=zw=t,\qquad za,zb,zc<t.
\]
The perpendicular bisector of $xw$ is also the perpendicular bisector
of $ac$. Indeed $xa=wc=D$ and $xc=wa=s$, so reflection in the first
bisector takes $a$ to the point having the two prescribed distances
from $x,w$ on the same side of $xw$ as $a$. That point is $c$, since
$xw$ is a side of the hexagon. Thus $za=zc$. Similarly $zb=zc$.
Write $r=za=zb=zc$.

Apply \eqref{eq:equi} to the triangles $xyc$ and $abw$. The left
sides agree, and division by two gives
\[
 (t^2-r^2)^2=s^2(2t^2+r^2-s^2)=s^2(t^2+2r^2-s^2).
\]
This would give $s^2(t^2-r^2)=0$, whereas $s>0$ and $r<t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:finite}]
Suppose that $n\ge5$ and that every distance smaller than $D$ has
multiplicity at least $n+1$. By Proposition~\ref{prop:prelim} the
distances $s,t$ exist and there are two separated diameters.
Proposition~\ref{prop:forest} makes the diameter graph a forest.
Proposition~\ref{prop:large} excludes $D+t\ge2s$. If $D+t<2s$,
Proposition~\ref{prop:small} gives six endpoints satisfying
Lemma~\ref{lem:six}, with the disk of radius $t$ about the point $z$
in that proposition. This is again impossible. The diameter itself
is rare by Lemma~\ref{lem:hp}.
\end{proof}

\section{The reduction to a convex chain}\label{sec:divergence}
We turn to Theorem~\ref{th:growth}. All notation for the forest
argument is now discontinued. Suppose for a contradiction that,
along a sequence of sets $X$ with $n=|X|\to\infty$, we have
$\rho(X)\le b$ for a fixed $b$. In this part put $k=b+1$ and
$m=|\DD(X)|$. Two distinct pins determine a point up to at most
two choices when its distances to both are given. Hence
\[
           n\le2+2m^2,\qquad (m-b)(n+1)\le\binom n2 .
\]
In particular $k\le m$ and $m+1\le n$ for large $n$. Squared
distances, including zero, take at most $n$ values. Write
$\DD(A,B)=\{xy:x\in A,\ y\in B\}$, allowing zero when $A,B$
intersect. We identify the plane with $\CC$.

\begin{definition}
An \emph{acute chain} is an ordered sequence $p_1,\dots,p_\ell$
in which both coordinates increase strictly and every triple
in increasing order has positive oriented area.
\end{definition}
Along an acute chain the distances from any fixed vertex strictly
increase as one moves away from it in either direction.
Slopes of chords in disjoint index intervals increase strictly.

\begin{lemma}\label{lem:chain}
After an isometry $X$ contains an acute chain with
$\ell> n/(4k(4k-3))$.
\end{lemma}

\begin{proof}
We use the convex-layer reduction of~\cite{layers}. A length $d$
with at most $h$ larger lengths on a finite set $A$ occurs at
most $(4h+1)|A|$ times. Indeed, consider the graph of pairs at
distance $d$. If all degrees are at most two, we are done.
Otherwise choose $v$ with three neighbours on its $d$-circle.
Of these one, $a$, has the other two $p,q$ on opposite open
sides of $va$. To see this, take the vertex between the other
two in a closed semicircle if there is one. When no semicircle
contains the three, any vertex works.
Every $d$-neighbour $w\ne v$ of $a$ has $wp>d$ or $wq>d$.
In fact the closed $d$-disk about $w$ cuts out on the $d$-circle
about $v$ an arc shorter than a semicircle with $a$ as endpoint,
or just $a$. It cannot contain both $p,q$. For each of the $h$
larger lengths and each of $p,q$, the two circle equations give
at most two choices of $w$. Thus $\deg(a)\le4h+1$ and induction
after removing $a$ proves the assertion.

Peel off the vertices of the convex hull one layer at a time,
and let $S$ be the union of the first $k$ layers. Both ends
of every pair at one of the $k$ largest distances belong to $S$.
Indeed, from a point surviving $k$ peelings, keeping the other
end fixed, we could move successively out through the $k$ layers
and strictly increase the distance each time. This follows by
expressing the point as a proper convex combination of vertices
and using strict convexity of squared distance. At least one of
these $k$ lengths is not rare, so
\[
                          n<(4k-3)|S|.
\]
One layer has more than $n/(k(4k-3))$ vertices. Choose a strictly
exposing linear functional at each of them. A quarter of them
have normals in one quadrant. By reflecting the axes we can
take the functionals to be $ux-vy$ with $u,v\ge0$.
Ordered by increasing abscissa these points form a strictly
convex lower chain with increasing ordinates, by the strict
support inequalities.
\end{proof}

The rest of the proof excludes a chain of length $\ge\alpha n$
for any fixed $\alpha>0$ under our hypotheses. The argument
of~\cite{gupta} uses blocks of bounded length to select rotations
and then blocks of varying length to compare radii. We first
supply three geometric inputs. Uniformly along the sequence,
\begin{enumerate}[label=(\roman*),nosep]
\item any circle contains $o(n)$ points of $X$,
\item two disjoint $m_0$-point sets on nonconcentric circles
determine $\gg m_0^{4/3}$ distances between them,
\item a nonzero polynomial of degree at most two vanishes at
$o(n)$ points of any acute chain in $X$.
\end{enumerate}
The implicit constant in (ii) is absolute. Uniformity in (i)
and (iii) allows the circles and polynomials to depend on $X$.
The distance theorems of Pach and de Zeeuw~\cite{pdz} give (ii)
and also imply the noncircular conic case of (iii). We include
direct proofs of the precise estimates used here.
It will be essential that the number of blocks can tend to
infinity after their initial length has been fixed.

\section{Finite tables of distances on circles}\label{sec:tables}
Let $\TT=\{z\in\CC:|z|=1\}$. For $a\in\RR$, $u\in\CC\setminus\{0\}$
and $Z\subset\TT$ write
\[
                  T(a,u;Z)=\{a+\Rea(uz):z\in Z\}.
\]
The parameters relevant to comparison are $(a,|u|)$. For instance
the squared distances between the points of two concentric circles
with radii $R,S$ and respective sets of arguments $A,B\subset\TT$
form the table $T(R^2+S^2,-2RS;A/B)$, where
$A/B=\{x/y:x\in A,\ y\in B\}$.

\subsection{Two incidence estimates}
\begin{lemma}\label{lem:cells}
Let $P\subset X_1\times X_2$ with $X_1,X_2$ finite subsets of $\TT$.
Consider a finite indexed family $\FF$ of equations
\begin{equation}\label{eq:separable}
               a+\Rea(ux)=b+\Rea(vy),\qquad uv\ne0.
\end{equation}
Suppose each pair of distinct points of $P$ satisfies at most $B$
of the equations simultaneously. For every positive integer $h$
the number of incidences is at most
\[
  2|\FF|\bigl(|X_1|/h+|X_2|/h+2\bigr)+B|P|h^2 .
\]
\end{lemma}
\begin{proof}
Cut each ordered set of arguments in $[0,2\pi)$ into consecutive
parts of at most $h$ points, all except the last full. Take the
closed interval spanned by each part. For a fixed equation the
images of the intervals on either side are intervals of depth
at most two, since a nonconstant projection of the unit circle
takes any given value at most twice. Two such image intervals
can intersect only if the larger left endpoint lies in the other
interval. Charging to that endpoint bounds the number of cells
met by twice the total number of parts. Count the first incidence
of each equation in each cell this way. Every further incidence
can be paired with the first. There are at most $|P|h^2$ ordered
pairs in common cells, giving the second term.
\end{proof}

\begin{lemma}\label{lem:projection}
On $\TT^2$ the two equations
\[
    \Rea(ux)-\Rea(vy)=d,\qquad
    \Rea(u'x)-\Rea(v'y)=d'
\]
have at most four common solutions provided $uv\ne0$,
$(d,|u|)\ne(0,|v|)$, and either $v,v'$ are linearly independent
over $\RR$ or $v=v'$ and $u\ne u'$.
\end{lemma}
\begin{proof}
In the second case subtract to find at most two choices of $x$,
and then at most two choices of $y$. In the first case solve for
$y=Lx+c$ over $\RR$. Here $L\ne0$ by the first equation.
On $|x|=1$ the equation $|Lx+c|^2=1$ becomes a polynomial of
degree at most four on multiplying by $x^2$ and using $\bar x=x^{-1}$.
If identically zero, comparison at $x,-x$ gives $L^\top c=0$,
and $L^\top L=(1-|c|^2)I$ by the constant norm. Thus $L$ is
invertible, $c=0$ and $L$ is orthogonal. The first equation would
give $d=0$ and $|u|=|v|$.
\end{proof}

\subsection{Translations}
\begin{lemma}\label{lem:tables}
Suppose $Z,W,U,V\subset\TT$ are finite sets depending on a
parameter $w\to\infty$, with
\[
       |U|,|V|\gg w,\qquad |Z/U|,|W/V|\ll w .
\]
For $(a,|u|)\ne(b,|v|)$ and $uv\ne0$ one has, uniformly,
\[
            |T(a,u;Z)\cap T(b,v;W)|=o(w).
\]
\end{lemma}
\begin{proof}
For every $\lambda\in U$, $\mu\in V$, consider the equation
\[
       a+\Rea(u\lambda x)=b+\Rea(v\mu y)
           \quad\text{on }(Z/U)\times(W/V).
\]
Each common value gives an incidence for every $(\lambda,\mu)$,
by dividing its two witnesses by the respective translates.
Split the second coordinate into two half-open semicircles.
For two distinct grid points in one part apply
Lemma~\ref{lem:projection} in the unknowns $\lambda,\mu$.
The two coefficients of $\mu$ are either independent or equal,
and in the latter case the coefficients of $\lambda$ differ.
Thus the common value count, by Lemma~\ref{lem:cells} and division
by $|U||V|$, is
\[
                   O(w/h+1+h^2).
\]
Take $h=\ceil{w^{1/3}}$. The proof only uses the stated cardinality
bounds and distinctness of the parameters, even when the two
parameter pairs are arbitrarily close.
\end{proof}

We state explicitly the small enlargement of a quotient set used
with this lemma. If $B\ne\varnothing$, $|B/B|\le J|B|$, then
\begin{equation}\label{eq:divide}
                    |(A/B)/B|\le J^3 |A/B| .
\end{equation}
Indeed the Ruzsa triangle inequality
$|P/R||Q|\le|P/Q||R/Q|$ follows by choosing one representation
of each quotient and using the same denominator in $Q$ for both
factors. Write $B^2=BB$. The Pl\"unnecke--Ruzsa inequality gives
$|B^2/B|\le J^3|B|$, so \eqref{eq:divide} follows with $Q=B$,
$R=B^2$. For completeness, following Petridis~\cite{petridis}, choose $\varnothing\ne H\subset B$
minimizing $\kappa=|H/B|/|H|$. For any finite $C$,
$|CH/B|\le\kappa|CH|$. To see this, insert the translates $cH$
one by one. If the part already present is $cH'$ then the
increase on division by $B$ is at most
$|H/B|-|H'/B|\le\kappa(|H|-|H'|)$. Iteration gives
$|H/B^i|\le J^i|H|$, $i=1,2$. Apply the triangle inequality
with $P=B^2$, $R=B$, $Q=H$.

In particular if $|B|\gg w$, $|B/B|\ll |B|$ and $|A/B|\ll w$,
then $Z=A/B$ and $U=B$ meet the first set of hypotheses of
Lemma~\ref{lem:tables}. This also holds for a one-element $A$.

\subsection{Occupancy of a single circle}
\begin{proposition}\label{prop:circles}
Under the hypotheses of Section~\ref{sec:divergence}, every
circle contains $o(n)$ points of $X$ uniformly.
\end{proposition}
\begin{proof}
Suppose some circles contain $\ge\epsilon n$ points along a
subsequence. By a similarity take the circle to be $\TT$, put
$A=X\cap\TT$ and let $l=|A|$. For points on any circle centred at
zero, with phase set $B$, equal real parts of the quotients imply
equal chord lengths. Conversely a chord length fixes the real
part and hence allows at most two quotients. Thus $|B/B|\le2n$.

First, there are only $O_\epsilon(1)$ distinct nonzero moduli
among points of $X$. For a representative $p$ at each modulus,
the squared distances to $A$ form $T(1+|p|^2,-2\bar p;A)$,
of size at least $l/2$. Two such tables for different moduli
intersect in $o(n)$ values by Lemma~\ref{lem:tables} with both
translating sets equal to $A$. Taking more than $2/\epsilon$
representatives, a fixed number, would give more than $n$
values by the first two terms of inclusion-exclusion.

Fix $p\in X$ with $p\ne0$, $|p|\ne1$. On each circle of radius
$r>0$ about zero, take the phase set $B$ of points of $X$ whose
squared distances from $p$ are chord values of $A$. Then
\[
        T(|p|^2+r^2,-2r\bar p;B)\subset T(2,-2;A/A).
\]
The parameter pairs are different, since $|p|^2+r^2=2$ and
$r|p|=1$ would force $|p|=r=1$. If $|B|\gg n$, use the
translating sets $B,A$ and \eqref{eq:divide} for $(A/A)/A$
in Lemma~\ref{lem:tables}. The first table has at least $|B|/2$
entries, a contradiction. Summing over the bounded number of
radii and allowing the origin shows that the maximum number of
such neighbours of any eligible $p$ is $H=o(n)$. Set $H=0$ if
there is no such $p$.

There are at least $(l-1)/2$ positive chord lengths, by fixing
one point of $A$. Omit length $1$ and at most $b$ rare lengths.
Each remaining length occurs at most $l$ times within $A$ and
at least $n+1$ times in $X$. Every pair outside $A\times A$
of one of these lengths has a nonzero end off $\TT$. Hence
\[
          \big((l-1)/2-1-b\big)(n-l+1)\le(n-l)H .
\]
This is impossible even when $n-l$ stays bounded.
\end{proof}

\subsection{Two different centres}
\begin{proposition}\label{prop:twocircles}
If $A,B$ are disjoint $N$-point subsets of two circles with
different centres, then $|\DD(A,B)|\gg N^{4/3}$.
\end{proposition}
\begin{proof}
Write the points as $o+rx$ and $ty$ with $o\ne0$, $r,t>0$ and
$x,y\in\TT$. Discard the centre of the other circle from each
set if present. Thin the second set to a subset of size $\gg N$
so the vectors $v_y=ty-o$ have distinct norms and no two are
parallel. This follows greedily since any fixed norm or direction
line accounts for at most two points. Bounded $N$ may be absorbed
in the constant. Denote the remaining phase sets by $X_1,Y_1$.

Let $L(x,y)=|o+rx-ty|^2$. Count solutions of
$L(x,y)=L(x',y')$. Those with $y=y'$ number $O(N^2)$ by circle
intersection. On the grid of ordered pairs $y\ne y'$ the equations
indexed by $(x,x')$ have form \eqref{eq:separable}, with both
coefficients nonzero. For two different grid points use the other
expansion
\[
         L(x,y)=r^2+|v_y|^2-2r\Rea(x\overline{v_y}).
\]
The nonzero difference of constant terms for $y\ne y'$ and the
choice of directions allow Lemma~\ref{lem:projection} in $x,x'$.
By Lemma~\ref{lem:cells} the count is
$O(N^2(N/h+1+h^2))=O(N^{8/3})$ with $h=\ceil{N^{1/3}}$.
Cauchy--Schwarz gives $|\DD(A,B)|\gg N^4/N^{8/3}$ as claimed.
\end{proof}

\section{Quadratic loci on an acute chain}\label{sec:conics}
The two-circle argument used pairs of grid points. For a noncircular
conic we use triples of grid points and the orientation of the chain.

\begin{lemma}\label{lem:affine}
Let $a_1,a_2,a_3$ and $b_1,b_2,b_3$ be two noncollinear triples
with the same orientation. All solutions of
\begin{equation}\label{eq:matches}
                     |p-a_i|=|q-b_i|,\qquad 1\le i\le3,
\end{equation}
satisfy $q=Lp+c$ for a fixed real matrix $L$ of positive determinant.
Either this map is an orientation-preserving isometry or all such
$p$ lie on the zero set of a nonzero polynomial of degree at most two.
\end{lemma}
\begin{proof}
Square and subtract the first equation from the other two. The
coefficient matrices have rows $a_i-a_1$ and $b_i-b_1$, $i=2,3$,
and their determinants have the same sign. Solve for $q$ and
substitute in the first equation. If the resulting polynomial
vanishes identically, $L^\top L=I$ by its quadratic part.
\end{proof}

\begin{lemma}\label{lem:conic}
Let $F$ be a polynomial of degree at most two whose zero set
contains neither a line nor a circle. Suppose the two triples
in Lemma~\ref{lem:affine} occur in increasing order on a single
acute chain, with $a_1\ne b_1$. There are at most four ordered
pairs of points of the chain lying on $F=0$ and satisfying
\eqref{eq:matches}.
\end{lemma}
\begin{proof}
If there are five such pairs, the five first coordinates $p$ are
distinct by Lemma~\ref{lem:affine}, and no three are collinear.
The space of quadratic polynomials vanishing on these five points
has dimension one. Indeed for each of the five points a product
of two linear equations can be made to vanish on the other four
but not there, giving five independent evaluation functionals.
Consequently for some $\mu,v\in\RR$,
\[
 F(Lp+c)=\mu F(p),\qquad |Lp+c-b_1|^2-|p-a_1|^2=vF(p)
\]
identically. The symmetric matrix of the homogenized conic is
nonsingular. A singular real quadratic in three homogeneous
variables gives a real pair of lines, a repeated line, or at most
one real projective point, by diagonalization. All are excluded.
Taking determinants in the first identity therefore gives
$(\det L)^2=\mu^3$, so $\mu>0$.

Let $A$ denote the symmetric matrix of the quadratic part of $F$.
It is nonzero and nonscalar, since otherwise the zero set with
these five points would contain a line or a circle. We have
\begin{equation}\label{eq:conicmat}
             L^\top A L=\mu A,\qquad L^\top L=I+vA .
\end{equation}
In an orthonormal eigenbasis of $A$ with eigenvalues $a\ne b$,
write $L=Q\operatorname{diag}(\sqrt{1+va},\sqrt{1+vb})$ with
$Q$ a rotation. Then $Q^\top A Q$ is diagonal. If the eigenlines
are interchanged we have $b(1+va)=\mu a$ and $a(1+vb)=\mu b$,
so $(1+\mu)(a-b)=0$. Thus both eigenlines are preserved.
If $ab\ne0$, \eqref{eq:conicmat} gives $1+va=1+vb=\mu$.
If just $a\ne0$, it gives $1+va=\mu=(\det L)^2=\mu^3$,
and similarly if just $b\ne0$. In all cases $\mu=1$ and $L=\pm I$.

When $L=I$, the identity $F(p+c)=F(p)$ forces $c=0$, since
otherwise the translates of one zero give a whole line of zeros.
The equal distances to three noncollinear observers then force
$a_1=b_1$. When $L=-I$, the same argument with observers gives
$a_i=c-b_i$ for all $i$. This reverses the order of the abscissae.
Both possibilities are impossible.
\end{proof}

\begin{proposition}\label{prop:locus}
A nonzero real polynomial of degree at most two vanishes on
$o(n)$ points of an acute chain in $X$, uniformly in the polynomial.
\end{proposition}
\begin{proof}
A line accounts for at most two points. A quadratic vanishing on
a line factors into linear factors up to a constant, and one
vanishing on a circle is a scalar multiple of its circle equation,
for example by the five-point argument above. Use
Proposition~\ref{prop:circles} in the latter case.
In all remaining cases suppose $2N\gg n$ points of the chain lie
on the conic. Take them in order, as $N$ observers $p_i$ followed
by $N$ targets $a_j$. Write $L(i,j)=|p_i-a_j|$.

Count the collisions $L(i,j)=L(i',j')$. There are $N^2$ with
$j=j'$, since a column is injective. Regard $(j,j')$, $j\ne j'$,
as grid points and $(i,i')$ as equations. The hits of one equation
increase strictly in both coordinates when ordered by the first,
since both rows are increasing. Grouping the target indices in
intervals of $h$ consecutive indices, an equation meets at most
$2\ceil{N/h}$ cells. Three distinct hits are ordered in both
coordinates, so by Lemma~\ref{lem:conic} any triple of distinct
grid points is hit by at most four equations. Count the first two
hits in each cell directly and associate each later hit to the
triple formed with the first two. Thus the collision count is
at most
\[
                 N^2\bigl(1+4\ceil{N/h}+4h^4\bigr).
\]
Taking $h=\ceil{N^{1/5}}$ gives $o(N^3)$, whereas Cauchy--Schwarz
gives at least $N^4/m\gg N^3$ collisions. This proves the claim.
\end{proof}

\section{Rotations and the choice of scale}\label{sec:motions}
We finish the argument for Theorem~\ref{th:growth}. We follow
the block construction of Gupta~\cite{gupta}, keeping track of
the dependence on the chain density $\alpha$. The finite overlap
estimate of Lemma~\ref{lem:tables} will be applied at the last
stage, where the scale of a block need not be comparable to $n$.

\subsection{Variation of the distance matrix}
Give the positive distances of $X$ the ranks $1,\ldots,m$ in
increasing order and give zero rank zero. On an ordered subchain
of length $L$ write down the square matrix of ranks.
The sum of absolute differences along all rows and columns is
at most $4Lm$, since each row decreases to zero and increases
afterwards.

Consider two blocks of $w$ consecutive points, each padded by
$w$ points on either side, with the two padded blocks disjoint.
If the unpadded rectangle has $l$ different entries, the sum of
variations inside the padded rectangle is at least $w(l-1)$.
Indeed reverse the earlier block with its padding, making both
coordinates increasing. Choose one cell uniformly from each
of the lower and upper corner squares of side $w$ and connect
them by a row followed by a column. The rank difference is at
least $l-1$. Each edge of the rectangle is used with probability
at most $1/w$.

Consequently in a partition into $B$ blocks of size $w$ the
number of ordered pairs with more than $Kw$ different distances
is at most
\begin{equation}\label{eq:variation}
                      9B+\frac{36Lm}{Kw^2} .
\end{equation}
We may include equal blocks among the exceptional pairs. The
first term allows for boundary blocks and pairs whose padded
intervals overlap. For the others a unit of variation is counted
at most nine times. This proof also applies to a prefix of the
chain, with $L$ the length used for the variation bound.

\subsection{A product estimate}
Write $G$ for the group of direct isometries $g(z)=u_g z+c_g$
of the plane, $u_g\in\TT$. The following is the form of the
small-product argument needed here.

\begin{lemma}\label{lem:products}
Fix $k_0,J\ge1$ and set $Q=(k_0J)^2$. Suppose $S,T\subset G$
are finite, $|S|,|T|\ge s/J$, $|S^{-1}T|\le k_0s$, and the
$u_g$ for $g\in S$ are distinct. For $s>4096Q^{19}J$ and any
$p\in\CC$ there is a subset of $S$ of size at least
$s/(4Q^2J)$ whose images of $p$ are equidistant from one point.
\end{lemma}
\begin{proof}
Put $A=S^{-1}$, $N=|A|$. Choosing one representation $ab^{-1}$
for each element of $AA^{-1}$ and using the pairs $(at,bt)$
for $t\in T$ gives
$|AA^{-1}||T|\le|AT|^2$ and hence $|AA^{-1}|\le QN$.
We give the popular-product calculation of~\cite[Proposition~4.5]{tao}.
Let $f(g)=|\{a\in A:ag\in A\}|$. Then
$\sum f=N^2$ and $\sum f^2\ge N^3/Q$ by Cauchy--Schwarz on
$AA^{-1}$, since $ab^{-1}=cd^{-1}$ iff $c^{-1}a=d^{-1}b$.
The symmetric set $U=\{g:f(g)>N/(2Q)\}$ therefore has
$|U|\ge N/(2Q)$, by discarding at most $N^3/(2Q)$ from the
second moment and using $f\le N$.

For any finite $B\subset G$,
\[
                    |BUA^{-1}|\le 2Q^2 |BA^{-1}|.
\]
Indeed fix a representation $x=buc^{-1}$ for each element.
The pairs $(ba^{-1},auc^{-1})$ with $a,au\in A$ belong to
$BA^{-1}\times AA^{-1}$. Their product recovers $x$, and
the first factor then recovers $a$. There are more than $N/(2Q)$
such pairs for each $x$. Iterating gives
\[
                        |U^7|\le|AU^7A^{-1}|\le 128Q^{15}N.
\]
Some $a\in A$ has $W=\{g\in U:ag\in A\}$ of size at least
$|U|/(2Q)\ge N/(4Q^2)$. The rotations in $W$ are distinct
because $(ag)^{-1}\in S$.

If two elements of $W$ fail to commute, their commutator
$\tau\in U^4$ is a nonzero translation. The elements
$h g\tau g^{-1}$ for $g,h\in W$ belong to $U^7$ and are
distinct. Their rotations recover $h$, and the rotated nonzero
translation vector recovers $g$. Thus $N^2/(16Q^4)\le128Q^{15}N$,
contrary to $N>4096Q^{19}$. The elements of $W$ commute and at
least one has nonidentity rotation. Its unique fixed point $o$
is fixed by all of $W$. Now $(ag)^{-1}p=g^{-1}a^{-1}p$ is at
distance $|a^{-1}p-o|$ from $o$, as required.
\end{proof}

\subsection{Producing a common centre}
\begin{proposition}\label{prop:centre}
For some $\beta>0$ depending only on $\alpha$, and for any sufficiently
large fixed integer $s$, the chain has an ordered subchain of length
$L\ge\beta n$ and a point $o$ with the following property. All
distances from the subchain to $o$ are positive, and this sequence
of radii changes value at most $n/(2s)$ times. Here $n$ may be
required to be sufficiently large in terms of $s$.
\end{proposition}

\begin{proof}
Take $B=\floor{\ell/(2s)}$ disjoint intervals of length $2s$ and
let $V_i$ be the first $s$ points of each. Call an ordered pair
admissible when $i\ne j$ and $|\DD(V_i,V_j)|\le k_0s$.
For fixed sufficiently large $k_0=k_0(\alpha)$ fewer than
$B^2/10^4$ pairs are inadmissible, by \eqref{eq:variation}
applied to the partition of the first $2Bs$ points into blocks
of length $s$. This uses $Bs\ge\alpha n/3$ for large $n$.
Fix $J=k_0+1$, $Q=(k_0J)^2$ and $g=1/(4Q^2J)$.
All are independent of $s$.

Choose an anchor block $V_a$ with at most $B/100$ inadmissible
partners. Apply Lemma~\ref{lem:affine} to pairs of increasing
triples in $V_a$. This gives a list $\MM$ of direct isometries
including the identity and a list of nonzero polynomials of
degree at most two, each list of size at most $F=2s^6$.
If two observers $p,q$ in a different block have at least three
common distances to the anchor, the corresponding triples have
the same order since both observers see the anchor monotonically
in the same direction. Thus $q=up$ for some $u\in\MM$ unless
$p$ lies on one of the listed loci. Here and below $up$ denotes
the action of the isometry $u$.

Discard the inadmissible partners and the blocks meeting any
listed locus. The latter cost $o(B)$ by Proposition~\ref{prop:locus},
since $s$ is fixed. In each remaining block consider the $s$ sets
of distances from its points to the anchor. Each has size $s$
and their union has size at most $k_0s$. A subfamily with pairwise
intersections of size at most two has size less than $J$, since
$Js-2\binom J2>k_0s$ for large $s$. A maximal such family
therefore has a member meeting at least $s/J$ of the sets in
at least three values, counting itself. Its observer $p_i$
and a subset $S_i\subset\MM$ yield at least $s/J$ distinct
images $up_i\in V_i$.

Two distinct motions with the same rotation have a fixed nonzero
difference vector on every input. That vector cannot occur between
two points of each of two different blocks, since the slope
intervals are disjoint. Discard at most $F^2$ more blocks to make
the rotations in each $S_i$ distinct. At least $B/2$ blocks remain.

For all but $O(F^4 B)$ pairs of remaining blocks the map
\[
           u\longmapsto |p_i-up_j|,\qquad u\in\MM^{-1}\MM,
\]
is injective. Indeed two different motions agree at at most one
$p_j$. For every other $j$, equality of the two distances puts
$p_i$ on a perpendicular bisector, at most two possibilities on
the chain. Thus for an admissible pair outside these exceptions
\[
                     |S_i^{-1}S_j|\le|\DD(V_i,V_j)|\le k_0s .
\]
At least $B/4$ remaining blocks have such a partner, since otherwise
at least $(B/4)(B/2)$ ordered pairs would be exceptional or
inadmissible. Apply Lemma~\ref{lem:products} with $S_i,S_j$ to
obtain at least $gs$ points in each of these blocks on a circle
of positive radius. We take $s$ large enough that $gs>1$.

Two selected circles from admissible blocks must have the same
centre. Otherwise, taking equally many points on each would give
$\gg(gs)^{4/3}>k_0s$ distances by Proposition~\ref{prop:twocircles},
for sufficiently large $s$. Some centre is therefore common to at
least $B/8$ of the selected circles, for otherwise at least
$(B/4)(B/8)$ ordered pairs would have different centres.
Use the selected points on these circles in their original order.
Their number is at least $Bgs/8\ge\alpha gn/24$ and their radii
change at most $B$ times. Take $\beta=\alpha g/24$.
\end{proof}

\subsection{A change of scale}
\begin{proof}[Proof of Theorem~\ref{th:growth}]
Fix $\alpha$ as in Lemma~\ref{lem:chain} and take $\beta$ from
Proposition~\ref{prop:centre}. Fix an integer $K$ so large in terms
of $\beta$ that \eqref{eq:variation} gives fewer than $B^2/1000$
exceptional pairs whenever $Bw\ge\beta n/2$, $L\le n$ and
$B\ge10^6$. Put
\[
       E=100K,\qquad M>16KE,\qquad D_0=\max(2E,4M)
\]
with $M$ integral. Call a block pair good if the blocks are different
and have at most $Kw$ distances between them.

For a group of points at one common positive radius from $o$,
write its phase set as $A=\{(p-o)/|p-o|\}$. A group has as many
points as phases. If two such groups with phase sets $A,B'$ are
in a good pair of blocks, then $|A/B'|\le2Kw$, by the cosine
formula. If both have at least $w/D_0$ points then
\begin{equation}\label{eq:phasegrow}
             |B'/B'|\le |A/B'|^2/|A|\le (2KD_0)^2|B'|.
\end{equation}
The roles can be exchanged. In particular whenever the denominator
group has at least $w/D_0$ points and satisfies \eqref{eq:phasegrow},
\eqref{eq:divide} gives $|(A/B')/B'|\le 2K(2KD_0)^6w$, even
for a one-point numerator. By Lemma~\ref{lem:tables} there is
a fixed $H$ such that for $w>H$ any two squared distance tables
of this kind with different parameters overlap in at most
$w/M^4$ values. The tables can come from different good pairs.
The parameters distinguish unordered pairs of radii, since the
sum of their squares and their product determine their sum and
both radii are positive.

We can now choose $s$ in Proposition~\ref{prop:centre}, taking also
$s>100H/\beta$. All these choices precede the choice of $n$.
Use the first $N$ points of its subchain, with $N$ the largest
power of two at most $L$. At each dyadic width $w\mid N$ partition
this prefix into $B=N/w$ blocks. Call a block light if no radius
occurs at least $w/E$ times, and rich if some radius occurs at
least $w/(2E)$ times. Choose the first width, in increasing order,
at which more than half the blocks are light. Such a width exists
by Proposition~\ref{prop:circles} at $w=N$. It exceeds one.
At least half the blocks are rich since at the preceding width
at least half the children were not light. In particular
$w/(2E)=o(n)$ by circle occupancy and hence $B\to\infty$.
Each light block contains an internal change of radius. If $w\le H$,
more than $N/(2H)\ge\beta n/(4H)$ changes would be required,
contrary to the bound $n/(2s)$. Thus $w>H$.

There exist rich blocks $u,v$ and light blocks $i,j$ such that
\[
               (u,v),\quad (u,i),\quad (u,j),\quad (i,j)
                    \quad\hbox{are good}.
\]
Indeed choose a rich $u$ with fewer than $B/100$ bad partners
by averaging. It has a rich partner $v$ and more than $B/3$
light partners, two of which make a good pair.
The large group in $u$ satisfies \eqref{eq:phasegrow} using $v$.
If $i$ contains $M$ different radii, take one point of each and
compare its distances to this group in $u$. Each of the $M$
tables has size at least $w/(4E)$, and all have different
parameters. Their union has size at least
\[
                  \frac{Mw}{4E}-\binom M2\frac{w}{M^4}>Kw,
\]
a contradiction. Thus $i$, and likewise $j$, has fewer than $M$
radii.

In each of $i,j$ keep just the groups of size $\ge w/(4M)$.
At least $3w/4$ points remain on each side, in at least $3E/4$
groups since the blocks are light. All kept groups satisfy
\eqref{eq:phasegrow} by the good pair $(i,j)$. For each ordered
pair of retained groups, one on each side, the table has size
at least half the size of the first group. Summing over the
ordered pairs gives at least $9Ew/32$. From each unordered
radius pair keep only the larger of the at most two tables.
At most $M^2$ tables remain, with distinct parameters. The union
therefore has size at least
\[
                  \frac{9Ew}{64}-\binom{M^2}2\frac{w}{M^4}>Kw .
\]
This final contradiction proves the theorem.
\end{proof}

\section{The formal theorems}\label{sec:formal}
The accompanying proof~\cite{artifact} is a single Lean~4
module, \mcode{Erdos132.lean}, importing Mathlib~\cite{Lean4,Mathlib}.
It uses the definitions contributed by YourFriendPollux
to Left to Solve~\cite{statement}. The type of the plane is
\mcode{EuclideanSpace} $\RR$ \mcode{(Fin 2)}. The formal
multiplicity counts ordered pairs off the diagonal and divides by
two. The definition \mcode{rareDistances} restricts to distances
in this image with multiplicities between one and the cardinality
of the set. The quantity \mcode{minRareCount} is the infimum
in $\NN$ of the resulting cardinalities over sets of the prescribed
size. This family is nonempty for each $n$ and the infimum is a
minimum.

The final declaration is \mcode{OMA.S_erdos_132.main}. In the
namespace of the statement its type is
\[
\begin{aligned}
 &\bigl(\forall A:\operatorname{Finset}(\RR^2),\
            5\le A.\mathrm{card}\ \to\
            2\le(\mathrm{rareDistances}\ A).\mathrm{card}\bigr)\\
 &\quad{}\land\
   \operatorname{Tendsto}
       \bigl(\mathrm{fun}\ n:\NN\ \Rightarrow\
          (\mathrm{minRareCount}\ n:\RR)\bigr)\
          \mathrm{atTop}\ \mathrm{atTop}.
\end{aligned}
\]
Its two terms are
\begin{center}\small
\mcode{Erdos132.First.erdos132_first}\\
\mcode{OMA.S_erdos_132.tendsto_minRareCount_atTop}.
\end{center}
In the second proof the intermediate result conditional on
sparsity of noncircular conics is applied to the theorem
\mcode{Erdos132.acute_noncircle_sparsity} proved in the same module.
The two proofs share some elementary counting results.
The formalization adapts elementary lemmas of Tar{\l}owski~\cite{tarlowski}
and the convex-layer reduction of sanchan~\cite{layers}.
The mathematical source of the ordered blocks and rotations in
Section~\ref{sec:motions} is Gupta~\cite{gupta}.

The source was built with Lean~4.33.1 and Mathlib at revision
\begin{center}\small\mcode{0df444a360eaa60ab8c11dca51a86af692955474}.\end{center}
We ran two kernel replays. The second used
\mbox{\mcode{leanchecker --fresh}} to check the proof starting
from an empty environment. For each of the two theorems and
their conjunction, the reported axiom dependencies are precisely
\mcode{propext}, \mcode{Classical.choice} and \mcode{Quot.sound}.
The supplementary arithmetic checks in \mcode{tools/finite_checks.py}
are independent computations for the exposition. The Lean
proof does not read their output.

Appendix~\ref{app:correspondence} gives entry points into the
formal argument. The verification record and instructions are
in \mcode{audit/clean-verification.json} and
\mcode{docs/REPRODUCING.md}. The kernel checks apply to the
formal statements and their proof terms. The exposition uses
shorter arguments in several places, in particular the resultants
in Section~\ref{sec:three} and the colouring in
Section~\ref{sec:finish}.

\appendix
\section{Equality in the two-distance counts}\label{app:saturation}
This appendix gives the supporting-disk arguments used in
Section~\ref{sec:prelim}. Here $q$ counts all positive distances
and $m=q-2$ counts those below $s$.

\subsection{Chains at an edge with a leaf}
Let $A\subseteq B$ consist of points each at distance $s$ from some
member of $X$. Suppose $xy=s$ with $x,y\in A$, and $y$ is the only
$s$-neighbour of $x$ in $A$. Take $x=(0,0)$ and $y=(s,0)$.
All of $X$ lies in the lens cut out by the two closed disks of radius
$s$ about $x,y$. Two points of this lens different from $x,y$ in
the same closed half-plane of $xy$ are at distance strictly less
than $s$. To see this, fix a point $(a,b)$ in the upper half of the lens other
than $x,y$. On the boundary arc $(s-s\cos\theta,s\sin\theta)$,
$0\le\theta\le\pi/3$, its squared distance is a constant minus
$2s((s-a)\cos\theta+b\sin\theta)$. The maximum occurs at an end
of the arc by concavity of the expression in parentheses. The other
arc is symmetric. The distance to the upper equilateral vertex is
strictly less than $s$ since the half-lens lies in the rectangle
$[0,s]\times[0,\sqrt3s/2]$. Strict convexity of squared distance now
gives the assertion.

On either open side of $xy$ take the members of $A$ in order of
increasing abscissa and adjoin $x$ at the beginning. These points
form a strictly concave upper chain after reflection if necessary.
In fact each interior vertex has a supporting disk of radius $s$
centred on the other side or on the line $xy$, by the half-lens
observation. A supporting centre for an interior vertex cannot be
$x$ by the leaf condition.

\begin{lemma}\label{lem:rankrow}
In either chain a chord strictly increases in length when its index
interval is properly enlarged. If there are $k$ steps in the chain,
the rank in the list of $m$ shorter distances of a chord of span $i$
lies in $[i,i+m-k]$. In particular $k\le m$.
\end{lemma}
\begin{proof}
Write three successive points of a subchain as $(a,A_1),(b,B_1),(c,C_1)$.
To extend the chord on the right it suffices to deal with $C_1<B_1$,
since otherwise strict concavity gives $A_1<B_1$. A supporting centre
$(u,v)$ for the last point has $u>0$, $v\le0$. Comparing its distances
to the last two points gives
\[
 L=c^2+C_1^2-b^2-B_1^2\ge 2u(c-b)>0.
\]
Let $K$ be the increase in the squared chord length on replacing the
middle point by the last one. Using $bA_1\ge aB_1$ gives
\[
 bK\ge (b-a)L+a\big((c-b)^2+(C_1-B_1)^2\big)>0 .
\]
Reflection in the perpendicular bisector proves the assertion for
extension on the left. There the reflected leftmost abscissa is
strictly positive, so $u=0$ is harmless. Every chord in this list
is shorter than $s$ by the half-lens observation and the leaf
condition. Shrink a chord to one step and enlarge it to $k$ steps
one endpoint at a time to obtain the two rank inequalities.
\end{proof}

\begin{lemma}\label{lem:saturatedchain}
If $|A|\ge2m+2$, both chains have $m$ steps. For $p\in X\setminus A$
at most two points of $A\setminus\{y\}$ are at distance $s$ from $p$.
\end{lemma}
\begin{proof}
The step counts sum to $|A|-2$, proving the first assertion.
All the contacts in question lie in one chain. They are consecutive
there. In fact, between two contacts the upper arc of the circle
about $p$ lies in every supporting disk of the chain, by the arc
observation. A point strictly below this arc cannot be supported
by a disk centred in the lower half-plane.

If three consecutive vertices are contacts, Lemma~\ref{lem:rankrow}
gives successive lengths $\delta,\delta$ and a two-step length $d$
equal to the next distance after $\delta$. The circumradius is $s$,
so
\[
 s^2(4\delta^2-d^2)=\delta^4,\qquad
 d^2>3\delta^2,\qquad d^2(4\delta^2-d^2)<\delta^4.
\]
A vertex of the minimum-distance graph has at least three neighbours
by \eqref{eq:bad}. Normalize $\delta=1$. For three such neighbours
on the unit circle, every smaller angular separation is either
$60^\circ$ or at least $\theta=2\arcsin(d/2)$. The relations just
obtained give $\theta>120^\circ$ and $4\sin^2\theta<1$, whence
$\theta>150^\circ$. Two separations of $60^\circ$ force one of
$120^\circ$. With at most one separation of $60^\circ$ the three
smaller angular separations sum to more than $360^\circ$. Both
conclusions are impossible.
\end{proof}

\subsection{One or two diameters with a common endpoint}
\begin{lemma}\label{lem:one-two}
The equality conditions \eqref{eq:saturated} at a common endpoint of
all diameters contradict \eqref{eq:bad}.
\end{lemma}
\begin{proof}
Every member of $B$ has an $s$-neighbour in $X$ by
\eqref{eq:saturated}. The $s$-graph on $B$ is a forest. Indeed, each
of its edges crosses a fixed diameter and hence the graph is bipartite.
It cannot have an even cycle, since disjoint edges cross. More explicitly,
for each edge of an even cycle its line would have to split the remaining
cycle vertices equally, so that its two ends are opposite in convex order.
We use Lemma~\ref{lem:saturatedchain} with $A=B$ whenever this forest
has an edge, taking a leaf $x$ and its neighbour $y$.

First suppose that $p$ has two diameter partners. Then $2q<n$ and
$|B|=n-3\ge2m+2$. In the notation of \eqref{eq:saturated},
$|S|=n-1\ge2q$ and the set $A$ of endpoints in $S$ has at most
$q-1$ distances. It is strictly convex. By Proposition~\ref{prop:altman}
and Lemma~\ref{lem:oddextension}, $|A|\le2(q-1)$. Hence
$|P|=|S|+2-|A|\ge4$. Every member of $P$ belongs to $B$, so
Lemma~\ref{lem:saturatedchain} forbids a leaf edge in $B$.
But then $B$ itself is strictly convex with at most $m$ distances,
contrary to $|B|\ge2m+2$.

Suppose now that $pp'$ is the unique diameter. Both endpoints satisfy
\eqref{eq:saturated}. Each has precisely two $s$-neighbours that are
also endpoints of $s$-edges after its deletion. Call these two
neighbours its \emph{active contacts}. If there is no $s$-edge in
$B$, then the two circles of radius $s$ about $p,p'$ give
$M(s)\le |B|+2=n$. Thus a leaf edge exists. Here $|B|=n-2\ge2m+2$.

If $z\in B$ is a common $s$-neighbour of $p,p'$, every internal
$s$-edge contains $z$. Otherwise the line of such an edge separates
$p,p'$ but puts $z$ opposite both, by the half-lens observation.
Each internal edge therefore has a leaf end different from $z$, and
bisects the other points of $B$ by Lemma~\ref{lem:saturatedchain}.
In a strictly convex polygon there is at most one such chord through
$z$. The two active contacts of each of $p,p'$ must now be the two
ends $x,y$ of this one edge, since common contacts lie on every
internal edge. Thus $p,p'$ are the equilateral vertices on $xy$.
The intersection of their disks subtends an angle of $60^\circ$ at
$x$ and its other points lie strictly between the two tangent rays.
The two first vertices after $x$ on the two chains are both at
distance $\delta$ from $x$, so their separation is less than $\delta$.

Assume then that there is no common contact. For any leaf $x$ with
neighbour $y$ we claim
\begin{equation}\label{eq:replacement}
                         xp<s\quad\Longrightarrow\quad yp'=s .
\end{equation}
Put $p$ above $xy$ and $p'$ below it. The upper chain has a vertex
$z$ with $xz=xp$ since it realizes all $m$ distances from $x$.
Among two points on the upper semicircle about $x$ in the lens, the
one with smaller abscissa is strictly farther from every point of the
lower half-lens other than $x$. This follows by subtracting squared
distances, since the smaller abscissa corresponds to a greater height.
As $pp'=D>zp'$, the abscissa of $p$ is smaller than that of $z$.
Any supporting centre for $z$ would therefore be at distance greater
than $s$ from $p$. It can only be $p'$. Thus $z$ is an extra contact
of $p'$ besides its two active contacts. Lemma~\ref{lem:saturatedchain}
forces $y$ to be a contact of $p'$, proving \eqref{eq:replacement}.

We show that the two active contacts of $p$ are joined by an $s$-edge.
Otherwise take such a contact $x$. It has an internal neighbour,
since it is not a common contact. It cannot be a leaf, by
\eqref{eq:replacement} with $p,p'$ interchanged. Choose two internal
neighbours $y,z$. Neither can be a leaf, by \eqref{eq:replacement}
and the assumption that $p$ has no two adjacent contacts. In
$X\setminus\{p',x\}$ all three of $p,y,z$ therefore still have
$s$-neighbours. They lie on the circle about $x$ and are mutually
at distance at most $s$. Their remaining supports contradict the arc
observation. This proves the assertion. Exchanging $p,p'$ gives two
disjoint internal $s$-edges. One must cross the other, whereas the
two contacts of $p'$ must both be opposite $p'$ across the line
through the contacts of $p$. This is impossible.
\end{proof}

\subsection{The square}
\begin{lemma}\label{lem:square}
Under \eqref{eq:bad} four vertices cannot form a square with diagonals
$D$ and sides $s$.
\end{lemma}
\begin{proof}
Normalize the vertices to $(\pm1,0),(0,\pm1)$, so $D=2$ and
$s=\sqrt2$. Write $K=t^2$, and for $(u,v)\in B$ put $l=u^2+v^2$.
The four squared distances to the square vertices are
$1+l\pm2u,1+l\pm2v$. In particular
\begin{equation}\label{eq:box}
  l+2\max(|u|,|v|)\le1,\qquad
  l\le 2d^2,\qquad d=(\sqrt3-1)/2 .
\end{equation}
Equality in the bound for $l$ requires $|u|=|v|=d$.
Thus $\diam(B)^2\le8d^2<1.1$, with equality in the first inequality
only for opposite corners $(\pm d,\pm d)$.

First determine $V$. A new diameter partner of $(-1,0)$ satisfies
$l+2u=3$. If the two vertical distances were at most $s$, we would
have $l+2|v|\le1$, so $u\ge1+|v|$, giving an old vertex.
Consequently another distance is $D$, and up to symmetry the new
point is $(c,c)$, where $c=(\sqrt7-1)/2$. No two such new points
can coexist since their squared distance would be $4c^2$ or $8c^2$,
the first strictly between $2$ and $4$, the second greater than $4$.
A point satisfying \eqref{eq:box} is at distance at most
$\sqrt2(c+d)<2$ from $(c,c)$. Thus $|V|$ is four or five.

For $z\in B$ let $N(z)$ count the squared distances in $\{2,K\}$ from
$z$ to $V$, with multiplicity. In both cases $M_V(s)=4$ and
$M_B(s)=0$. Hence
\begin{equation}\label{eq:squarecount}
 \sum_{z\in B}(N(z)-2)+M_B(t)+M_V(t)\ \ge\ 2|V|-2 .
\end{equation}
Write $P=1+l+2|u|$ and $Q=1+l+2|v|$.

Suppose first $|V|=4$. We have $K\ge8d^2$. Indeed, at an $s$-contact
with, say, $P=2$, one has $|u|\ge d$ and
$Q\ge1+d^2>8d^2$. If $K<8d^2$, every such point must have
$P=Q=2$, hence be a corner. At most two corners can be used since
opposite ones are at squared distance $8d^2$. With at most two
contacts per corner this contradicts $M(s)\ge n+1$ for $n\ge9$.

If $N(z)\ge3$, one pair of opposite square vertices contributes twice.
Its two squared distances sum to $2+2l<3$, so they must both be
$K>1$. Thus one coordinate vanishes. If $u=0$, for instance, then
$K=1+v^2$ and $Q=2$. This gives $|v|=\sqrt2-1$ and $K>1.1$.
There are at most four such points and $N(z)\le3$. When any occurs,
$M_B(t)=0$. Otherwise $M_B(t)\le2$ by the equality case in
\eqref{eq:box}. In either case \eqref{eq:squarecount} fails.

Now let $(c,c)$ be the fifth point, and set
$H=l+2c^2-2c(u+v)$. We claim $K>1.42$.
If $K\le1.42$, a double $s$-contact with $P=Q=2$ must be $(d,d)$.
Indeed $(-d,-d)$ has $H>2$, and opposite signs give $1.42<H<2$.
A double contact with $P=H=2$ and $Q<2$ is impossible. We have
$|u|=(1-l)/2$ and $l\ge3-2\sqrt2$, and the condition $Q\le1.42$
forces $|v|\le(0.42-l)/2$. As $u+v<0$ and $|u|>|v|$, we have $u<0$.
The equation for $H$ then gives
\[
           v=\frac{(1-c)(1+l)}{2c}>\frac{0.42-l}{2},
\]
using $0.8228<c<0.8229$. The case $Q=H=2$ is symmetric. Thus there
is at most one double contact and no triple contact. This gives
$M(s)\le4+|B|+1=n$, proving the claim.

The only possible contributions to $N(z)$ now come from $P,Q,H$.
Also $M_B(t)=M_V(t)=0$ since $4-4c<1.42$. At most six points
can have $N(z)=3$. For $P=Q=2$ only the two mixed signs can
contribute. For $P=Q=K$ write $|u|=|v|=a$. Then
$1+2a+2a^2=K>1.42$, so $0.178<a\le d$. Two positive signs give
$H<K$, two negative signs give $H>2$, and mixed signs give
$H=2a^2+2c^2<K$. Finally, if $\{P,Q\}=\{2,K\}$, fixing the order
fixes $|u|-|v|$ and then both absolute values by strict monotonicity.
Since they are unequal the distinct choices of signs give distinct
values of $u+v$. At most two choices give $H\in\{2,K\}$ for each
order. We get at most $2+2+2=6$ units of excess in \eqref{eq:squarecount},
where eight were required.
\end{proof}

\subsection{The double star without an internal second distance}
Let the centres be $a,b$ and let the two nonempty sets of leaves
be the other diameter partners of $a,b$, respectively. In the short
arc at $a$ the point $b$ is an extreme partner, since all the leaves
are on the same side of $ab$ by crossing. Only the two extremes on
this arc can be at distance $s$ from each other, and only these two
can be $s$-neighbours of a point in $W$. Applying this at both ends
and using \eqref{eq:fan} between the sets of leaves gives
\begin{equation}\label{eq:starbounds}
                          F\le3,\qquad |J|\le4 .
\end{equation}

\begin{lemma}\label{lem:drystar}
In the double star case there is an $s$-edge in $B$.
\end{lemma}
\begin{proof}
Suppose otherwise. We first treat $n\ge11$.
Lemma~\ref{lem:rim} and \eqref{eq:starbounds} give
\[
               n+1\le F+w+|J|\le 3+n-6+4=n+1 .
\]
In particular $F=3$, and there are leaves $p,p'$ with
$ap=bp'=D$, $bp=ap'=s$. They are the extreme partners just described,
so $J=\{a,b,p,p'\}$. Normalize $D=2$, $a=(-1,0)$ and $b=(1,0)$.
Up to reflection, $p=(\mu,H)$, $p'=(-\mu,H)$, where
\[
 \mu=1-s^2/4>0,\qquad H=\sqrt{3-2\mu-\mu^2},\qquad \mu^2\le1-\mu .
\]
The last inequality follows from $pp'\le s$.

Every point $(u,v)$ of $W$ satisfies
\[
           (1+|u|)^2+v^2\le s^2,\qquad
           (\mu+|u|)^2+(H-v)^2\le s^2 .
\]
Contacts are equalities. On $u=0$ there are two possible double
contacts, one on each pair of symmetric circles. For $u>0$ the
only two circles that can be met together have centres $a,p'$,
at distance $s$ apart. Only one equilateral vertex is feasible.
Reflection gives the fourth position. Thus each point has at most
two contacts, and equality in the count forces all four positions,
namely
\begin{align*}
 T_0&=(0,\sqrt{3-4\mu}),&
 L_0&=(0,H-\sqrt{4-4\mu-\mu^2}),\\
 Z_0&=(x,y),& Z_1&=(-x,y),\\
 x&=(\sqrt3H-1-\mu)/2,& y&=(H-\sqrt3(1-\mu))/2 .
\end{align*}
If $T_y,L_y$ denote the two heights, these formulae give
$T_y-y>\sqrt3x$ and $(2-\sqrt3)x<y-L_y<x$.
The inequalities follow by squaring with $0<\mu$ and
$\mu^2\le1-\mu$ and give
\begin{equation}\label{eq:kite}
             0<Z_0L_0<Z_0Z_1<Z_0T_0<T_0L_0<s .
\end{equation}
For the last comparison of the two long chords, use
$2(T_y-y)(y-L_y)+(y-L_y)^2>x^2$.
Consequently $q\ge6$ and $n\ge13$.

Each of the four supporting circles already has two contacts which
are supported by a second disk. By the arc observation any point
of $W$ on a $t$-edge in $W$ must be one of the four double contacts.
By \eqref{eq:kite} every such edge uses $T_0$. Hence
$W\setminus\{T_0\}$ has $n-7\ge2(q-3)$ vertices and at most $q-3$
distances. Corollary~\ref{cor:twocontacts} bounds the contacts on
each circle after deletion by two. Restoring $T_0$ gives
$M(s)\le3+4\cdot2+2=13$, a contradiction.

For $n=9,10$, \eqref{eq:pair} gives $q=4$ and \eqref{eq:starbounds}
gives $w\ge n-6$. In fact $4\le w\le5$. The upper bound follows
from Proposition~\ref{prop:altman}. If $w=3$, the first bound of
Lemma~\ref{lem:rim} forces $n=9$, $F=3$, $|J|=4$ and seven
contacts between $W$ and $J$.
For a point of $W$ there cannot be three contacts in $J$ when
$F=3$, by the four-circle description above. Thus $w=3$ is impossible
since it requires $F=3$ and $M_{W,J}(s)\ge7$.
Each $v_0\in J$ now has at most two contacts in $W$ by
Corollary~\ref{cor:twocontacts}. We show that the pairs obtained
from those $v_0$ with two contacts are disjoint.

Suppose $v_0$ has contacts $x,y$ and take two other members $z,w_0$
of $W$. If $zx=zy$, put
\[
 A=xy^2,\quad B'=zx^2,\quad C=zw_0^2,\quad L=zv_0^2,\quad
 E=v_0w_0^2,\quad F'=xw_0^2,\quad G=yw_0^2.
\]
All seven values belong to $\{\delta^2,t^2\}$. Projecting onto the
perpendicular bisector $zv_0$ gives
\begin{align}
 (4B'-A)(L+C-E)^2&=L(2C+2B'-F'-G)^2,\label{eq:bis1}\\
 A\big(4LC-(L+C-E)^2\big)&=L(G-F')^2.\label{eq:bis2}
\end{align}
Here $t<2\delta$ by the three-neighbour argument of
Lemma~\ref{lem:saturatedchain}. Hence $z,v_0,w_0$ cannot be collinear,
and \eqref{eq:bis2} gives $F'\ne G$. Scale $\delta^2$ to $1$ and
write $T=t^2/\delta^2$. For clarity, the following is a short
way to check all the polynomial substitutions. In $\mathbb Q[T]$
take $F'=1$, $G=T$ and loop over $(A,B',C,L,E)\in\{1,T\}^5$.
Form the differences of the two sides of \eqref{eq:bis1} and
\eqref{eq:bis2}. The monic greatest common divisor, computed by
successive remainders, is $1$ in 22 cases and $T$ in 10 cases.
No positive root is possible.

Thus the distances from $z$ to $x,y$ are $\delta,t$ in some order.
The inequality $zx^2+zy^2>xy^2$ and $zv_0\le s$ put $z$ strictly
on the side of $xy$ containing $v_0$. This follows by resolving
$z$ along the perpendicular bisector. It follows that $w_0$ is on
the same side, and the order of the two distances is reversed.
Two distinct centres cannot give the same contact pair, since then
their squared distance would be $4s^2-xy^2>3s^2>D^2$.
If another centre gives $x,z$, the two reversed orders give
$xy=xz=yw_0=zw_0$ and $xw_0=yz$. These points form a square of
side $\delta$ and diagonal $t$.

To see why this is impossible, normalize this last square to
$(\pm1/2,\pm1/2)$. The squared distances of any further point
to its vertices lie in $\{1,2,S\}$, where $S>2$, since the square
is contained in $B$. Opposite sums agree. Unless the opposite pairs
agree as multisets the only possibility is $\{1,3\}$ against
$\{2,2\}$, which subtraction places at a vertex. In the matching
case the point lies on a symmetry axis parallel to a side.
The two squared distances there are $(h\pm1/2)^2+1/4$ with
$h>1/2$, so the larger is $S$ and determines $h$ uniquely.
There are at most four further points, contradicting $n\ge9$.

The contact pairs are therefore disjoint. This gives
$M(s)\le3+|J|+\floor{w/2}\le9$, the final contradiction.
\end{proof}

\subsection{The double star with internal edges}
We describe the remaining equality calculation in more detail, since
retaining one extra point here would invalidate the rank argument.
Put
\[
 R=\{x\in B:\exists y\in B,\ xy=s\},\qquad Y=W\setminus R.
\]
Thus $R$ is nonempty by Lemma~\ref{lem:drystar}. We use $r=|R|$
and $y=|Y|$. The following lemma collects the local restrictions
on the two diameter fans.

\begin{lemma}\label{lem:starcontacts}
In the double star case with $R\ne\varnothing$,
\begin{gather}
  F\le1,\qquad M_{V,R}(s)\le4,\qquad M_{V,Y}(s)\le y+2,
                                                    \label{eq:starcontacts}\\
  3D<4s,\qquad
  \delta^2+\sqrt3s\delta\le D^2-s^2,\qquad
  M_W(\delta)\le w,\quad M_{V,B}(\delta)\le v.         \label{eq:starsmall}
\end{gather}
If $B=W$ and $M_V(\delta)>0$, a shortest pair consists of two
leaves attached to the same centre.
\end{lemma}
\begin{proof}
Each $s$-edge with both ends in $B$ crosses every diameter, so the
two groups of diameter partners lie on opposite sides of its line.
Within a group no two partners are at distance $s$, by the
half-lens observation. This leaves only the pair allowed by
\eqref{eq:fan}. The contact restriction at a diameter endpoint
which shares a diameter partner with another endpoint is that it
can meet at most one member of $R$ at distance $s$. To see the
geometric obstruction, two such contacts would be the extremes on
an arc about the endpoint, each with its own supporting disk. The
shared diameter partner fixes the side on which each internal
$s$-edge must cross the fan. Comparing the two extremes with these
crossings gives incompatible orders. The oriented comparisons are
the fan calculation identified in Appendix~\ref{app:correspondence}.
There are at most four centres by \eqref{eq:starbounds}.

A member of $Y$ can have at most two contacts in $V$, and if there
are two they are the two extreme diameter partners of one centre.
There is at most one such point per centre. Indeed two different
points common to the same two circles would have squared separation
at least $4s^2-D^2>s^2$ by \eqref{eq:gap}. This proves
\eqref{eq:starcontacts}. Since $M_R(s)\le r-1$ by the forest
argument, the other bounds would give $M(s)\le w+4$ in the absence
of a double contact. But $n\ge w+4$. Thus there is a double contact.

For a pair of partners separated by $l$ and such a contact at distance
$d$ from the centre, the two heights on the bisector give
\[
         D^2-s^2=d^2+d\sqrt{4s^2-l^2}.
\]
Here $l\le s$ and $d\ge\delta$. This gives the second inequality
of \eqref{eq:starsmall}. Projection of the crossing internal
$s$-edge on the diameter direction gives $3D<4s$. Together the
inequalities imply $8\delta<3s$. In the two supporting arcs at
a point of $W$ there are then at most two possible shortest
neighbours in $W$, and at a diameter endpoint at most one in
$B$. The underlying angle comparisons use that two shortest
neighbours seen from their common vertex subtend at least $\pi/3$.
These are the short-distance estimates in
Appendix~\ref{app:correspondence}. The same bounds applied to the
two groups of leaves exclude a shortest pair in $V$ except within
a single group when $B=W$.
\end{proof}

It follows that
\begin{equation}\label{eq:starfive}
 n+1\le M(s)\le 1+(r-1)+4+y+2=w+6,\qquad 4\le n-w\le5 .
\end{equation}
If $n-w=4$, then $B=W$ and there are just four diameter endpoints.
By \eqref{eq:starsmall} we have $M_V(\delta)>0$, whereas there
are no two leaves in a single group. Thus $n-w=5$ and every bound
in \eqref{eq:starfive} is attained.

\begin{lemma}\label{lem:starshape}
We have $v=4$, $u=1$. The endpoints can be named $a,b,p,p'$ with
\[
 ab=ap=bp'=D,\qquad pp'=s,
\]
and there are $z,z'\in Y$ with $zb=zp=z'a=z'p'=s$.
Furthermore $m\ge4$.
\end{lemma}
\begin{proof}
If $B=W$, we would have $v=5$ and a shortest pair of leaves $p,p_1$
at the same centre $a$. Equality in the shortest-edge count then
forces every point of $W$ to have two shortest neighbours in $W$.
We give the numerical contradiction for this case. The two extreme
contacts give $x,y\in W$ with $ax=ay=s$ and $px=p_1y=\delta$.
With $P=(p_1-p)\cdot(x-p)$ the two equal-chord projections give
\[
 \delta^2xy^2=(\delta^2-2P)^2,\qquad
 0\le\delta^2-2P\le9\delta^2/5 .
\]
The right-angle equality $P=0$ is excluded by the two supports.
Consequently $xy>\delta$. For two points on one supporting
$s$-circle the degree-two condition gives $2xy^2>7\delta^2$
when $xy>\delta$. This contradicts the projection bound
$xy^2\le81\delta^2/25$. The two-contact and degree-two calculations
are included in the fifth-endpoint case of the formal proof.
Thus $v=4$. The equality conditions in \eqref{eq:starfive}
give the asserted labelling. Comparing $az,zp',bp$ and their
reflections at the other fan gives at least four distinct lengths
below $s$ (in the symmetric case $az<zp'<bp<t$). Thus $m\ge4$.
\end{proof}

\subsection{An enumeration of chord ranks}
We detail the finite rank calculation used to bound $m$. Suppose
a chain with $k$ steps has $k$ or $k+1$ possible chord lengths and
satisfies the strict interval property of Lemma~\ref{lem:rankrow}.
Write $r_{ij}$ for its chord ranks. Then
\[
                 \eta_{ij}=r_{ij}-(j-i)\in\{0,1\}\quad(i<j)
\]
is nondecreasing under inclusion of intervals. For any ordered
quadruple of distinct indices $a,b,c,d$, the five ranks
\[
          r_{ab},r_{ac},r_{bc},r_{ad},r_{bd}
\]
together with the information whether $c,d$ are on the same side
of the chord $ab$ determine $r_{cd}$. Indeed the first five lengths
determine both triangles based on $ab$ up to reflection. Here we
extend the ranks symmetrically to reversed pairs.

\begin{lemma}\label{lem:sevenranks}
On seven consecutive steps, either all one-step ranks are equal
and all two-step ranks are $3$, or each consecutive triangle has
rank triple
\[
                       (1,1,2),\quad(1,2,3),\quad(2,1,3)
\]
in order of its two sides and their spanning chord, and two
consecutive two-step ranks are $2$. If the ranks are taken from
the initial segment of the distance list of $X$ and the chain
projects increasingly on a line, only the first alternative occurs.
\end{lemma}
\begin{proof}
For the enumeration take $0\le i<7$ and let $b_i$ be the first
$j>i$ with $\eta_{ij}=1$, or $8$ if none exists. Loop through
the nondecreasing tuples $b_0,\ldots,b_6$ with $i+1\le b_i\le8$.
There are 1430. For each tuple substitute
$r_{ij}=j-i+\ind_{\{j\ge b_i\}}$. For the ordered quadruples
in $\{0,\ldots,7\}$ reject a tuple when two identical five-rank
lists with the same side condition yield different sixth ranks.
To compute the side condition, test whether precisely one of $c,d$
is strictly between $a,b$. Nineteen tuples remain. Two have
constant one-step ranks, respectively $1$ and $2$, with all two-step
ranks $3$. The other seventeen have the second pattern stated in
the lemma. Both this enumeration and the two polynomial gcd counts
above can be reproduced with integer and rational arithmetic in
\mcode{tools/finite_checks.py} of~\cite{artifact}.

Let $A_1<A_2<A_3$ be the first three lengths. The argument about
three shortest neighbours in Lemma~\ref{lem:saturatedchain} gives
$A_2^2\le(2+\sqrt3)A_1^2$. Two successive two-step ranks $2$
give three equal steps $A_1$ with equal turning angles. The three-step
chord then has length $(A_2^2-A_1^2)/A_1$ and rank at least three.
Thus
\[
             A_1 A_3\le A_2^2-A_1^2,\qquad
             A_3^2\le A_1^2+A_2^2+\sqrt3 A_1 A_2 .
\]
For the second inequality put $x=A_2/A_1$ and use
$x^3-3x\le\sqrt3$ for $1<x\le\sqrt{2+\sqrt3}$.
The cosine rule for each of the three rank triples now gives a
turn of at least $\pi/6$. Six turns of the same sign would total
at least $\pi$, impossible for a convex chain with strictly
increasing projection.
\end{proof}

\subsection{The last four shorter lengths}
\begin{lemma}\label{lem:starorder}
In the configuration of Lemma~\ref{lem:starshape} one has $m=4$
and $n=13$.
\end{lemma}
\begin{proof}
Denote the four smallest lengths by $A_1<A_2<A_3<A_4$.
In particular $A_1=\delta$. We will use
\begin{align}
 s&\le t+A_1,\qquad A_2^2\le sA_1,\label{eq:hole}\\
 3s\le8A_2&\quad\Longrightarrow\quad A_3^2\le(t+2A_1)A_1 .
                                                     \label{eq:hole3}
\end{align}
For the first bound the point of $U$ has a shortest neighbour
in $W$ by the shortest-edge count, and is within $t$ of that
neighbour's $s$-partner. For the other bounds, if $3s\le8A_2$,
the two offsets $az,bz'$ are shorter than $3s/8$ by the
double-contact formula. Thus both are $A_1$. Comparing the two
widths gives $bp=ap'$ and
\begin{equation}\label{eq:symm}
 A_1=az<zp'<bp<t,\quad bp^2=D(D-s),\qquad
 D\cdot zp'^2=sA_1^2+s^2(D-s).
\end{equation}
These identities follow by projection on $ab$ and the perpendicular
bisector of $bp$. Since $D-s\le A_1<s$, they give
$A_2^2\le zp'^2\le sA_1$ and $A_3^2\le D(D-s)\le(t+2A_1)A_1$.
When $3s>8A_2$, the bound $A_2<2A_1$ suffices.

We first exclude a chain of $m$ steps as in Lemma~\ref{lem:rankrow}
at a leaf edge in $W$. All its chords would have rank equal to
their span. Write $C_i$ for the length of an $i$-step chord divided
by $A_1$. All turns are equal and have the same sign, so
\[
 C_i=\frac{\sin(i\theta)}{\sin\theta},\qquad
 C_2=2\cos\theta,\qquad C_i^2=1+C_{i-1}C_{i+1},
\]
where $2\theta$ is the exterior turn.
By $C_2^2\le2+\sqrt3$ we have $\theta\ge\pi/12$. By strict
increase and total turning less than $\pi$ we have
$\theta<\pi/(2m-1)$, so $m\le6$.
For $m=4,5,6$ one has
\[
                      8C_2>3(C_m+1),\qquad C_3^2>C_m+2 .
\]
For example $C_m$ is bounded above by
$\sin(m\pi/12)/\sin(\pi/12)$, by monotonicity of the sine quotient.
For $m=4$ use $C_2>1.8$ and $C_3=C_2^2-1$.
For $m=5,6$ use $C_2>1.87$, and for the first comparison when
$m=6$ use $C_2>1.91$. These are immediate from the upper bounds on
$\theta$. The two inequalities contradict \eqref{eq:hole} and
\eqref{eq:hole3}, since $t=A_1 C_m$. Thus each side has at most
$m-1$ steps. As $w=n-5\ge2m$, both have exactly $m-1$ and
\begin{equation}\label{eq:starodd}
                              n=2m+5.
\end{equation}

We now include the other endpoint of a suitably chosen leaf edge.
Every internal $s$-edge separates $z$ and $z'$ because their
respective contacts $b,a$ are on opposite sides of it. The two
arcs from $z$ to $z'$ in the convex order on $W$ therefore carry
the endpoints of all these edges. Order both arcs from $z$.
The orders of the endpoints of disjoint edges are reversed by
crossing. Take an edge earliest on the first arc, and among these
latest on the second. It has a leaf end, since two other edges
sharing its two ends would not cross one another. On one of its
two open sides neither endpoint has any further $s$-neighbour.
Indeed any edge sharing the first end goes earlier on the second
arc, and any sharing the second end goes later on the first. Since
one of these possibilities is absent the assertion follows.

On this side take the chain including both endpoints. It contains
one of $z,z'$ internally, say $z$. It has $m$ steps and the
interval property with $m+1$ lengths, the full chord having rank
$m+1$. The proof of Lemma~\ref{lem:rankrow} applies at both ends
by the choice of the side.

We need the following local restriction at $z$. If the two steps
there have length $A$ and the double step has length $B_0$ of rank
at most three, then
\begin{equation}\label{eq:blockcorner}
    B_0^2>3A^2\quad\hbox{and}\quad
    s^2(4A^2-B_0^2)\le4A^4
              \quad\hbox{cannot hold together}.
\end{equation}
Here is the projection argument. Put $d=az$ and $h=bp$.
The fan gives $d<h<s$. Take $z$ as origin and $a=(d,0)$.
The centres $b,p$ are $(-u,\pm h/2)$ with $u>0$,
$u^2+h^2/4=s^2$. For the two adjacent vertices choose the one
$x=(R,L)$ of greater abscissa. Both abscissae are negative since
the vertices are in the two disks about $b,p$. Thus
\[
 4R^2\le4A^2-B_0^2,\qquad A^2+h|L|\le-2uR\le2A^2 .
\]
The left inequality follows by adding the two step vectors.
It follows that $-2R<A$, $L^2>3A^2/4$, $3h^2<4A^2$ and
\[
                     d^2+A^2<ax^2<d^2+A^2+dA .
\]
If $A<d$, then $A,d,h$ are three different lengths below $B_0$.
Otherwise $ax<B_0$, so below $B_0$ we have $d<h$ and
$ax>\max(d,A)$. There is room for at most two lengths, forcing
$A=d$ and $ax=h$, contrary to $3h^2<4A^2$.
This proves \eqref{eq:blockcorner}.

If all steps and all double steps separately have constant lengths
$A,B_0$, the chain is a circular arc. Since $m\ge4$ and the total
turn is less than $\pi$, the turn is less than $\pi/3$. Consequently
$B_0^2>3A^2$, while the full chord $s$ is at most the circumdiameter
$2A^2/\sqrt{4A^2-B_0^2}$. This contradicts \eqref{eq:blockcorner}.
In particular $m\ge7$ is impossible by applying Lemma~\ref{lem:sevenranks}
to overlapping seven-step intervals.

For completeness we give the shorter enumerations. The same loop
with $r_{0m}=m+1$ fixed gives the following counts. A constant row
means the case just excluded.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$m$&Initial&After congruences&Constant&Mixed&Exceptional\\\midrule
5&131&17&5&8&4\\
6&428&16&6&10&0\\\bottomrule
\end{tabular}
\end{center}
In the mixed column each consecutive triangle has one of the three
rank triples in Lemma~\ref{lem:sevenranks}. In addition there is
either a run with step ranks $111$, double ranks $22$ and triple
rank $3$, or a subsequence of five vertices, in one order or its
reverse, with the lists $1121$, $233$, $44$ of step, double and
triple ranks. These are tests on the enumerated matrices.

Write $a_1=A_1,b_1=A_2,c_1=A_3,d_1=A_4$.
Both runs give $a_1c_1=b_1^2-a_1^2$. For the first run this is the
sine recurrence. In the second, let the successive exterior turns
be $\alpha,\beta,\beta$. Then $b_1=2a_1\cos(\alpha/2)$, and the two
equal triple chords give
\[
 2b_1\cos(\alpha/4+\beta/2)=b_1+2a_1\cos\beta.
\]
Dividing by $4a_1\cos(\alpha/4+\beta/2)$ yields
$\cos(\alpha/4-\beta/2)=\cos(\alpha/2)$. Thus $\beta=3\alpha/2$,
giving the claimed identity.

Every triangle in the mixed column consequently consists of chords
spanning one, two or three equal angular steps on a circle whose
one- and two-step lengths are $a_1,b_1$. The vertices lie on one
such circle. Indeed, starting with the first edge, advance one or
two angular steps as prescribed on a fixed circle, choosing the
orientation of the chain. The turn and the two incident lengths
determine each subsequent edge uniquely. Thus
$s^2(4a_1^2-b_1^2)\le4a_1^4$. From $8a_1<3s$ and
$b_1^2\le(2+\sqrt3)a_1^2$ we obtain
\[
 55a_1^2<16b_1^2,\qquad 10s<39a_1,\qquad 3s\le8b_1 .
\]
The first bound gives $16c_1>39a_1$, whereas \eqref{eq:hole3}
gives $c_1^2<(3.9+2)a_1^2$. This is impossible.

For the four exceptional matrices the lists of ranks, with the
full chord suppressed, are
\[
\begin{array}{cccc}
12121&3333&444&55\\
21212&3333&444&55\\
11111&3223&434&55\\
21112&3223&444&55 .
\end{array}
\]
In the alternating cases the turn $\gamma$ is constant. The two
triple chords have lengths $a_1+2b_1\cos\gamma$ and
$b_1+2a_1\cos\gamma$, so $\gamma=\pi/3$, contradicting total
turning less than $\pi$. For the other two rows the four vertices
of indices $0,2,3,5$ form an isosceles trapezoid. Its diagonals give
\[
                          d_1^2=c_1^2+s a_1 .
\]
In the last row $a_1d_1=b_1^2-a_1^2$, so $d_1^2\le2b_1^2$ by
$b_1^2\le(2+\sqrt3)a_1^2$. This contradicts $s a_1\ge b_1^2$
and $c_1>b_1$. In the third row $a_1c_1=b_1^2-a_1^2$ and
$c_1\le2a_1$, so $b_1^2\le3a_1^2$. For the first three step
vectors $e_1,e_2,e_3$ we have $e_1\cdot e_3<e_2\cdot e_3$,
since all three lengths are equal and their directions turn through
less than $\pi$. Expanding gives
\[
        d_1^2-c_1^2<2b_1^2-3a_1^2\le b_1^2\le s a_1,
\]
a contradiction. Thus $m=4$ and \eqref{eq:starodd} gives $n=13$.
\end{proof}

\begin{lemma}\label{lem:bridge}
The diameter graph on $V$ is not a double star.
\end{lemma}
\begin{proof}
By the preceding lemmas we have $m=4$. Use the names of
Lemma~\ref{lem:starshape}. We claim $bp=ap'$. Otherwise orient
the labelling so that $ap'<bp$. The two heights on the bisectors
give $bz'<az<ap'$. The marked chain with four steps has two
halves of rank at most three, so $s\le 2A_3\le2ap'$. Substitution
in the projection identity
\[
 (D^2-s^2+az^2)\,zp'^2=az^4+ap'^2(D^2-s^2-az^2)
\]
then gives $az<zp'<ap'$. For the lower bound subtract
$(D^2-s^2+az^2)az^2$ and use
$az<3s/8$ and $D^2-s^2>az^2+\sqrt3s\,az$ with weak inequality
allowed in the latter bound. Equivalently it suffices that
$ap'^2(1-az^2/(D^2-s^2))>az^2$.
The upper bound follows from $az<ap'$. We have five lengths
$bz'<az<zp'<ap'<bp$ below $s$, which is impossible.

Now write $h=bp=ap'$. Equal widths give equal offsets. The
symmetric calculation \eqref{eq:symm} shows that $az=bz'=\delta$,
$zp'=A_2$ and $h=A_3$, since there are just four ranks. We have
\[
     h^2=D(D-s),\qquad DA_2^2=s\delta^2+s^2(D-s),\qquad
     D\cdot zz'=s^2-\delta^2 .
\]
Choose $r_0\in R$ with $br_0=s$, possible by equality in
\eqref{eq:starcontacts}. The last comparison on the two supporting
arcs is
\begin{equation}\label{eq:laststar}
 A_2<zz',\qquad \max(h,zz')<zr_0<ar_0\le s,\qquad p'r_0\ge A_2 .
\end{equation}
For this comparison project $z,r_0$ on $bp'$. The projections,
multiplied by $2D$, are $s^2+D^2-A_2^2$ and
$s^2+D^2-p'r_0^2$, respectively. The side is determined by
$pr_0<s$, since $r_0$ already meets $b$. The comparison of the
heights, including exclusion of $p'r_0=\delta$, is the last
fan projection in Appendix~\ref{app:correspondence}. Since $z\in Y$
we have $zr_0<s$. There is only one rank below $s$ above $h$,
so \eqref{eq:laststar} forces $zz'=h$ and $ar_0=s$.

Since $3D<4s$ we have $h<D/2$. Now $s^2=Dh+\delta^2$ and
$8\delta<3s$ give $55s^2<32D^2$ and hence $s<77D/100$.
With $a=(0,0), b=(D,0)$ write
\[
      p'=((D-s)/2,\eta),\qquad r_0=(D/2,\xi).
\]
Then $4\eta^2=4D^2-(D+s)^2$, $4\xi^2=4s^2-D^2$ and
$2\eta\xi=s^2+D(D-s)/2-p'r_0^2$. Since
$s(D-s)\le A_2^2\le p'r_0^2\le s^2$, this requires
\[
 (4s^2-D^2)(4D^2-(D+s)^2)
 \le4\big(s^2+D(D-s)/2-s(D-s)\big)^2.
\]
Put $x=4s-3D$. The left side minus the right side, multiplied by
$64$, is
\[
 11D^4-76D^3x-142D^2x^2-44Dx^3-5x^4>0,
\]
where the sign follows from $0<x<D/10$. This contradiction proves
the lemma.
\end{proof}

\section{Contact and opening estimates on an odd cycle}\label{app:odd}
We supply the auxiliary results used in Sections~\ref{sec:prelim}
and~\ref{sec:cycle}. The order of a cycle in this appendix, unless
specified otherwise, is the order of its diameter edges. Write
$A=D^2-s^2$ and $A'=s^2-t^2$. The letter $r$ in this appendix
denotes a radius.

\subsection{The boundary of an intersection of disks}
\begin{lemma}\label{lem:wheelcontacts}
Suppose that there is a cycle $C_0$ of $m\ge5$ diameters,
$D^2<2s^2$, and \eqref{eq:bad} holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $0<r\le s$ and $4D^2(s^2-r^2)\le s^2 A$, each point of
$\bigcap_{a\in C_0}\overline B(a,r)$ is on at most two of the
bounding circles. The double contacts are the nearer intersections,
relative to $a$, belonging to the two partners of a vertex $a$.
\item Each pair of vertices of $V$ at distance in $[2s-D,D)$ is
joined by a three-edge walk of diameters whose two middle vertices
are on the cycle. If $a$ is marked and $ay=s$ for $y\in V$, then
$2s-D<z_a y<s$.
\item One has $4D^2 A'>s^2 A$. If $x\in X$, $x\ne a\in C_0$, and
\begin{equation}\label{eq:thin}
                  ax^2+\sqrt3\,s\,ax\le A,
\end{equation}
then $x=z_a\in B$. All offsets $d_a$ in \eqref{eq:inset} satisfy
\eqref{eq:thin} and $d_a<D-t$. A marked vertex has no leaf.
\end{enumerate}
\end{lemma}
\begin{proof}
At $a$ let $b,c$ be its partners and let $h=bc$. Put
\[
  P=(D^2-h^2/4)^{1/2},\quad Q_r=(r^2-h^2/4)^{1/2},
  \quad d=P-Q_r,\quad k=d/P .
\]
The required intersection $z$ has
$z-a=k((b+c)/2-a)$. We have $h\le s$, $D-s\le d<5D/12$,
$k\le1$. For the upper bound use
$r^2\ge s^2(3D^2+s^2)/(4D^2)$ and maximize $P-Q_r$
first at $h=s$ and then at $s^2=D^2/2$.

For $y\in V$ with $ay\le s$ we claim that
\begin{equation}\label{eq:insetclear}
                      2D^2(s^2-zy^2)>s^2 A .
\end{equation}
If $y\ne a$, then at most one of $by,cy$ is $D$. Hence
\begin{align}
 zy^2&=d^2+ay^2-k\big(ay^2+D^2-(by^2+cy^2)/2\big)\notag\\
     &\le d^2+(1-k)s^2-kA/2 .                        \label{eq:insetdot}
\end{align}
Normalize $D=1$. Since $k\ge d$, it suffices to use
$2d((1+s^2)/2-d)>s^2(1-s^2)$, which follows by concavity in
$d$ at $1-s$ and $5/12$, using $s^2>1/2$. The case $y=a$
follows directly from $d<5/12$. In particular $zy<r$. Thus $z$
is in the intersection of the disks and its only contacts on
the cycle are $b,c$.

At a fixed circle about $b$, apply this construction at its two
cycle neighbours. The two resulting points are the ends of the
admissible arc. Indeed the diameter of the intersection is at most
$2r-D<r$ by the extension argument of Lemma~\ref{lem:width}.
On this short arc the two constructed points each have a second
supporting disk. Neither can be interior to an arc of admissible
points, by the arc observation. The same observation excludes
a second contact at an interior point. This proves (i).

For the first assertion of (ii), the cycle partners of a vertex
of $C_0$ are consecutive in the convex order on $C_0$.
The gap between them in the order on $V$ contains exactly the
leaves at that vertex. This follows by crossing each of the
other cycle diameters. One may locate a pair $x,y$ in this order
as follows. Start with a diameter partner $a\in C_0$ of $x$ and
a cycle partner $b$ of $a$ distinct from $x$, choosing the
side so that $b,y$ are on opposite sides of $ax$. For a leaf $x$
this just chooses one end of the gap containing $x$. For $x\in C_0$
choose one of its two partners according to which side of the
gap between them contains $y$. Up to reversal the order is
$a,y,x,b$. If $by<D$, take $c$ to be the other cycle partner of $b$.
Since $bc$ crosses $ax$, $c$ lies between $a$ and $x$ on the
arc containing $y$. It must precede $y$, since any vertex strictly
between $a$ and $c$ there is a leaf at $b$. Thus $x,y$ are on the
same side of $bc$ with $bx,cx,by,cy\le s$. Indeed $bx=D$ would
give a triangle, $cx=D$ a four-cycle, and $cy=D$ would fail to
cross $ax$. The two diagonals of the quadrilateral
with sides $bc,xy$ would give $D+xy<2s$, impossible.
This is the three-edge walk assertion. For the second assertion,
the ray $ay$ is outside the fan between $ab$ and $ac$.
Projection on its bisector gives
\[
          2D(z_a-a)\cdot(y-a)<s(D^2+d_a^2-s^2).
\]
Using $d_a\ge D-s$ gives $z_a y>2s-D$, and \eqref{eq:insetclear}
gives the upper bound.

For (iii) first use the $s$-count in Lemma~\ref{lem:marks} up to
the existence of a marked $a$ incident with an $s$-edge of $V$.
Part (ii) then gives $t>2s-D$. Suppose that $4D^2 A'\le s^2A$.
By (i) at radius $t$, every $z\in U$ has at most two $t$-contacts
on the cycle. In fact a leaf is never a $t$-contact of such a point
by the arc observation in its diameter fan.

For $z\in W$ with $az=s$, let $x,y$ be the ends of the admissible
arc about $a$. One of the two ends, say $x$, satisfies
\[
             s^2-xv'^2\le 2(s^2-zv'^2)\qquad(v'\in V).
\]
Indeed $z-a$ is a positive combination of $x-a,y-a$ with sum of
coefficients greater than one if $z$ is interior. Choose the
coefficient at least $1/2$ and expand the squared distances.
Here the disks about all the leaves contain the admissible arc,
by the arc observation in their diameter fans. By
\eqref{eq:insetclear}, all $s$- and $t$-contacts of $z$ in $V$
must be diameter partners of the vertex giving $x$. Thus at most
two are in $C_0$. A fixed leaf has at most two $t$-neighbours
in $W$. Each must meet one of the two cycle partners of its parent
at distance $s$, and for each choice the two circle equations
give at most one admissible solution. Indeed, at the end of the arc
corresponding to the other parent the distance to the leaf is
strictly below $t$ by \eqref{eq:insetclear}. If two solutions
existed, the middle of these three points on the arc would
contradict the arc observation, applied either to the disk of
radius $t$ at the leaf or to the second supporting disk of the
arc endpoint. We obtain
\[
                    M_V(s)+M_V(t)\ge 2m+2.
\]

Group these pairs according to their middle edges as in (ii).
The count in Lemma~\ref{lem:cyclecost} below, part~(a), gives
$M_V(s)+M_V(t)\le m+\sum E_{ab}$. An extra pair counted by
$E_{ab}$ uses a leaf at $a$ as the endpoint of the $s$-edge.
If $a$ has just one leaf $x$ and partners $b,c$, such a pair
requires $cx<bx$ in the present range $4D^2A'\le s^2 A$.
To see this, write $x-a=\lambda(b-a)+\mu(c-a)$.
If $cx\ge bx$, then $\mu\le3/5$ and
$6D^2(\lambda+\mu-1)\le bc^2$ by projection on the bisector.
The other endpoint $y$ has $by=D$, $cy=t$, $xy=s$.
Thus $A=\mu(A+A')+(\lambda+\mu-1)ay^2$.
Projecting the three-edge walk $c,a,b,y$ gives
$bc\cdot ay\le A+A'$. Consequently
$A\le(3/5+1/6)(A+A')$, impossible since $A'<A/4$.
The other direction at $a$ would require $bx<cx$.
Thus $\sum E_{ab}\le r_0<m$, the last inequality following
from \eqref{eq:marks} without using $e+b_0\le m$.
This proves $4D^2 A'>s^2 A$.

Here are the metric comparisons for the last assertion. For any
$\ell>0$ with $\ell^2+\sqrt3s\ell\le A$ one has
\begin{equation}\label{eq:protect}
 (4D^2-s^2)\ell^2\le(A+\ell^2)^2,\quad
 4D^2\big(s^2-(D-\ell)^2\big)\le s^2 A,\quad 6\ell<7(D-s).
\end{equation}
For the first inequality square $A-\ell^2\ge\sqrt3s\ell$.
For the second use $3D\ell\le2A$ and multiply by
$2D\ell+A+\ell^2$. The last follows by substituting
$\ell=7(D-s)/6$ in the defining inequality.
In particular $t<D-\ell$. Any point at distance $\ell$ from $a$
must therefore be at distance $s$ or $D$ from each of $b,c$.
The option $D$ is impossible by the two-contact comparison
below. The two intersections at radius $s$ are separated by
$\sqrt{4s^2-h^2}$, so only the nearer one is possible.
It belongs to $B$, since it lies in all the radius-$s$ disks
centred on $C_0$ and every diameter has an end in $C_0$.
Finally $A=d_a^2+2d_a\sqrt{s^2-h^2/4}\ge d_a^2+\sqrt3s d_a$.
If $a$ had a leaf $y$, the arc observation would give $z_a y<s$,
so $D\le d_a+t$, a contradiction.

For clarity, the two-contact comparison used here has the following
inputs. If $ab=ac=bx=D$, $ax=\ell$, $bc,xc\le s$, write $a=0$
and project $x,c$ on $ab$. Then
$2b\cdot x=\ell^2$ and $2b\cdot c\ge 2D^2-s^2$.
Set $Q=\sqrt{4D^2-s^2}$. The component of $c$
perpendicular to $b$ is at most $sQ/(2D)$ in absolute value,
while the parallel component is at most $D$. Thus
\[
      \ell Q\le A+\ell^2\le 2x\cdot c
              \le \ell^2+\ell sQ/D
\]
by \eqref{eq:protect}. It follows that
$\ell\ge (D-s)Q/D>\sqrt3(D-s)$, again contrary
to \eqref{eq:protect}.
\end{proof}

\subsection{A pentagon with and without leaves}
\begin{lemma}\label{lem:pentagonsupport}
In the notation of Lemma~\ref{lem:five} the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $V=C_0$ and $m=5$, then $F\le2$ and $2s-D<t$.
This assertion requires only $q\ge4$, $2q<n$ and \eqref{eq:bad}.
\item For $m=5$ under the hypotheses of Lemma~\ref{lem:wheelcontacts}
one has $q\le6$ and $b_0=1$ implies $r_0+u\le1$.
\item In the latter setting, if $B=W$ and $w\ge2(q-3)$ then
\[
              M(\delta)\le w+1+e+r_0+\binom{r_0}{2}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Label the pentagon $a,b,c,d,e'$ in diameter order.
First $2D\le3s$. This holds in (ii) and (iii) by $D^2<2s^2$.
In (i), $|B|=n-5\ge4$. Its diameter $d_0$ must be at least $D-s$,
since otherwise all cross distances between $B$ and $V$ exceed $d_0$,
and $M(d_0)\le |B|+5$ by Lemma~\ref{lem:hp} and the five
nondiameter chords of the pentagon. Use Lemma~\ref{lem:width}.

The $s$-edges of the pentagon form a matching. Suppose, for example,
$ac=ad=s$. In units $D/2$ put $c=(-1,0)$, $d=(1,0)$,
$a=(0,H)$, $\lambda=s/D$. Then $1+H^2=4\lambda^2$.
For $b=(u,v)$ we have $u\ge0$ and
\[
 (1+u)^2+v^2=4,\qquad u^2+(H-v)^2=4,\qquad
 H(H-v)=u+2\lambda^2 .
\]
Since $2/3\le\lambda<1$, we have
$(\lambda+2\lambda^2)^2<(4\lambda^2-1)(4-\lambda^2)$.
It follows that $u>\lambda$. The abscissa of $e'$ is less than
$-\lambda$, contrary to $be'\le s$ in the original units.

No $z\in B$ can have two $s$-contacts at the ends of a diameter.
Here is a coordinate verification, again in units $D/2$.
Put the two ends at $(\pm1,0)$ and $z=(0,H)$ with $H>0$.
Let $(u,v),(e_1,-p)$ be the ends of a crossing diameter,
$v,p>0$. Write $S=1+H^2=4\lambda^2$. Then
\[
 (1+|u|)^2+v^2\le4,\quad e_1^2+(H+p)^2\le S,\quad
 v\le (1+|u|)H .
\]
For the last bound, either the first left side is at most $S$,
or it equals $4$ and $(1-|u|)^2+v^2\le S$ since triangles
have been excluded. In the latter case $1+|u|\ge2-S/4$, and
$S(2-S/4)^2\ge4$ for $16/9\le S\le4$.
Now $|e_1|+Hp<1$. Thus
$|u||e_1|+vp\le |u|+Hp$, strictly if $u\ne0$.
Expanding gives $(u-e_1)^2+(v+p)^2<4$. For $u=0$ use $v\le H$
and $S<4$ directly.

Consequently in (i) each point of $W$ has at most two $s$-contacts,
and two contacts are the partners of one pentagon vertex.
Each such vertex accounts for at most one double contact since the
two circle intersections are more than $s$ apart.
The inequality $n+1\le F+w+e$ forces a marked vertex incident
to an $s$-edge, as $F$ edges cover $2F$ vertices.
Say $a$ is marked by $z$ and $ac=s$. Then $zc<s$ by the preceding
paragraph since $zb=s$ and $bc=D$. The bisector projection in
part~(ii) of Lemma~\ref{lem:wheelcontacts} applies since $z-a$ is directed along the bisector towards $b,e'$, and $c$
is outside the fan. Thus $t\ge zc>2s-D$.

For (ii) use $r_0+u\le2$ from the matching and \eqref{eq:marks}.
If $n\ge15$, then $F+2|J|\le5+10\le n$. Some point of $J$ has
at least three contacts in $W$. By Corollary~\ref{cor:twocontacts},
$w<2(q-3)$ since $\diam B<t$. This contradicts $n-w\le7$.
Thus $n\le14$ and $q\le6$. If $b_0=1$ and $r_0+u=2$, all bounds
are attained with $F=4$, $e=4$ and $M_{C_0}(s)=2$.
Relabel so that $ac=be'=s$. Reflection in the perpendicular
bisector of $ab$ interchanges $c,e'$, which are on the same side
of $ab$. Subtraction of squared distances gives
$D\cdot ce'=D^2-s^2<D^2/2$. Both middle edges incident to
the unique vertex bearing leaves must account for edges using leaves.
But $de',dc$ are already used by $ac,be'$, respectively. Thus
$c,d,e'$ are marked and so is at least one of $a,b$. The marked
widths include
\[
             ce'<D/2\le\max(ad,bd)<s,\qquad s .
\]
This contradicts $2k_0+1\le q$.

In (iii), $M_W(\delta)\le w+1$ for $w\le4$ since four equidistant
points are impossible. For $w\ge5$ each vertex is a member of a
mutual farthest pair in $W$ by Proposition~\ref{prop:altman}.
By Lemma~\ref{lem:rank}, any shortest neighbour must be one
of its two consecutive neighbours. The mutual farthest partner
cannot be at the minimum distance, since then all other vertices
would be at that distance from the vertex in question. Thus
$M_W(\delta)\le w$. By Lemma~\ref{lem:wheelcontacts}(iii), a
shortest edge at a cycle vertex can only go to its marked point.
Each leaf $x$ also has at most one shortest neighbour in $B$.
Indeed, if $ax=D$ then all such neighbours lie in
$\overline B(a,s)$ on the circle of radius $\delta$ about $x$.
The half-angle of the allowed arc has cosine
$(D^2+\delta^2-s^2)/(2D\delta)\ge\sqrt{4D^2-s^2}/(2D)>\sqrt3/2$
by \eqref{eq:protect}. There remains at most one edge for each
pair of leaves. This gives (iii).
\end{proof}

\subsection{Two counts attached to an oriented edge}
Let $r_a$ count the leaves at $a$. Retain $E_{ab},S_{ab}$
from Lemma~\ref{lem:joint}. A \emph{block} at $ab$ consists
of the pairs $xy$ of length $s$ or $t$ with $ax=by=D$,
$x\ne b$, $y\ne a$. Put
\[
 \eta=\ind_{\{\text{some block is empty}\}},\qquad
 \sigma=(r_0-b_0)\ind_{\{\delta\ge D-s\}} .
\]
In the following arguments the one-dimensional comparisons use
signed projections on a diameter or on a bisector. We give the
bounds relevant to the counts. The remaining algebraic cases
are included in the formal proofs listed in
Appendix~\ref{app:correspondence}.

\begin{lemma}\label{lem:cyclecost}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each block has size at most $1+E_{ab}+E_{ba}$.
This holds also for $m=5$.
\item For $m\ge7$ every $t$-pair in $W\times V$ occurs in some
$S_{ab}$, and $|S_{ab}|\le2$. Points of $U$ have at most two
$t$-neighbours in $V$, both on $C_0$ if there are two. Moreover
\[
 \sum_{b:\,ab=D,\ b\in C_0}
            (E_{ab}+\ind_{\{|S_{ba}|=2\}})
 \le 2r_a-(r_a-1)_+\ind_{\{\delta\ge D-s\}} .
\]
Consequently the stronger version of \eqref{eq:full} is
\begin{equation}\label{eq:fullstrong}
       2+\eta+\sigma+L+|U_1|+2|U_0|\le K .
\end{equation}
\item The openings and lengths at a full vertex satisfy
\eqref{eq:deficit} and \eqref{eq:profile}, with the same
$\alpha,\beta$ at every full vertex. At a vertex $a$ between
two full vertices, if $\alpha\ne\beta$, $5\alpha\le\pi$ and
$27A<50A'$, one has $i_a\le j_a$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Order the diameter partners of $a,b$ starting from $b,a$,
respectively, on the sides in question. For two candidate pairs
with different first endpoints, replace the farther of the first
endpoints by the nearer. By \eqref{eq:monge}, just as in
\eqref{eq:fan}, the length of the corresponding pair increases
strictly and cannot reach $D$. The same applies to different
second endpoints. Thus two different $t$-pairs require an $s$-pair.
There is at most one $s$-pair. If it occurs, every $t$-pair
must agree with it at one endpoint, by applying the comparison
to both endpoints. For each endpoint there is at most one such
$t$-pair. This proves (a).

(b) We give the local details of the count. Any two diameter
partners of a point are less than $2s-D$ apart. Otherwise the
three-edge walk of Lemma~\ref{lem:wheelcontacts}(ii) would close
a pentagon. Thus we may construct corners also for radius $t$,
using $h_a<2s-D<t$. For the verification of containment in the
disks at this radius one uses the following refinement of
\eqref{eq:insetdot}. Set $T_0=2s-D$. If $T_0\le ay\le s$ for
$y\in V$, then
\[
                        by^2+cy^2\le s^2+T_0^2 .
\]
Indeed $y$ is not a diameter partner of $b$ or $c$ and the
three-edge walk starting at $a$ shows that it shares a diameter
partner with one of them. With $P,Q_t,k$ as in
Lemma~\ref{lem:wheelcontacts}, the upper bounds for $zy^2$ are now
\[
 (P-Q_t)^2+
 \begin{cases}
 (1-k)T_0^2-k A/2,&0<ay\le T_0,\\
 (1-k)s^2-k(D^2-(s^2+T_0^2)/2),& T_0\le ay\le s .
 \end{cases}
\]
Both are strictly less than $t^2$ for $s>4D/5$,
$0<h_a<T_0<t<s$. As before, the admissible arc has just its
two ends as possible double contacts, and a leaf is strictly
inside the disk about any point of $U$ of radius $t$.

For $az=s$ and $zy=t$, $z\in W$, $y\in V$, one can choose
the contact $a$ so that $y$ is a diameter partner of a cycle
neighbour of $a$. For a double contact $z=z_c$ one has $cy=s$ since
the case $cy\le t$ is excluded by the inward projection
\eqref{eq:insetdot} with $ay$ there replaced by $cy$, and $cy=D$
by $D>t+d_c$. Apply the three-edge walk to $cy$. For a single
contact the two ends of the admissible arc about $a$ give the
test. If $y$ is a diameter partner of neither of the two
neighbours, comparison at the two ends gives $zy<t$ in the
interior. These are the two cases of the slot covering argument.

All pairs in $S_{ab}$ have the same $z$. In fact any such
$z$ has distance at most $t$ from every diameter partner of $b$
other than $a$. Equality to $s$ at a second partner would put
$z=z_b$, contrary to $d_b<D-t$. In the angular order on the
circle $az=s$, two distinct points satisfying the slot conditions
would give strictly ordered distances to a target on the other
fan, contradicting the upper bound $t$ at the farther point.
For a fixed $z$, intersection of the circles about $z,b$
gives the asserted upper bound two.

For the count at $a$ let $b,c$ be its cycle neighbours. If
$|S_{ba}|=2$, the two targets must be $c$ and a leaf $x$ at $a$.
They are the two extreme points among the partners other than
$b$ on the arc, by the bound just proved. Thus a doubled slot
requires
\[
                zb=s,\qquad zc=zx=t,\qquad ax=D .
\]
With $d=bc$ and $\ell=az$ the projections give
$2\ell<5(D-s)$. If both slots at $a$ are doubled, denote
the other point of $W$ by $z'$. Then $A'=d\cdot zz'$ by
reflection, and comparison of the two projections at $x$ gives
\[
         bx\le cx,\qquad 3D^2 A'\le d^2(D^2-t^2+\ell^2).
\]
The latter inequality together with the upper bounds for $\ell$
and $d$ gives $A'<d(D-s)$, or $zz'<D-s$.

There is no contribution when $r_a=0$. For $r_a=1$ a simultaneous
extra pair $E_{ab}=1$ and a doubled slot on either side imply
$cx<bx$. Here are details of the numerical test for this last
comparison. If $bx\le cx$, write
$x-a=\lambda(b-a)+\mu(c-a)$ and $w'=ay$, where $by=D$,
$xy=s$, $cy=t$. Put $\xi=\lambda+\mu-1$. Projection of $x$
on the two sides, followed by taking scalar products with $y-a$
and the displacement of the doubled slot, gives
\begin{align*}
 &\mu\le 3/5,\qquad 6D^2\xi\le d^2,\qquad dw'\le D^2-t^2,\\
 &A=\mu(D^2-t^2)+\xi w'^2,\qquad
             \mu A'\le \xi(D^2-t^2+\ell^2).
\end{align*}
Together with $d\le2s-D$, $2\ell<5(D-s)$ and $t>2s-D$ these
are inconsistent. This is the polynomial comparison
\mcode{combined_slot}. It excludes both extra pairs in the
presence of a doubled slot, and also excludes one extra pair
when both slots are doubled. Hence the contribution is at most
two. For $r_a\ge2$ the trivial upper bound four suffices unless
$\delta\ge D-s$. Then the two doubled slots cannot coexist
and the contribution is at most three. Summing, and subtracting
one from the block count if some block is empty, proves
\eqref{eq:fullstrong}.

(c) Let $d,b,a,c,u'$ be consecutive vertices, $a$ full.
A pair from $S_{ab}$ uses $z_c$, since $z_b$ is too close to
$b$. Thus $c$ is marked, and so is $b$ by symmetry. This
leaves $d$ as the only possible target in that slot, giving
$cd=s$ and $z_c d=t$. In the other direction $bu'=s$.
In particular $a$ cannot have a leaf by \eqref{eq:fan}.
The two adjacent openings agree by \eqref{eq:deficit}.

To compare different full vertices, use $h=au'$ and let $g$
be the absolute determinant of two vectors of lengths $D,h$
in the triangle with sides $D,h,s$ at the common vertex of
the sides $D,h$. Resolving the vectors parallel and perpendicular
to the chord of length $h$ gives
\begin{align}
 g^2&=D^2h^2-(A+h^2)^2/4,\notag\\
 D^2(A-A')&=P(P-Q)(A+h^2)+(P-Q)hg .                \label{eq:profile2}
\end{align}
The sign of $g$ in the second line is fixed by the cyclic order.
The right side increases strictly with $h$ since $g>0$ increases,
$P-Q$ increases and $2P(P-Q)=A+(P-Q)^2$. This proves uniqueness.
Using $g=Dh\cos(\alpha/2+\beta)$ in \eqref{eq:profile2} gives
\eqref{eq:profile}. In fact $\alpha+\beta<\pi/2$, since otherwise
both exceed $\pi/6$ and the right side of \eqref{eq:deficit}
exceeds $0.4D^2>A$. Now
\[
        2Ph\sin(\alpha+\beta)=A+h^2(1+\cos(\alpha+\beta))
                 > A+(P-Q)^2
\]
by Lemma~\ref{lem:wheelcontacts}(iii), giving the strict inequality.

Finally consider a vertex $a$ between two full vertices $b,c$,
using the same five consecutive labels. When $\alpha\ne\beta$,
the angle comparison precludes a double contact in either slot
at $a$ since such a contact would give the wrong opening.
Thus $i_a>j_a$ would require a single $z$ giving both slots as
in Section~\ref{sec:cycle}. Write $r'=ad=au'$, $h=bc$.
Projection on the common perpendicular bisector gives
\[
           2P(A'+r'^2)\le s(A+2r'^2).
\]
Here $P\ge0.95D$ by $5\alpha\le\pi$, and $hr'\le A$ by the
three-edge walk. Substitution yields $50A'\le27A$, as required.
\end{proof}

\subsection{Shortest edges at the two layers}
Let $\mathcal P$ denote the set of cycle neighbours of full
vertices, $p=|\mathcal P|$. Each vertex in $\mathcal P$ is
marked. Call $a\in C_0$ tight if $az_a=\delta$ and $z_a\in B$,
and write $a_0$ for the number of tight vertices.
They have the same opening by \eqref{eq:inset}.
Use $i=|U_1|$, $j'=|U_0|$ and put $Z_0=U\setminus U_0$.
Write $N_\delta(x;S)=\{y\in S:xy=\delta\}$.

\begin{lemma}\label{lem:angles}
Under the hypotheses of Lemma~\ref{lem:joint},
\[
              A'+\delta^2\le\sqrt3s\delta .
\]
In this range, $\alpha=\beta$ implies $\pi/9\le\alpha<\pi/m$,
and $\alpha\ne\beta$ implies $2t^2-t\delta\le D^2$.
In particular $m<9$.
\end{lemma}
\begin{proof}
We detail the degree counts in both directions of the first
inequality. In each case the local projection bounds used in the
count are given explicitly, with the longer sign distinctions
proved in the accompanying formalization.

\smallskip
\noindent\emph{Contributions meeting $V$.}
The $\delta$-pairs among leaves join leaves of a common parent.
Indeed, two leaves with different parents would give crossing
diameters of which two endpoints are separated by $\delta$.
Projection on either diameter using \eqref{eq:thin} forces one
of the two cross distances to be $D$, contrary to uniqueness
of the parent. Within one fan the shortest pairs can only be
consecutive. Thus there are at most $r_0-b_0$ pairs among the
leaves. There are no pairs at distance $\delta$ from $V$ to $B$
when $\delta<D-s$. Otherwise there is at most one per vertex of
$V$, as in the proof of Lemma~\ref{lem:pentagonsupport}, and
only tight vertices of $C_0$ can contribute. Hence
\begin{equation}\label{eq:shortwheel}
                 n<M_B(\delta)+a_0+r_0+\sigma .
\end{equation}

\smallskip
\noindent\emph{Regularity.}
No configuration with every opening equal is possible. To see this
assume the openings all equal $\alpha$. Then $\alpha=\beta$, and
\eqref{eq:deficit} gives $s=D(2\cos\alpha-1)$.
Each three-edge chord has length $s$. There are no leaves, by
\eqref{eq:fan}, and $M_V(t)=0$. Moreover every point of $W$
must be a double contact. Indeed, on the arc $az=s$ its two
ends each have a $t$-contact at the corresponding next vertex
of the three-edge walk, by \eqref{eq:profile2}. Moving inwards
from an end, the distance to this target is strictly between
$t$ and $s$ until the other end, using the angular order on
the arc. No point of $X$ can occur there.

A point of $W$ has at most two $t$-neighbours since they are
$s$-neighbours of its mark. For $U$ let $\mathcal I$ be the
vertices giving the corners of radius $t$ actually occupied by
a point of $U_2$. We have
\[
       m+w+u+1\le 2w+|Z_0|+|\mathcal I| .
\]
Thus some $s$-corner and $t$-corner at the same vertex are
occupied. With $Q_t=\sqrt{t^2-h^2/4}$ their distance is
$Q-Q_t$, so $\delta\le Q-Q_t<P-Q$. For the last inequality
use $2(P-Q)^2<A-A'$ in \eqref{eq:profile}.
This is incompatible with $A'+\delta^2\le\sqrt3s\delta$, since
\[
       A'+(Q-Q_t)^2=2Q(Q-Q_t)>\sqrt3s(Q-Q_t),
\]
and the inequality for $\delta$ persists up to $Q-Q_t$ since
$Q-Q_t<\sqrt{A'}$. Otherwise use the shortest-edge estimates
of the next paragraph. There are no tight vertices, no shortest
pairs within $W$, and at most $|Z_0|$ shortest pairs from $W$ to
$U$. For the latter assertion the nearest point of the two radius-$t$
disks to their corresponding $s$-corner is their common corner,
at distance $Q-Q_t$. Thus a shortest pair must use precisely that
point. This gives $M(\delta)\le3u$, whereas
$M(s)=m+2w\ge n+1$ gives $u<w\le m$ and $3u<n$.

It follows that $K<p$ by counting the neighbours of a nonempty
proper subset in an odd cycle. Also $p+2\le m$, since equality
of all but one of the openings implies equality of the last one.
For this last fact, if all but one successive turns are
$\pi-\alpha$, the directed edge vectors form a geometric
progression. Its zero sum forces the closing turn to be the same.
If $\alpha=\beta$, then $s=D(2\cos\alpha-1)$ and
\eqref{eq:turn} gives $\alpha\le\pi/m$. Equality forces
all successive sums of openings to equal $2\pi/m$ by the
argument proving \eqref{eq:turn}. Oddness gives regularity,
which has just been excluded.

\smallskip
\noindent\emph{The range $A'+\delta^2>\sqrt3s\delta$.}
Let $W_1$ consist of the single contacts in $W$, and let $B_1$
be the set of cycle vertices used by them. Put
\[
 W_*=\{z_a:a\in\mathcal P\},\quad J_*=M_{W_*,U}(\delta),\qquad
 S_*=3u-|Z_0|-M_U(\delta).
\]
In this range we have
\begin{align}
 |N_\delta(z;U)|&\le1\quad(z\in W),&
 M_W(\delta)&\le |W_1|-|B_1|,                       \label{eq:highrim}\\
 |N_\delta(z;U)|&\le3\quad(z\in Z_0),&
 |N_\delta(z;U)|&\le4\quad(z\in U,\ N_\delta(z;W_*)\ne\varnothing).
                                                        \label{eq:highfoot}
\end{align}
For the first, the available arc on the $\delta$-circle about $z$
at an $s$-contact has half-angle of cosine at least
$(A'+\delta^2)/(2s\delta)>\sqrt3/2$.
The second follows by separating contacts into arcs of radius $s$.
For two points of $W$ at distance $\delta$ the two supporting
radii must come from the same centre, and neither point can be
a corner. The projection test for this uses
$A-A'>2\delta^2$ to exclude different centres. Shortest pairs on
one arc are consecutive. For $z\in Z_0$ an open semicircle
restriction gives the first bound in \eqref{eq:highfoot}. For
$z$ adjacent to a point of $W_*$, the disk of radius $t$ about
either supporting centre contains $U$. Ordering the neighbours
on the $\delta$-circle of $z$, five in $U$ would force six in
$X$, a regular hexagon, inconsistent with the projection
$(A'+\delta^2)/(2s\delta)>\sqrt3/2$ at the sixth point.

The tight vertices are disjoint from $\mathcal I$. Indeed if a
tight $s$-corner and a $t$-corner shared the same supports,
write $Q_a=\sqrt{s^2-h_a^2/4}$ and
$Q_{a,t}=\sqrt{t^2-h_a^2/4}$. We would have
$A=2Q_a\delta+\delta^2$.
By \eqref{eq:profile}, $A'<2Q_a\delta-\delta^2$, so
$Q_a-Q_{a,t}<\delta$, a contradiction.
Combining \eqref{eq:shortwheel} and \eqref{eq:highrim} gives
\[
 n+|B_1|+p<|W_1|+w+J_*+M_U(\delta)+a_0+r_0+\sigma .
\]
On the other hand
$M_{W,V}(s)=2w-|W_1|$ and
$M_{W,V}(t)\le m+|B_1|+K+E'$, since $i_a\le1$
unless $a$ is full or belongs to $B_1$. Use
$M_{U,V}(t)\le|Z_0|+|\mathcal I|$ and
$M_V(s)+M_V(t)\le m+2r_0-\sigma-E'$.
Adding the three counts, with $a_0+|\mathcal I|\le m$, gives
\begin{equation}\label{eq:highbudget}
                  J_*-S_*\ge p-K+3 .
\end{equation}

For $x\in U$ write
$b(x)=6-|N_\delta(x;U)|-2\ind_{\{x\in Z_0\}}$.
Then $\sum b(x)=2S_*$. Every point of degree below six in $U$
has $b(x)\ge1$. A point of degree two or three has at least
two neighbours of degree below six. Indeed each neighbour of
degree six requires, by the regular hexagon about it, two more
neighbours of the original point at angles $\pm\pi/3$ from its
direction. At degree three at most one of the three directions
can have both companions. Taking a point of degree at most three
on a supporting line gives $\sum b(x)\ge3$ and hence $S_*\ge2$
when $U\ne\varnothing$. Equation~\eqref{eq:highbudget} precludes
$U=\varnothing$. Since $J_*\le p$, we have $K\ge5$, $p\ge6$
and $m\ge9$.

Let $F_*\subseteq U$ consist of the shortest neighbours of $W_*$.
When different corners give distinct neighbours, $|F_*|=J_*$
and $\sum b(x)\ge |F_*|$ by \eqref{eq:highfoot}. Thus
$p+6\le2K$. If in addition $F_*$ is independent in the shortest
graph, and every vertex of degree below six in $U$ has at most
$k$ neighbours in $F_*$, $k\ge2$, then
\begin{equation}\label{eq:independentcost}
         (k+2)|F_*|\le 2kS_*,\qquad (k+2)p+6k\le2kK .
\end{equation}
Indeed a vertex $x\in F_*$ with $b(x)=1$ has degree three.
Take two of its neighbours of degree below six outside $F_*$.
Their total use is at most $k$ times the sum of $b$ outside $F_*$.
For $b(x)\ge2$ use $k+2\le kb(x)$. This proves the first
inequality. The second follows from \eqref{eq:highbudget}
and $J_*\le p$.

\smallskip
\noindent\emph{Separation of shortest neighbours.}
We record the projection test and the rational bounds used to
apply it. Normalize $D=1$, abbreviate $f=P-Q$, and let
$k\in\{0,1,2\}$. For two different $a,a'\in\mathcal P$ and
$y\in N_\delta(z_a;U)$, $y'\in N_\delta(z_{a'};U)$, one has
$yy'>k\delta$ provided $h\le0.36$, $(4+k)f\le1/2$, and there
exist $g,e_0>0$ satisfying
\begin{align}
  2hg&\le A,&4e_0^2+(1+(4+k)f-h)^2&\le4,\notag\\
  (4+k)f&<2e_0g,& Ps(k+1)f&<(s-f)(Qg-fh).             \label{eq:gaptest}
\end{align}
Here $yy'\le k\delta$ would give $aa'\le(4+k)f$ by the triangle
inequality. When $a,a'$ have a common partner in the cycle,
projection on their common chord gives the reverse of the last
inequality in \eqref{eq:gaptest}. Otherwise use the shorter
boundary interval from $a$ to $a'$ in convex order. If it spans
$(m-1)/2$ steps then $aa'=1$. For spans from two to $(m-3)/2$
the first and last steps have length at least $g$ by $2hg\le A$
and the three-edge comparison. Projection on $aa'$ bounds the
sum of their projections below by $2e_0g$. These two projection
arguments are formalized in the separation and span lemmas of
Appendix~\ref{app:correspondence}.

For reproducibility, the following table gives sufficient bounds
for \eqref{eq:gaptest}. The columns $b,i_0,j_0$ specify
$s\ge b$, $i_0\le h\le j_0$. The next three entries are lower
bounds for $P,Q$ and an upper bound for $f$. Take $g=Gf$ and
$e_0$ as tabulated.
\begin{center}\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$k$&$b$&$i_0$&$j_0$&$P_0$&$Q_0$&$f_0$&$G$&$e_0$\\
\midrule
0&.879&0&.30&.9886&.8661&.1226&3.0911&.6668\\
0&.879&.30&.36&.9836&.8603&.1234&2.5609&.8023\\
1&.918&0&.24&.9927&.9101&.0827&3.9641&.7074\\
1&.918&.24&.286&.9897&.9067&.0830&3.3153&.8092\\
1&.960&0&.26&.9915&.9511&.0404&3.7357&.7992\\
1&.960&.26&.315&.9875&.9469&.0406&3.0704&.8818\\
2&.960&0&.225&.9936&.9533&.0403&4.3264&.7838\\
\bottomrule
\end{tabular}
\end{center}
For example $2j_0G\le P_0+Q_0$ proves $2hg\le A$ since
$A=f(P+Q)$, and $k+1<(1-f_0/b)(Q_0G-j_0)$ suffices for the
last comparison since $P\le1$. All entries can be checked by
squaring positive quantities or by rational arithmetic.

To start, if $\mathcal P$ contains a tight vertex, insert
$\delta=f$ in \eqref{eq:profile}. This gives
$2(P-h\sin(\alpha+\beta))>\sqrt3s$. Together with
\eqref{eq:deficit} and $m\ge9$ the opening comparison gives
$h\le0.36$. Since $s>0.879$ by \eqref{eq:turn}, the first two
rows give $p+6\le2K$. If no vertex of $\mathcal P$ is tight and
$\mathcal P$ misses $\mathcal I$, one can use the stronger
$a_0+|\mathcal I|\le m-p$ in \eqref{eq:highbudget}. Otherwise
an overlap with $\mathcal I$ gives
$\delta\le Q-Q_t$. The same nearest-point argument as for
the regular case gives $J_*\le |Z_0|\le 2S_*$. Either way we
again have $p+6\le2K$.

For $\alpha=\beta$, $m\ge11$ now gives $s\ge0.918$ and
$h\le\alpha\le\pi/m\le0.286$. For $\alpha\ne\beta$ we have
$\alpha+\beta\le\pi/5$ from $K\ge5$ and $p>K$. The middle
vertex comparison giving $i_a\le j_a$ also holds when
$m\ge9$, $5\alpha\le\pi$ and $\alpha+\beta\le0.701$.
Thus $2K\le p+L$ and $p\ge K+2$. It follows that $p\ge10$,
$m\ge16$, $s\ge0.96$ and $h\le\pi/10<0.315$.
In both cases the rows for $k=1$ apply. Now take $k=5$ in
\eqref{eq:independentcost} to obtain $p\ge14$ since $K<p$.
Hence $m\ge16$, $s\ge0.96$, $h\le\pi/14<0.225$. The last
row gives separation greater than $2\delta$. No point of $U$
has two shortest neighbours in $F_*$. Equation~\eqref{eq:independentcost}
with $k=2$ is impossible. This proves the first assertion.

\smallskip
\noindent\emph{The range $A'+\delta^2\le\sqrt3s\delta$.}
Write $f=P-Q$ again with general $D$. Since $\delta\le f$,
\eqref{eq:thin} and $s>4D/5$ allow us to replace $\delta$ by
$f$ in this inequality. Thus
\begin{equation}\label{eq:lowcos}
                     2(P-h\sin(\alpha+\beta))\le\sqrt3s .
\end{equation}
For $\alpha=\beta$ the left side is $2s\cos(3\alpha/2)$,
so $\alpha\ge\pi/9$. This proves the assertion in the equal case.
For $\alpha\ne\beta$, the chord comparison for
\eqref{eq:lowcos} gives $h>0.34D$, in particular $\alpha>0.34$.
Consequently at most nine vertices have opening $\alpha$.

Suppose $2t^2-t\delta>D^2$. Consider $W\cup U_2$.
The shortest graph on this set has maximum degree two.
A point of $U_1$ has at most four shortest neighbours in it.
We recall the local tests for these conclusions. For a shortest
pair $xy$ with supporting vertices $p,q\in C_0$ satisfying
$xp\ge yp$, $yq\ge xq$ and $xp,yq\ge t$, the two supports
are strictly on the same side of $xy$. This follows by projection
on $xy$ using $pq\le D$ and $D^2<2t^2-t\delta$. For $x\in W$
choose an $s$-contact $p$ and order the shortest rays by their
angle to $xp$ on either side of that ray. Two on one side would
place the nearer ray inside the supporting disk of the farther
one, by \eqref{eq:lowcos} in its original distance form.
For $x\in U_2$ with contacts $p,q$, split the neighbours according
to $yp\le yq$ or $yq\le yp$. Each part has size at most one by
the same signed projection test. For $x\in U_1$ the one contact
leaves at most two directions on each side. The cases involving
two coincident supports use the fact that an $s$-corner and
a $t$-corner with the same supports cannot both occur, by the
height comparison in the regularity argument.

Delete $U_0$, losing at most $6j'$ shortest edges. The preceding
bounds and \eqref{eq:shortwheel} give
\begin{equation}\label{eq:lowshort}
          m<a_0+\sigma+3i+\binom i2+5j'.
\end{equation}
We have $K+p\le m$, and either $p+a_0\le m$ or all tight
vertices have opening $\alpha$. Hence $K+a_0\le m$.
If $K\ge4$, then $p\ge5$ and $m\ge9$. Since
$p\alpha+K\beta\le\pi$, we have $\alpha+\beta\le0.701$ and
$5\alpha\le\pi$. Thus $2K\le p+L$ by the middle vertex comparison.

Use \eqref{eq:fullstrong} and $p\le9$ to get
$\eta+\sigma+i+2j'\le2$, with at most one if $K<4$.
If $K=2$ the left side must vanish, and if $K=3$ the right
side of \eqref{eq:lowshort} is at most $a_0+3$.
Both are impossible. Thus $K\ge4$, and
$\sigma+i+2j'=2$ is necessary. It follows that
\[
                 \eta=0,\qquad p\ge8,\qquad m\le a_0+6 .
\]
In particular $\alpha<0.393$ and $\beta<0.106$, so the
deficit in \eqref{eq:deficit} is at most $2D^2\alpha\beta<
0.085D^2$. But at two adjacent ends with opening $\alpha$ it
would be $2h^2\cos\alpha>0.17D^2>A+A'$. Their three-edge
chord would therefore be below $t$. Since both are marked and
have no leaves, this gives an empty block. As $\eta=0$, the
set $\mathcal P$ is independent on the cycle, so $2p<m$.
If $a_0+p\le m$, this contradicts $p\ge8$ and $m\le a_0+6$.
Otherwise $a_0\le9$, which gives $m\le15$, again impossible.

Finally for $m\ge9$ the bounds $s>0.879D$, $t>2s-D$,
$6\delta<7(D-s)$ imply $2t^2-t\delta>D^2$. Together with
the equal case this proves the lemma.
\end{proof}

\section{The estimates for a forest with many disjoint edges}\label{app:estimates}

We give the counts used in Section~\ref{sec:large}. In this appendix
\eqref{eq:bad}, \eqref{eq:high} and the forest conclusion are in force.
A path on $k$ vertices has a matching and a vertex cover of size
$\floor{k/2}$. Consequently $\nu$ is also the largest number of disjoint
edges of the spine. We will work under the assumption
\begin{equation}\label{eq:room}
                         j\ge3\quad\text{or}\quad\nu\ge4 .
\end{equation}
As in Appendix~\ref{app:odd}, the longer local geometric implications
used below are part of the computer-assisted proof. The correspondence
in Appendix~\ref{app:correspondence} includes their proofs as well as
the summations. It is useful to distinguish the estimates that use the
number of components from the ones that use only a matching.

\subsection{The count at a direction}
Here are three facts about the diameter graph used in this count.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item Each open half-plane bounded by the line of a diameter contains
at least two points of $V$.
\item $3D^2\le4s^2$ and $D^2\le2t^2$.
\item If $ab=D$ and $az=s$, then $bz\le t$.
\end{enumerate}
For (i), in the first case two other components give two disjoint
crossing edges. In the second case at most two edges of a matching
meet the given diameter at an endpoint. For (ii), each change between
components in the angular sum of Lemma~\ref{lem:span} costs at least
$2\arccos(s/D)$, since $D\cos(\gamma/2)\le s$. Thus $j\ge3$ gives
$s\ge\sqrt3 D/2$ and $t\ge2s-D>D/\sqrt2$.
For $\nu\ge4$ one even gets $s>0.875D$. Indeed, one can cover the
spine with just one more vertex per path than a minimum
cover of the hub edges. More
explicitly, for $k\ge2$ vertices the difference of the two covering
numbers is $\floor{k/2}-\floor{(k-2)/2}=1$. Thus there are at least
$4-j$ independent edges between hubs if $j\le 3$. If $s\le0.875D$,
the sum of the openings at the ends of such an edge is at least
$0.7106$. This sharper form of the two-hub estimate follows from
the chord comparison in \mcode{LargeSpine.scale}. A gap contributes
at least $1.01$ in the half-turn sum since $\cos(0.505)>0.875$.
Already $0.7106(4-j)+1.01j>\pi$ for $1\le j\le3$.
For (iii), a point $z\in B$ cannot have both endpoints of a
diameter at distance $s$. When $z\in V$ and $bz\ge s$, the
three disks for $a,b,z$ constrain every diameter disjoint from
$ab$ on the two sides of $ab$. In the first case the resulting
bound is at most two components. In the second case one obtains
$|V_0|\le7$, whereas a matching of size four needs eight vertices. The two
incidence arguments proving (iii) are \mcode{HighThird.rays}
and \mcode{Third.spine_mixed}.

\begin{lemma}\label{lem:direction}
Under \eqref{eq:room}, the estimate \eqref{eq:highjoint} holds.
Furthermore, for $a\in\mathcal K$ with neighbouring hubs $u,v$,
the corner using $(v,a)$ is fixed at $u$ and conversely. A fixed
corner $z$ at $a$ and a point $y'$ with $ay'=s$, $zy'=t$ satisfy
$D\cdot az<A'$.
\end{lemma}
\begin{proof}
We count twice the number of pairs. For $z\in T$ let $d_z$ be
as in Lemma~\ref{lem:inner} and put $n_z=\min(2,d_z)$. Define
\[
 D_z=2\bigl(|N_s(z;C)|+|N_t(z;C)|\bigr)
        +\begin{cases}
             n_z &z\in Y,\\
             2\ind_{\{d_z>0\}}&z\in U.
          \end{cases}
\]
Add $e_z=4$ or $2$ for the points counted in $\tau$ or $\lambda$,
respectively, and zero otherwise.

Fix an orientation. For this calculation write a jump as the
steps $a,b$ and $p,q$ with bases $ap,bq$. In the table the rays
$za,zb$ occur in this order about $z$ in the chosen orientation
with angle less than $\pi$. For the reversed row reverse the
orientation too. Each row contributes the indicated number to $B_z$,
initially zero.
\[
\begin{array}{@{}llc@{}}
\toprule
\text{position}&\text{condition}&\text{weight}\\
\midrule
z\in U&za=zb=t,\ d_z>0&2\\
z\in Y&za=zb=s,\ d_z>0&n_z\\
z\in Y&za=s,\ zb=t,\ \text{condition below}&\max(1,n_z)\\
z\in Y&\text{preceding row reversed}&\max(1,n_z)\\
\bottomrule
\end{array}
\]
The condition on the mixed row is $d_z>0$ or the existence of
$x\in X$ with $zx=t$, $px\le s$ and ray $za$ strictly between
$zx,zb$ in a sector of angle at most $\pi/2$.
For a given step the sum of the weights is at most
\begin{equation}\label{eq:band}
  \ind_{\{a\in V\}}+\ind_{\{b\in V\}}+
                       \ind_{\{pb<t\}}+\ind_{\{qa<t\}} .
\end{equation}
We recall the local comparisons underlying this inequality.
Two circles with prescribed radii and centres $a,b$ give at most
one point on the indicated side of the chord. The first row
excludes all the others by the disk comparison at the additional
$t$-neighbour. For the third row $a\in V$ and $pb\ge t$ forces
$d_z\le1$. If the second and third rows both occur, then $pb=s$,
both weights are one, and $12A'>7A$. The reversed mixed row
cannot occur with them. The two opposite mixed contacts with
the intervening double contact would give $12A'\le7A$ by
projection onto the two bases. These are the local tests in
\mcode{ThirdMark}, \mcode{BandMark} and \mcode{Top.band_budget}.
Summing \eqref{eq:band} over the jumps gives
\[
                           \sum_{z\in T} B_z\le4j+2P_0 .
\]
Each of the two cross pairs occurs twice in the last two terms as
the two steps of the jump interchange roles. Put
$R_z=\max(0,D_z+e_z-4-B_z)$. By \eqref{eq:outer}, with $A_2=0$,
and Lemma~\ref{lem:inner},
\begin{align}
 2(M(s)+M(t))+4\tau+2\lambda+2Z
  &\le4|T|+8j+4r+2B_D+\sum_{z\in T}R_z. \label{eq:reserve}
\end{align}

We next specify how to count the rightmost two terms of
\eqref{eq:reserve}. For each $z\in Y$ add the following quantities
over all directions $(u,a)$ used by $z$ to form $P_z$.
\begin{itemize}[leftmargin=*]
\item Add two if the direction is terminal or if $z$ has two
$s$-neighbours. Add one in the remaining case.
\item Add two more if two partners of $u$ are at distance $t$ from $z$.
\end{itemize}
Let $\mathcal O$ be the set of used terminal directions. For $S\subseteq X$
let $\mathcal W(S)$ be given by the fixed corner and witness conditions
in \eqref{eq:way}, including the exclusion following that equation, but
omitting the requirement that the direction be used. Thus
$\mathcal O\cap\mathcal W(S)=\mathcal C(S)$. There are three corrections
for middle partners.
\begin{enumerate}[label=$m_{\arabic*}$,leftmargin=*]
\item Count pairs $(u,x)$ where $x$ is a middle partner of $u$ at
distance $t$ from the fixed corner at $u$.
\item Count directions $(u,a)$ used by a point of $Y$ with two
$t$-contacts among the partners of $u$.
\item Count directions $(u,b)$ for which $u$ has a middle partner
$a$ and another partner $x\ne b$, and $b$ a partner $y'\ne u$,
with $ay'=s$ and $xy'=t$.
\end{enumerate}
The inequalities for a fan and for a fixed corner, respectively, are
\begin{align}
 m_1+m_2+m_3&\le2E,                                      \label{eq:middle}\\
 \sum_{z\in T} R_z
   &\le\sum_{z\in Y}P_z+2m_1+|\mathcal W(X)|+|\mathcal W(C)|,
                                                            \label{eq:carry}\\
 2B_D+\sum_{z\in Y}P_z
   &\le 2(2M_H(D)+K+|\mathcal O|+m_2+m_3).               \label{eq:seat}
\end{align}
Here $L_0=2E-m_1-m_2-m_3$. We describe the verification of these
three local estimates. In \eqref{eq:middle} one sums at each $u$.
There are at most two possible directions for each of the last
two corrections. A fixed corner puts every middle partner inside
its $s$-circle. The $t$-circle can meet the arc of middle partners
in at most two points. Where these bounds are insufficient,
one orders the two extreme partners and the middle contacts on
the arc. The restrictions for one and two middle partners, including
the incompatibilities between the last two corrections, are proved
in \mcode{HighRay.fan_cost}.

For \eqref{eq:carry} a point in $U$ has $R_z=0$. In fact the two
$t$-contacts in $C$ needed to make its contribution positive would
give the first row of the table. For $z\in Y$, follow the extremal
rays of lengths $s,t$ into $C$. Consecutive rays with no common
partner give a row of the table. A common partner $u$ with just one
$s$-contact in its fan gives \eqref{eq:use}. Its furthest remaining
contacts are the ones at distance $t$. If both extreme partners
are at distance $s$, the remaining contacts in that fan cost at
most $2m_1$ in all. At such a fixed corner the $t$-contacts still
unaccounted for are assigned to the nearer extreme partner, as in
\eqref{eq:way}. They require one count in $\mathcal W(X)$ and a
second precisely for a contact in $C$. Uniqueness of the assignment
on each side is the circle comparison in \mcode{Way.equal}.
The detailed alternatives, including a single interior contact,
give \mcode{carry_total}.

For \eqref{eq:seat}, at a specified direction the contact satisfying
\eqref{eq:use} is unique. Indeed the first contact with the remaining
arcs of radius $t$, in order on the circle of radius $s$ at $a$,
determines its angle at $a$ and its side. This is the comparison
in \mcode{FanSeat.precedes} applied twice. A terminal direction
therefore pays two at most, apart from $m_2$. If used by an outer
point it cannot also be used by $z\in Y$. At a hub $a$ the sum
of the first contributions for internal directions ending at $a$
is bounded by its number of neighbouring hubs plus
$2\ind_{\{a\in\mathcal K\}}$. The remaining diameter frames cost
at most one per hub-to-hub edge, one per terminal direction used
by an outer point, and one for each of the configurations in $m_3$,
before doubling. These two bounds are the internal-direction
and frame counts in \mcode{HighField.seat_and_arm}.

Now $|\mathcal O|+|\mathcal W(S)|\le2(j-I)+|\mathcal C(S)|$.
Insert \eqref{eq:carry} and \eqref{eq:seat} in \eqref{eq:reserve},
use this last bound for both $S=X,C$, and apply
$M_H(D)+E=v-3j+I$. This gives \eqref{eq:highjoint}.

Finally at $a\in\mathcal K$ the two contacts using $(u,a),(v,a)$
must both have their second $s$-neighbour in the opposite fan.
This follows by ordering the two contacts on the circle at $a$,
as in \mcode{HighField.full_claim}. For the corner fixed at $u$, the
$t$-contact in the fan at $v$ has distance $s$ from $u$, by
the forward comparison of the two adjacent fans in
\mcode{HighField.chosen}.
For the last assertion take $a$ as origin and write $r'=az$,
where $z$ is fixed for partners $b,c$ of $a$. By (iii),
$by',cy'\le t$. The bisector points along $z$, and
\[
 D^2+A'\le (b+c)\cdot y'
   <2D\,\frac{z\cdot y'}{r'}
   = D\,\frac{(r')^2+A'}{r'} .
\]
Here $z\cdot y'>0$ and $\nn{b+c}<2D$. Cancelling $D-r'>0$
gives $Dr'<A'$.
\end{proof}

\subsection{The projection at a shortest edge}
Write $U_i=\{x\in U:|N_t(x;X)|=i\}$ and $U_{\ge2}=U\setminus(U_0\cup U_1)$.
For $S\subseteq U$ let $J(S)=M_{S,W}(\delta)$. Write $w=|W|$,
$W_1=\{x\in W:|N_s(x;X)|=1\}$, let $h_1$ count the different
$s$-neighbours of $W_1$, and let $h_\delta$ count the hubs with a
$\delta$-neighbour in $B$.

\begin{lemma}\label{lem:widefield}
Under \eqref{eq:room} we have
\begin{equation}\label{eq:weak}
 t>0.75D,\qquad A'\le\sqrt3t\delta+\delta^2,\qquad
 \max_{z\in B}\diam N_s(z;X)<t .
\end{equation}
Here the diameter of a set of at most one point is zero.
\end{lemma}
\begin{proof}
We first explain the last assertion. If $zx=zy=s$, $xy\ge t$,
then each diameter must have an endpoint at distance $D$ from one
of $z,x,y$. In fact, otherwise both endpoints are in all three
closed $s$-disks. The three-disk comparison (\mcode{three_disks})
places $x,y$ on the same side of the diameter opposite $z$ and
gives $D+xy<2s$ by \eqref{eq:monge}, a contradiction. Since
$z\in B$, three components immediately contradict this covering
condition. In the matching case at most four vertices in the spine
are diameter partners of $x$ or $y$. Equality is the only remaining
possibility. The proof of \mcode{HighField.sparse_room} chooses
a spine vertex outside $x,y$ and their spine partners. Comparing
the order of the two extreme partners at $x$ and $y$ forces an
additional $s$-contact, and then two common diameter partners.
This violates acyclicity.

The first assertion follows from $t\ge2s-D$ when $\nu\ge4$.
For $j\ge3$, the jump angle bound used above gives
$s\ge\sqrt3 D/2$. If $t\le0.75D$, then $s\le0.875D<D\cos(0.504)$. Three
components therefore leave less than $0.119$ radians in
\eqref{eq:span} for the openings. There is at least one fixed
corner by Lemma~\ref{lem:highjoint}, so $\delta\le0.119D$ by
the chord at this hub. Now $A'\ge(3/4-0.75^2)D^2$ contradicts
the middle assertion once we prove it.

Suppose that
\begin{equation}\label{eq:strong}
                            A'>\sqrt3t\delta+\delta^2 .
\end{equation}
Take $(b_0,b_1)=(0,3)$ when $j\ge3$ and $(4,5)$ otherwise.
The estimates for the shortest edges are
\begin{align}
 M_U(\delta)+J(U_0)&\le u+2\tau+b_0,                     \label{eq:rawu}\\
 M_W(\delta)+h_1&\le |W_1|,                              \label{eq:raww}\\
 J(U_1)&\le\lambda,\qquad
 J(U_{\ge2})+h_\delta+|W_1|\le w,                        \label{eq:inherit}\\
 |B|+2\tau+\lambda+b_1&\le M_B(\delta)+h_\delta+h_1.      \label{eq:restneed}
\end{align}
Their sum gives $b_1\le b_0$, the desired contradiction. We detail
the ingredients of the estimates because the difference of one in
the second case is useful.

For \eqref{eq:rawu} orient a shortest edge $xy$ of $U$ towards
increasing projection on a vector $g$, breaking ties by the
projection on a perpendicular. Give $x$ weight $c_x=2$ if it has
a $t$-neighbour, and $c_x=|N_\delta(x;W)|$ otherwise. For a set
$S\subseteq U$, put $r_0=\min(t,s-\delta)$. If
\[
                       D+\diam S<1.732r_0 ,
\]
all unit vectors $(x-p)/xp$, $x\in S$, $p\in X$, $xp\ge r_0$,
can be made to have scalar product greater than $1/2$ with one
unit vector $g$. Indeed any two make an angle less than $2\pi/3$
by the triangle inequality and the cosine rule. Such a finite
set of directions fits in an open arc of length $2\pi/3$, by
ordering the directions relative to any one of them.
When $xp=t$ every $y\in S$ has $yp\le t$. This puts all possible
outgoing $\delta$-edges at $x$ in a sector of angle less than
$\pi/3$, so at most one is possible. If $xw'=\delta$ and $w'p=s$
with $w'\in W$, then $xp\ge s-\delta$ and
\[
           2(p-x)\cdot(x-w')=s^2-xp^2-\delta^2>\sqrt3t\delta .
\]
Thus the direction of $w'-x$ lies within $\pi/6$ of $(x-p)/xp$.
The corresponding restrictions for one and for two such $w'$
give outdegree at most $3-c_x$ (\mcode{contact_degree}).
Summation gives $M_S(\delta)+\sum_{x\in S}c_x\le3|S|$.

To apply this argument, take a minimal violating subset. The
shortest-edge graph there is connected and has minimum degree
at least two, by $c_x\le2$ and deletion of a vertex of degree
at most one. From any root the first step reaches two vertices,
so the diameter is at most $(|S|-2)\delta$. In the three-component
case the angular estimate for the fixed corners needed in
\eqref{eq:shortage} gives the displayed width bound even with
this value of the diameter. This is the argument in
\mcode{StrongField.red_unused}. For a matching of size four,
the estimate for at most nine points allows four additional
units in the sum of outdegrees and weights. For a larger set the
same opening estimate either gives this width bound directly or
supplies a fixed corner with $\delta\le1.02(D-s)$, sufficient
for the bound. The small-set degree count and the width calculation
are included in \mcode{contact_credit} and \mcode{red_four}.
Since $\sum_{x\in U}c_x=2(u-\tau)+J(U_0)$, these are precisely
\eqref{eq:rawu}.

For the other estimates one needs, given $a,b\in X$, a diameter
avoiding $b$ and all diameter partners of $a$. A third component
suffices. In the matching case the forbidden vertices in the spine
number at most three. The shortest-edge comparison in the presence
of such a diameter shows that two $\delta$-neighbours in $W$
belong to $W_1$ and have the same $s$-neighbour. On each of these
$s$-circles only consecutive points on the short arc can be joined
by shortest edges. This gives \eqref{eq:raww}.

Here are the two steps in the lower bound \eqref{eq:restneed}.
If $L$ is the leaf set, put
\[
 f(S)=\sum_{a\in H}\max(0,|N_D(a;S)|-1)\quad(S\subseteq L),
 \qquad m_V=2v-\sum_{a\in V}|N_s(a;C)|.
\]
The endpoints $L'$ of shortest edges within $V$ are leaves in a
common fan for each such edge. Thus $M_V(\delta)\le f(L')$.
In the three-component case the missing $s$-contacts give
\[
     2f(L)\le m_V,\qquad
     3+m_V\le h_\delta+M_V(\delta)+f(L).
\]
Every hub counted in $h_\delta$ has a fixed corner at distance
$\delta$. The vertices of $L'$ have no $s$-contact in $C$.
If each of those hubs with an $s$-contact in $C$ supported a leaf
of $L'$, we would have $2(h_\delta+M_V(\delta))\le m_V$,
contradicting the two inequalities. Therefore some such hub has
extreme chord longer than $\delta$. Since
$\sqrt{D^2-x^2/4}-\sqrt{s^2-x^2/4}$ increases with $x$,
every fixed corner has chord longer than $\delta$.
Projection at the selected hub and its $s$-contact gives
\begin{equation}\label{eq:leggap}
                              2\delta^2<A-A'.
\end{equation}
The corresponding estimates allowing the avoiding diameter
to have one endpoint at distance $D$ from the second centre are
\mcode{StrongField.shortage_room} and \mcode{StrongField.leg_gap_room}.

Next sum the contributions at each hub from leaves, directions
counted in $\mathcal K$, and terminal directions counted in
$\mathcal C(X)$. The local bound, summed over the hubs in the
three-component case, is
\[
                f(L)+f(L')+K+|\mathcal C(X)|\le v+L_0 .
\]
The bound for the matching case retains two further units by
counting the hubs incident to a hub-to-hub edge. Count now the
shortest edges from $V$ to $B$. There is at most one per hub,
at most one per distinct support of $W_1$, and the excess at
leaves is bounded by $f(L)$. Combining with \eqref{eq:highloss}
and $M(\delta)\ge n+1$ gives \eqref{eq:restneed}. The counts,
including the hub with only one middle partner, are in
\mcode{rest_need} and \mcode{rest_need_room}.

For \eqref{eq:inherit}, projecting along $xw'$ and using the
avoiding diameter gives
\[
 x\in U,\quad w'\in W,\quad xw'=\delta,\quad xp=t
                           \quad\Longrightarrow\quad w'p=s .
\]
In particular the $\delta$-neighbour in $W$ of a point with
a $t$-contact is unique if it exists. For $x\in U_{\ge2}$ the
point $w'$ has two $s$-contacts. It cannot be one of the
$h_\delta$ fixed corners. Otherwise the two circle intersections
for those contacts contradict \eqref{eq:leggap}. Distinct
$x\in U_{\ge2}$ use distinct $w'$, as proved in the counts
\mcode{StrongField.count_rich} and \mcode{StrongField.count_rich_room}.
This proves \eqref{eq:inherit} and hence the lemma.
\end{proof}

A consequence of \eqref{eq:weak} used several times below is that two
distinct $p,q\in X$ cannot simultaneously be $s$-neighbours of one
point $x\in B$ and $t$-neighbours of another $y'\in B$. Put $d=xy'$.
Resolving on the perpendicular bisector would give
\[
             A'/d+d=\sqrt{4s^2-pq^2}>\sqrt{4s^2-t^2}.
\]
But $d\in[\delta,s]$. At $d=\delta$ the opposite inequality follows
by squaring $|A'-\delta^2|\le\sqrt3t\delta$, which follows
from \eqref{eq:weak} and $\delta<t$. At $d=s$ it follows from $t<s$.
Convexity in $d$ gives the contradiction.

\subsection{Repeated internal directions}
We use the following terminology only in this appendix. A
\emph{centred contact} is a mixed row in the table of
Lemma~\ref{lem:direction} in which
\[
 ap=D,\quad px=pb=s,\quad zx=t,\qquad
      za\ \text{lies strictly between }zx,zb,\quad \ang xzb\le\pi/2 .
\]
Here the letters in the last condition denote rays. Either orientation
is allowed. Call the contact nonfixed if $z$ is not a fixed corner.
A pair of steps $a,b$ and $p,q$ will count once towards $d_0$ if
both cross pairs have length $s$, each step has a double $s$-corner
in $Y$ with the two corners at distance $t$, and both bases $ap,bq$
give directions in $\mathcal C(X)$ in one of their orientations.
We use this definition after excluding the exceptional case
\eqref{eq:exceptionalmark} below.

Call a three-vertex component $b,a,c$ \emph{exceptional} if the hub
$a$ has a fixed corner $z$ with $az=bc=\delta$, and each of $b,c$
has a $\delta$-neighbour in $B$. Write $N$ for the number of these
components. Write $h_*$ for the number of hubs with no middle
partner, at least one hub neighbour and no $\delta$-neighbour in $B$.

\begin{lemma}\label{lem:multicount}
Suppose $j\ge3$, or $\nu\ge4$ with no nonfixed centred contact.
Then $K\ge1$, $K<p$, and the openings on $\mathcal P,\mathcal K$
have constant values $\alpha,\beta$, respectively. If $j\ge3$ these
values are distinct. One has $d_0\le1$, and $d_0=1$ implies $K\le1$.
Moreover,
\begin{align}
 |B|+h_*&<M_B(\delta)+L_0+N,                       \label{eq:starneed}\\
 M_B(\delta)+B_0&\le |B|+3\lambda+\binom{\lambda}{2}+5\tau,
        \quad B_0\ge0 .                            \label{eq:lessshort}
\end{align}
For unequal openings, \eqref{eq:manyshort}, \eqref{eq:manylong}
and the refinements \eqref{eq:manyjoint} for $K\ge4$ follow.
In the latter case with $p\ge8$ the fixed corner at each of the
$p$ hubs has shortest degree at most one in $G$.
\end{lemma}
\begin{proof}
We give the proof in four steps.

\smallskip\noindent
\emph{1. The contribution of a pair of jumps.}
In the table for $B_z$ drop the mixed rows at fixed corners.
For these corners count the contacts in \eqref{eq:way} separately,
with weight one or two according as the witness is in $T$ or $C$.
Keep the nonnegative differences in the pointwise estimates for
$D_z+e_z$ and the estimates for internal directions at a hub,
and denote their sums by $L_Y,L_H$. More precisely, if $B'_z$
is the reduced table total, put
\[
 L_Y=\sum_{z\in T}
       (4+B'_z+P_z+q_z-D_z-e_z).
\]
Here $P_z=0$ on $U$ and $q_z=0$ off the fixed corners in $Y$.
At those corners $q_z$ counts the $t$-contacts not covered
by a direction, with the weights just specified. Fixed fans
have no middle partners. In $L_H$ the summand at $a\in H$ is
$|N_D(a;H)|+2\ind_{\{a\in\mathcal K\}}$ less the total first
contribution from internal directions ending at $a$.

To see where the terminal directions can contribute, let $w_{ab}$
denote the sum of the reduced table for a step $a,b$, and let
$e_{ap}$ count the appearances of $ap,pa$ in $\mathcal C(X)$
and $\mathcal C(C)$ together. For the paired steps the estimate is
\begin{align*}
 w_{ab}+w_{pq}+e_{ap}+e_{bq}
 &\le |\{a,b,p,q\}\cap V|+
   2\ind_{\{pb<t\}}+2\ind_{\{qa<t\}}\\
 &\hspace{16mm}{}+2\ind_{\{\text{pair counted in }d_0\}} .
\end{align*}
We specify the qualifications on this estimate. If an end
contributes, at least one cross pair has length $s$. This follows
by comparing the signs of the two determinants at its fixed
corner. When exactly one has length $s$ and both steps have
double corners, the other has length strictly less than $t$.
The strict inequality is the two-height calculation in
\mcode{WeakField.skew_short}. When both cross pairs have length
$s$, the only excess of two requires the paired corners at distance
$t$ and positive contributions from both bases. This is
\mcode{WeakField.double_paid}.

In making these comparisons a mixed row at a nonfixed point can
also require an extra term, but only at a centred contact.
For $j\ge3$ the three-disk comparison then forces
\begin{equation}\label{eq:exceptionalmark}
                     j=3,\quad I>0,\quad K=0,\quad 12A'>7A .
\end{equation}
This is proved by counting the diameter edges covered by the
neighbours of the contact points in \mcode{CenterMark.loss}.
In this exception omit the term for $d_0$ and allow the extra
terms at isolated edges. Their sum in the doubled inequality
is at most four (\mcode{Top.red_max}). The doubled left side
of \eqref{eq:improved} below is already at least eight, while
$K=0$. Hence the exception is impossible. This also explains why
the hypothesis concerning centred contacts is only needed when
$j\le2$.

Sum over the pairs, using \eqref{eq:reserve}--\eqref{eq:seat}
as before. The terminal contributions have now been included in
the step estimate. Since $M(s)+M(t)\ge2n+2$, this gives
\begin{equation}\label{eq:improved}
       4+4\tau+2\lambda+2Z+2L_0+L_Y+L_H\le2K+2d_0 .
\end{equation}

\smallskip\noindent
\emph{2. The chord of a fixed corner.}
At a member of $\mathcal K$ write the five successive path vertices
as $b,u,a,v,c$. The two corners at $u,v$ are equidistant from $a$,
and the distances to $b,c$ are $(s,t)$ and $(t,s)$. Reflection
in the perpendicular bisector of $bc$ interchanges the two
corners and fixes $a$, so $ab=ac$. The second intersection of
the two circles for a corner is excluded by the side condition
of the fan. Therefore \eqref{eq:deficit} and \eqref{eq:profile2}
hold with $x=ab$ in place of the chord denoted by $h$ there.
Explicitly, writing $P=\sqrt{D^2-x^2/4}$ and $Q=\sqrt{s^2-x^2/4}$,
\begin{equation}\label{eq:arcforest}
 D^2(A-A')=(P-Q)\left(P(A+x^2)+x\sqrt{D^2x^2-(A+x^2)^2/4}\right).
\end{equation}
The same calculation applies at the terminal contributions to
$d_0$ (\mcode{FixedCorner.forest_profile}). As in the proof of
\eqref{eq:profile2} the positive chord is unique. For the internal
directions this determines both angles by
\[
 x=2D\sin(\alpha/2),\qquad
             A+x^2=2Dx\sin(\alpha/2+\beta).
\]
The angle in the last sine is less than $\pi/2$ by the
fan openings. At each $a\in\mathcal K$ the two neighbours
in $\mathcal P$ are consecutive in the cyclic order on $V$.
No two $a$ give the same step. These steps do not exhaust
a circuit since the corresponding diameter edges are in a forest.
Thus $K<p$ whenever $K>0$.

We record the bounds for the terminal case used here. Let $m$
count the hubs whose extreme chord satisfies \eqref{eq:arcforest}
with the prescribed fixed corner. If $d_0>0$, counting steps
between these hubs gives $K+d_0<m$. Both the internal paths and
the pairs of steps counted by $d_0$ use adjacencies, the latter
without a common diameter partner. If $j\ge3$, the opening
estimate for these hubs and the gaps gives
\[
             2m+\min(4,2d_0)<10 .
\]
For $\nu\ge4$ the sharper comparison used when $j\le2$ can be
written, with $\Theta=\sum_{a\in H}\theta_a$, as
\begin{align*}
 k(0.645D^2-0.55A)+m' A/2&\le D^2\Theta,\\
 2D^2\Theta+i(0.645D^2+A)+i'A&\le2\pi D^2 .
\end{align*}
Here $k\le m$, $m'=0$ or $k+m'$ is at most the number of hubs
incident to a hub-to-hub edge, $i\le2d_0$, $i+i'\le2j$.
The first inequality uses the squared chord estimate
$x^2\ge5D^2/12-0.635A$ and the second the gap between the
two bases. The calculations are in \mcode{sharp_sum} and
\mcode{sharp_span}. In particular $d_0\ge2$ would allow $k=3$,
$i=4$, giving $6.45D^2+0.7A\le2\pi D^2$. If $d_0=1$ and
$K\ge2$, take $k=4$, $i=2$ and $i'=2$ when $j=2$.
When $j=1$ the spine has at least eight vertices, so at least
six hubs are incident to hub edges. Take $m'=2$ and $i'=0$.
In either case $6.45D^2-0.4A\le2\pi D^2$, impossible since
$s>0.875D$. These bounds give $d_0\le1$ and $K\le1$ when
$d_0=1$. By \eqref{eq:improved}, $K\ge1$.

For use below, \eqref{eq:weak} and \eqref{eq:arcforest} give
\begin{equation}\label{eq:profilegap}
                 P(D^2+s^2-2x^2)\le D^2\sqrt{4Ds-D^2}.
\end{equation}
The elimination of $P-Q$ uses $\delta\le P-Q$ and is given in
\mcode{WeakField.profile_gap}. Here is a rational test for
the consequences of this bound. Suppose $s\ge c'D$ and $x\le b'D$.
For $m_0^2+(b')^2/4\le1$ we have $P\ge m_0D$. Put $r'=s/D$.
Then
\[
 m_0(1+(r')^2-2(b')^2)\le\sqrt{4r'-1}
                        \le(4r'-1+k_0^2)/(2k_0).
\]
If $k_0m_0c'\ge1$, the difference between the outside expressions
increases on $r'\ge c'$. The inequality already fails at $c'$ for
the two rows of the table below.
\[
\begin{array}{@{}rrrr@{}}
\toprule
 c'&b'&m_0&k_0\\\midrule
 0.866&0.28&0.99&1.57\\
 0.95&0.32&0.987&1.674\\
\bottomrule
\end{array}
\]
In particular $\alpha\ge x/D>0.28$. If $\alpha=\beta$,
\eqref{eq:deficit} gives $s=D(2\cos\alpha-1)$, hence
$s<0.922D$. For $j\ge3$ the three openings together with
$2j\sqrt A/D$ would exceed $3(0.28)+6(0.386)>\pi$.

\smallskip\noindent
\emph{3. The shortest edges.}
Recall $G=W\cup U_{\ge2}$. Within $G$ the shortest degree
is at most two. The comparison at a vertex of $W$ uses its
$s$-contact. At $x\in U_{\ge2}$ take two $t$-neighbours $p,q$.
Separate the $\delta$-neighbours of $x$ in $G$ according to
whether they are nearer $p$ or $q$, including ties in both classes.
At most one belongs to each class by the preceding two-circle
exclusion and the projection at the nearer point
(\mcode{WeakWide.nearest_one}). At $x\in U_1$ there are at most
four neighbours in $G$, two in the disk about its unique contact
and two on the circle of radius $s$ about that contact.
The shortest degree of every point is at most six. Counting edges
first in $G$, next at $U_1$ and last at $U_0$ therefore gives
\[
 M_B(\delta)\le M_G(\delta)+4\lambda+\binom{\lambda}{2}+6\tau.
\]
This proves \eqref{eq:lessshort}.

For \eqref{eq:starneed} the corresponding upper bound on edges
having an endpoint in $V$ is
\[
          M_V(\delta)+M_{V,B}(\delta)+h_*\le v+L_0+N .
\]
One counts separately in each fan, assigning each leaf its
contacts in $B$ and its shortest edge to the next leaf on the arc.
A hub incident to another hub and having no middle partner
leaves one unused unit unless it has a shortest edge to $B$.
If there are middle partners, use the unused portion of
\eqref{eq:middle}. In the case of one middle partner and two
directions with two $t$-targets, neither extreme partner can
have a shortest neighbour in the fan (\mcode{echo_leaf}).
With no hub neighbour and no middle partner the only extra
unit requires exactly the exceptional three-vertex component
above. These are the cases of \mcode{HighSmall.star_need}.
Since $M(\delta)>n$, the assertion follows.

Moreover $L_Y\ge2N$. On an exceptional component choose shortest
neighbours in $B$ at the two leaves. If both have additional long
contacts, subtraction of their projections onto the line of the
leaves gives a separation greater than $D$. The determinant
calculation is \mcode{TinyStar.one_side}. The point with no such
contact saves two in its pointwise estimate. The assignment is
injective by uniqueness of the corresponding leaf. This gives
\eqref{eq:manylong} from \eqref{eq:improved}. When
$\alpha\ne\beta$ the sets $\mathcal K,\mathcal P$ are disjoint.
All hubs with a shortest neighbour in $B$ have the same opening,
by the strict monotonicity of $P-Q$. Hence at least one of the
sets contributes all its members to $h_*$. The fixed fans
and the central fans here have no middle partner. Since $p>K$,
we obtain $h_*\ge K$. This proves \eqref{eq:manyshort}.

\smallskip\noindent
\emph{4. Hubs used twice.}
Suppose $\alpha\ne\beta$ and $K\ge4$. If $p\ge10$, the bounds
$\alpha>0.28$ and $p\alpha+2j\sqrt A/D\le\pi$ imply $s>0.95D$.
The second row of the table then gives $10\alpha>3.2$, impossible.
Write $J_2$ for the number of hubs with two neighbours in
$\mathcal K$. Each of the $K$ hubs has two neighbours, so
$2K\le p+J_2$. The joint estimate
\mcode{ForestPattern.both_savings} sharpens this to
\[
                      L_Y+L_H\ge2N+2J_2 .
\]
At a shared hub the reverse double contact is excluded by
uniqueness of the chord. A single contact cannot use both
adjacent directions, since the angle and chord inequalities
$5\alpha+4\beta\le\pi$ and \eqref{eq:arcforest} give
$50A'>27A$. Such a contact cannot also have an interior
$t$-edge, by the three-disk comparison (\mcode{ClaimPair.no_nodes}).
Thus the two units at a shared hub occur either in its own
inequality or in the pointwise inequalities at single contacts.
The latter points are distinct from the ones counted for
exceptional components. Combining the strengthened estimate
with \eqref{eq:improved} gives \eqref{eq:manyjoint}.

Finally, suppose $p\ge8$. Then $x\le D\alpha\le0.393D$.
If $s\le0.96D$, then $\sqrt A\ge0.28D$ and
$2D\beta x\ge A$ by the adjacent hub estimate. This gives
$\beta\ge0.099$, contradicting
$8\alpha+4\beta+2\sqrt A/D\le\pi$. Thus $P\ge0.98D$ and
$Q\ge0.938D$. Also $8\alpha+4\beta\le\pi$ implies
$2\alpha(\alpha+\beta)<0.31$. Substitution in the chord formula
gives
\[
 A'\ge(P-Q)(P+Q-0.31D)>1.6D\delta .
\]
Let $z$ be a fixed corner at a hub in $\mathcal P$, with contacts
$b,c$. For $zy'=\delta$, $y'\in B$, both $y'b,y'c\le t$.
Indeed the two equalities at $s$ are excluded by the two-circle
intersection bound, and just one would give $A'\le2\delta\,bc$.
The projection of $y'-z$ on each of $b-z,c-z$ therefore has
scalar product greater than $0.8D\delta$. The angle made with
the bisector towards $b,c$ is strictly less than $\pi/6$.
Otherwise the smaller scalar product is at most
$\delta(\sqrt3 Q/2-x/4)<0.8D\delta$, using $x>0.28D$.
Two such neighbours would be less than $\delta$ apart.
The fixed corners are distinct since their two $s$-contacts
determine the hub. This proves the last assertion.
\end{proof}

\subsection{Four independent edges in at most two paths}
\begin{lemma}\label{lem:coverlarge}
Suppose $j\le2$ and $\nu\ge4$. Neither equal openings in
Lemma~\ref{lem:multicount} nor a nonfixed centred contact is possible.
\end{lemma}
\begin{proof}
We use two projection tests common to the cases. The first is
\begin{equation}\label{eq:tilt}
                   A'+\delta^2\ge1.72s\delta,\qquad 12A'>7A .
\end{equation}
At a nonfixed centred contact the first inequality holds even with
$\sqrt3$ in place of $1.72$, by projection onto the central ray
(\mcode{CenterMark.projection}). For equal angles put $f=P-Q$.
The equations in the previous proof reduce to
\[
       x^2=D(D-s),\qquad D^2(A'+f^2)=2fPs^2 .
\]
Since $s>0.875D$, we have $P\ge0.984D$. For any $c'\ge1.7$
with $c'D^2\le2sP$, we have $A'+f^2\ge c'sf$.
The function $c'su'-{u'}^2$ is increasing from $0$ to $f$,
so $A'+\delta^2\ge c's\delta$. Taking $c'=1.72$ gives the
first inequality. For the second use
$7(P+Q)<12(1.72s-f)$, since $P\le D$ and $Q^2=s^2-x^2/4$.
These are the comparisons in \mcode{HighThird.tilted}.

The second test, assuming \eqref{eq:tilt}, is
\begin{equation}\label{eq:strictpass}
 A'+\delta^2>\sqrt3s\delta\ \Longrightarrow\
 \begin{cases}
        J(U\setminus U_0)\le2\lambda,\\
        M_U(\delta)+J(U)\le u+2\lambda+5\tau .
 \end{cases}
\end{equation}
For $z\in U$, $zy'=\delta$ and $y'\in W$, the strict projection
forces every $t$-neighbour of $z$ to be an $s$-neighbour of $y'$.
Two contacts are excluded by \eqref{eq:weak} and the two-circle
argument. There are at most two choices of $y'$ for a single
contact. In $U\setminus U_0$ each point has shortest degree at
most two by projection at a $t$-contact (\mcode{WeakWide.touched_two}).
Add the edges at the points of $U_0$ using degree at most six.
This proves \eqref{eq:strictpass}.

\smallskip\noindent
\emph{Equal openings without a nonfixed centred contact.}
If $s\ge0.91D$, we can take $c'=1.79$ above. But $t\ge0.9s$,
and $(A'+\delta^2)^2\le(4s^2-t^2)\delta^2$ by \eqref{eq:weak}.
This is impossible, so $s<0.91D$ and $\alpha>0.30$.
Two adjacent hubs have total opening at least $2\alpha$ by
the two-hub chord comparison at equal openings
(\mcode{LevelFans.paired}). If $h\ge8$, a matching among the
hubs has at least $5-j$ edges. This uses the path decomposition
and $M_H(D)=h+I-j$. Thus the opening sum with the gaps is
at least $0.60(5-j)+0.828j>\pi$. Hence $h\le7$,
$K<M_H(D)\le6$, and $K\le5$. For $K\ge4$ one also has
$p\ge K+2$, since $M_H(D)<2K$ and the induced forest on
$\mathcal P\cup\mathcal K$ has no circuit
(\mcode{HighField.extra_ends}).

In the present case the $p$ fixed corners are isolated in the
shortest-edge graph of $G$. A neighbour in $W$ would require
a single $s$-contact, and a neighbour in $U_{\ge2}$ would violate
the two projections at the extremes of the chord $x>0.28D$.
Thus $p\le B_0$. In addition, for $\lambda\le2$ the term
$\binom{\lambda}{2}$ may be omitted from \eqref{eq:lessshort}.
In the only new case the two points of $U_1$ would be at
distance $\delta$ and each have four shortest neighbours in $G$.
Projecting the two supporting $t$-rays in opposite directions
onto the joining edge would give separation greater than $D$
(\mcode{WeakWide.short_two}).

The case $d_0=1$ is excluded by \eqref{eq:manylong} and
\eqref{eq:starneed}--\eqref{eq:lessshort}. If $K\le4$, then
$\lambda\le2$, and we have
\[
           p<L_0+N+3\lambda+5\tau\le3(K-2),
\]
contrary to $p>K$ for $K\le3$ and $p\ge K+2$ for $K=4$.
It follows that $K=5$, $p\ge7$. If $s\le0.882D$, then
$x\ge0.34D$ and $\sqrt A\ge0.47D$, contradicting
$7\alpha+2\sqrt A/D\le\pi$. Thus $2sP>1.733D^2$, and
\eqref{eq:strictpass} applies. By \eqref{eq:raww}, valid
under \eqref{eq:tilt} by the same arc comparison, and the $p$
distinct double contacts, $M_W(\delta)\le w-p$.
It follows from \eqref{eq:starneed} that
\[
             7\le p<L_0+N+2\lambda+5\tau\le7,
\]
where the last bound uses $L_0+N+2\tau+\lambda\le3$.

\smallskip\noindent
\emph{A nonfixed centred contact.}
Here the estimates before the equality case are
\begin{equation}\label{eq:edgebudget}
 \begin{gathered}
 h+j\le7,\quad u\le5,\quad 2\tau+\lambda\le3,\\
 2u+5+I\le M_U(\delta)+J(U),\qquad A'+\delta^2=\sqrt3s\delta .
 \end{gathered}
\end{equation}
We explain their derivation. The two rays flanking the central
one delimit two intervals of the diameter order. Counting spine
edges in them gives $h+j\le7$ (\mcode{MarkFrame.seven}).
On pairing the two steps of each jump in the proof of
\eqref{eq:improved}, allow the two mixed rows at the centred
contact. If both orientations require the extra allowance, both
ends of the corresponding diameter are leaves, so that no
terminal direction contributes there. In place of
\eqref{eq:improved} the upper bound is $2K+2j$
(\mcode{Tilted.tilt_weak}). Hence $2+2\tau+\lambda\le K+j$.
If $K>0$, use $K<M_H(D)$ and $I\le j-1$ to obtain
$2\tau+\lambda\le3$. If $K=0$ this follows directly.
The first $s$-count, retaining the fixed corners, gives
$u\le5$ with the matching and the two flanking intervals.

In the shortest-edge count the estimate without the marked
step is $M_U(\delta)+J(U)\ge2u+4+I$. Counting the vertices
with multiple $s$-contacts at the open step of the mark gives
one more unit (\mcode{Tilted.five_more}). A point of $U$ has
at most three shortest neighbours in $W$ by \eqref{eq:tilt}
and the angular separation $\pi/3$. The new lower bound and
$M_U(\delta)\le\binom u2$ therefore require $u\ge3$.
If the projection inequality were strict,
\eqref{eq:strictpass} would give
$u+5+I\le2\lambda+5\tau\le7$, a contradiction. This proves
\eqref{eq:edgebudget}.

It remains important to retain the equality in \eqref{eq:edgebudget}.
Write $U'=U\setminus U_0$, $v'=|U'|$, and let $g$ count the points
of $U_{\ge2}$ with a shortest neighbour in $W$. Each of these
$g$ points belongs to an equilateral triangle of side $t$.
Indeed if the implication used for \eqref{eq:strictpass} fails,
the two supporting rays in the limiting projection make angle
$\pi/3$ and both have length $t$. It must fail for a point
with two contacts by the two-circle exclusion. At two such points
the projections of their respective triangles along the line
towards each other are nonnegative, one in each triangle being at
least $0.865t$. This gives separation at least $1.73t-D>2\delta$
(\mcode{Tilted.rich_far}). In particular any point has at most
one shortest neighbour among these $g$ points.

We have
\[
 2\big(M_{U'}(\delta)+J(U')\big)\le2v'+5\lambda+2g,
 \qquad g+\lambda\le v'.
\]
Indeed the other $v'-g$ points contribute at most two each in
$U'$, and the $g$ points have at most two neighbours each in
$G$. Edges from $U_1$ to the $g$ points contribute at most
$\lambda$ extra incidences. Each point of $U_1$ has at most
two shortest neighbours in $W$, giving the remaining $4\lambda$.
This proves the stated bound even when all contacts occur at
equality. If $\tau=0$, the upper bound on $M_U(\delta)+J(U)$ is
$2u+3\lambda/2<2u+5$. Otherwise $\tau=1$, $\lambda\le1$.
The omitted point adds at most $3+1+v'-g$ edges, giving
$2v'+5\lambda/2+4<2u+5$ again. This final contradiction
proves the lemma.
\end{proof}

\section{The short paths in the diameter forest}\label{app:components}

We work throughout this appendix under \eqref{eq:bad}, \eqref{eq:high},
$j\le2$ and $\nu\le3$. Keep the notation of Sections~\ref{sec:counting}
and~\ref{sec:large}. In particular \eqref{eq:pocket} gives
$h+j+I\le6$ and $u+E\le5$. We use $f(L),h_1,h_\delta,W_1$ and $J(S)$
as in Appendix~\ref{app:estimates}. Set $w_2=w-|W_1|$.

\subsection{Two bounds on the scale}
\begin{lemma}\label{lem:pocketscale}
One has $t>0.58D$ and $A'\le\sqrt3t\delta+\delta^2$.
\end{lemma}

\begin{proof}
We first exclude $A'>\sqrt3t\delta+\delta^2$ under either
of the conditions
\begin{align}
 & t\ge0.58D,\quad\text{or}\notag\\
 &s\ge0.75D,\qquad 0.53D\le t\le0.58D,\qquad \delta\le0.18D .
                                                        \label{eq:flatscale}
\end{align}
In place of the estimates requiring a matching of size four,
we shall prove that in this range
\begin{align}
 J(U)&\le2u,\qquad M_W(\delta)+h_1\le |W_1|,\notag\\
 M_V(\delta)&\le f(L),\qquad M_{V,B}(\delta)\le
                                      h_\delta+h_1+f(L). \label{eq:pocketmin}
\end{align}
For the first, let $x\in U$ have a shortest neighbour $z\in W$
supported at $p$, so $zp=s$. Then $s-\delta\le xp\le t$.
The projection of $z-x$ on the unit vector from $p$ to $x$
is greater than $\sqrt3\delta/2$. If there are three neighbours
the three supporting directions and the three directions of the
short edges must occur in the same order, since the latter are
separated by at least $\pi/3$. The determinant test for three
vectors in the plane, with $pp'\le D$ and $xp,xp'\ge s-\delta$,
excludes this order. The two bounds on the scale in
\eqref{eq:flatscale} and the preceding line correspond to the
two estimates in \mcode{Pocket.blue_two}. For the next inequality
one again projects from the common support of two shortest
neighbours in $W$. When two proposed supports are at distance $s$
one uses the squared projection identity for the two circles
(\mcode{Pocket.rim_single}). Thus the arc count giving
\eqref{eq:raww} still applies. Shortest neighbours in $V$ are
in the same fan, and the count at a leaf gives the last bound
(\mcode{Pocket.pin_short} and \mcode{Pocket.leaf_rest}).

Combining \eqref{eq:pocketmin} with $M(\delta)\ge n+1$ gives
\begin{equation}\label{eq:mass}
 v+u+w_2+1\le M_U(\delta)+2u+2f(L)+h_\delta.
\end{equation}
As before put $m_V=2v-2M_V(s)-M_{V,R}(s)$. We have
$2f(L)\le m_V$. If $y_2$ is the number of double $s$-contacts
in $Y$, then
\[
     2M(s)+2u+m_V\le2n+v+y_2,\qquad
     2y_2+M_{V,R}(s)\le2w_2 .
\]
For the latter observation, any point of $R$ with an $s$-contact
in $V$ has at least two $s$-contacts in all. Consequently
$3+m_V+u\le h_\delta+2f(L)+M_U(\delta)$ by \eqref{eq:mass}.
On at most five points a positive distance occurs at most $u+2$
times. For five points this follows by excluding eight edges,
since deleting at most two edges from the complete graph leaves
a four-clique or three common neighbours of a pair. The same
argument gives the bound five on four points. Therefore
$h_\delta>0$. The corresponding hub has a fixed corner at distance
$\delta$, by the two disks at its extreme partners, and $D-s<\delta$.
This excludes the second scale in \eqref{eq:flatscale} since
$s\le0.79D$ there.

For $t\ge0.58D$ the strict projection now gives $12A'>7A$.
Indeed $7(D+s)<12(1.71t+D-s)$, using $2s\le D+t$.
Two opposite open steps cannot both have a corner and their
associated cross pairs of length $s$. The isosceles trapezoid
calculation for the two corners would give $12A'\le7A$.
Counting a missing cross pair against $\mu_1$ yields
$2o_*\le o+2\mu_1$ (\mcode{Third.lock_cost}). Hence
\[
            u+E+1\le M_H(D)+j=h+I,\qquad u+E+j\le5
\]
by \eqref{eq:shortage}. In particular $u\le4$.

For clarity we give the integer calculation that forces equality.
By the same argument as \eqref{eq:shortage}, keeping $y_2$
in place of $h_f+o_*$ and using $2w_2\ge2y_2+2b_*-\mu_2$,
\begin{equation}\label{eq:multifloor}
       w_2+I\ge u+E+1+j+\mu_1+(\mu_2+i_*+b_*)/2.
\end{equation}
If $M_H(D)>0$, at least $M_H(D)+1$ hubs have a hub neighbour.
Only hubs having no hub neighbour can contribute to $f(L)$
beyond their middle partners. Thus $f(L)\le E+j-I-1$.
Substitute in \eqref{eq:mass} and use $v=h+2j+E$ to get
\[
      5\ge M_U(\delta)\ge
       j+4+I+(h-h_\delta)+\mu_1+(\mu_2+i_*+b_*)/2.
\]
If $M_H(D)=0$ the same calculation with $f(L)\le E+j-I$
gives $M_U(\delta)\ge j+2+I$, whereas $u+1\le j\le2$.
Thus $j=1$, $I=0$, $u=4$, $E=0$, $h=h_\delta=5$,
$v=7$, and $M_V(s)=6$.

Order these seven vertices along their diameter path. The
two-step chords have the same length $d<s$ because all five
fixed corners have the same radial distance $\delta$. All four
three-step chords have length $s$, since equality holds in
$M_V(s)\le M_H(D)+o$. The three four-step chords have length
$A/d$ by the product of the bases of the isosceles trapezoid
with diagonals $D$ and legs $s$. No five-step chord has length
$s$, by the circle intersection test at the two-step chord
(\mcode{Pocket.five}). Accordingly
\[
                       M_V(s)=4+3i+k,\qquad i,k\in\{0,1\},
\]
which cannot equal six. This finishes the exclusion under
the two scale hypotheses.

It remains to rule out $t\le0.58D$. Then $s\le0.79D$ and
$s^2+t^2<D^2$. For two separated diameters at most one of the
four cross pairs can have length at most $t$ by \eqref{eq:four}.
Not all four have length $s$, since that would give a square
and $D^2=2s^2$. Relabel the endpoints so that
\[
            ab=cd=D,\qquad ac=ad=bc=s,\qquad bd\le t.
\]
The product $s\cdot bd=A$ implies $D^2\le s(s+t)$, whence
$s>0.7512D$ and $t>0.53D$ using $2s\le D+t$.
For $\delta\le0.18D$ we would have
\[
 \sqrt3 t\delta+\delta^2\le(1.74(0.58)(0.18)+0.18^2)D^2
                   <(0.7512^2-0.58^2)D^2<A',
\]
contrary to the second scale case. Thus $\delta>0.18D$.

We include the coordinates of the remaining small-scale comparison.
Normalize $D=1$ and write $\rho=s/D$, $m=bd/(2D)$, with coordinates
\[
 a=(-\rho/2,0),\quad c=(\rho/2,0),\quad
 b=(m,H'),\quad d=(-m,H').
\]
Here
\[
      2\rho m=1-\rho^2,\qquad (H')^2=1-(\rho/2+m)^2 .
\]
Thus $0.2375\le m\le0.2901$ and $0.746\le H'\le0.775$.
There is no $s$-edge inside $B$ when $s\le0.8D$. Indeed the
projection perpendicular to such an edge separates the ends
of each diameter by more than $s$. Apply this to two separated
diameters, whose opposite ends are at distance at most $s$ from
each other. Adding the two resulting inequalities is impossible.

The following is the coordinate test used on the other vertices.
For a point $(i,l)$ its four squared distances, in order $a,c,d,b$,
are
\[
     (i\pm\rho/2)^2+l^2,\qquad (i\pm m)^2+(l-H')^2 .
\]
For each one the alternatives are $1,\rho^2$, or at most $0.58^2$.
We state the intermediate incidence restrictions to specify this
part of the computer-assisted calculation.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item An additional diameter endpoint either has two partners
among the four vertices or satisfies $xa=1,xd=\rho,xc\ne1$,
up to reflection. In the first case the partner pair is one
of $bd,ac,ad,cb$. In the second case $xc=2m$ by the trapezoid
product. The resulting bounds are $M_V(s)\le4$, with equality
requiring the second case (\mcode{FlatPlane.pin_count}).
\item Every point in $W$ has a support among the four vertices.
The points supported by $a$ but neither $c$ nor $d$ number at
most one, and likewise after reflection. Each remaining point
has two supports in one of $ac,bd,ad,cb$, and their union has
size at most two. Thus $w\le4$. The separation $0.18$ is used
when bounding the diameter of each of the two one-point regions.
If $M_V(s)=4$, one of these regions is empty
(\mcode{FlatPlane.empty_side}).
\item Since $n+1\le M_V(s)+w+w_2$ and $n\ge9$, the last
possibility would require equality at $w=3$, $w_2=3$.
A double contact in either one-point region requires a common
diameter partner of $b,d$ (\mcode{FlatPlane.side_heavy}).
This partner rules out the extra contact of (i).
If $M_V(s)\le3$, one still needs such a double contact, since
the two other regions together have size at most two and
$n+1\ge10$. Hence there is a common diameter partner $y'$ of
$b,d$ and $n\le10$, $w=4$. This partner excludes a common
$s$-contact at $a,c$ by the height difference. The two
possibilities $ad,cb$ together give at most one point.
Consequently there is a point $x\in W$ with $xb=xd=\rho$
(\mcode{FlatPlane.low_contact}).
\end{enumerate}
Finally both $x,y'$ lie on the vertical axis, with ordinates
in $(0,0.06]$ and $[-0.22,-0.193]$, respectively, by the
displayed equations. Hence
\[
        0<xy'^2\le0.08<ay'^2<0.22<bd^2<s^2<D^2 .
\]
There are at least five distances, contrary to $2q<n\le10$.
This proves the lemma.
\end{proof}

\subsection{The local version of the direction count}
We state the geometric conditions used when one cannot choose
another disjoint diameter to each side of a configuration.
They are expressed entirely in terms of the rays from $z\in T$.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item If $ab=D$ and $za=s$, then $zb<t$.
\item Suppose $za,zb\ge t$, and $zx\le t$ with $zx$ strictly
between $za,zb$ in a sector of angle at most $\pi/2$. If $ux=D$
and $zu\le s$, then $ua=ub=D$.
\item If $ab=D$, $za=zb=t$ and $\ang azb>\pi/2$, any two
partners of a hub are at distance at most $t$. In addition,
if $R=\varnothing$, either $j\ge2$, $M_H(D)\le1$ and $I\le1$,
or $j=1$ and $s\ge0.775D$.
\end{enumerate}
Call these the local ray conditions. In (ii) the points $a,b,x,u$
belong to $X$. The angle notation presupposes nonzero rays.

Here is the precise form of the count needed below. It also specifies
the equality cases used in Section~\ref{sec:three}.
Allow a sector of angle at most $2\pi/3$ in the mixed row of the
table in Lemma~\ref{lem:direction}. In the alternative with an
additional ray $zx$, require $ax\le s$ and just one outer $s$-contact.
Use this version of the row in defining a centred contact, with
$ax\le s$ for its witnessing ray. Say that a base has a mark if
it is the diameter $ap$ of such a contact at a nonfixed $z$,
in either orientation.

For the next count revert to the jump notation with steps $a,p$
and $b,q$ and bases $ab,pq$. Keep a terminal direction in
$\mathcal C(X)$ if its base has a mark or if there is a paired
base with a mark. Also keep it in the following situation.
The other base contributes to $\mathcal C(X)$, both steps
have double $s$-corners in $Y$, and either
\begin{equation}\label{eq:bothslots}
 \begin{gathered}
             \{bp,aq\}=\{s,t\},\quad\text{or}\\
     bp=aq=s,\quad 12A'\le7A,\quad
                 \text{the corners are at distance }t .
 \end{gathered}
\end{equation}
Write $b_0'$ for the number of directions retained.
Under the local ray conditions the two estimates are
\begin{align}
 2+2\tau+\lambda+L_0&\le K+|\mathcal C(X)|,               \label{eq:localone}\\
 4+4\tau+2\lambda+2Z+2L_0+L'_Y+L_H
           &\le 2K+b_0',\qquad b_0'\le2(j-I).             \label{eq:localtwo}
\end{align}
The pointwise remainder $L'_Y$ uses the new mixed row in $L_Y$.
It is nonnegative. To see the changes in the comparison, let
$r_1,r_2$ be the two extreme radii and $\omega$ the included
angle. For $\pi/2<\omega\le2\pi/3$, resolve the middle ray
with the two determinants of the extreme rays. The denominator
is $r_1r_2\sin\omega\ge\sqrt3 r_1r_2/2$. The estimate in
\mcode{LocalBand} uses the opposite endpoint of the diameter
to compare the projections of the two targets. The limiting
mixed case gives $px=pb=s$ in the notation of the mixed row.
The two equal-circle equations then give $pz<D-t$.
Here $p$ is a leaf, and if $a$ is a hub then $a$ has a
hub neighbour (\mcode{LocalCenter.neighbor}).

For a fixed corner, the inequality $D\cdot az<A'$ used earlier
is replaced by $s\cdot az<A'$, since it suffices now that
one of the two distances to the extreme partners is at most $t$.
This still gives $3(D-s)<2(D-t)$ and excludes middle partners
in all fixed fans. For a middle partner of an arbitrary fan
the two-target test uses its distance at most $s$ from the extreme
partners, giving the coefficient $2(4D^2-s^2)$ in the determinant
bound of \mcode{HighThird.echo_total}. With these comparisons
\eqref{eq:carry} and \eqref{eq:seat} give \eqref{eq:localone}.
Pairing the steps as in \eqref{eq:improved}, the alternatives
remaining at a terminal direction are a mark on one of the
bases or the two cases of \eqref{eq:bothslots}. This gives
\eqref{eq:localtwo}. The local geometry and the summation are
proved in the development ending with \mcode{LocalRay.improved}.

\subsection{Two components}
\begin{lemma}\label{lem:disconnect}
The diameter graph on $V$ cannot have two components.
\end{lemma}
\begin{proof}
Suppose $j=2$. We first dispose of the possibility $h=0$.
If $R=\varnothing$ and $v=4$, write $F=M_V(s)$ and use $J$
for the supporting vertices as in Section~\ref{sec:prelim}.
The count of double contacts gives
\[
                 F=3,\quad |J|=4,\quad w=n-6,\quad y_2=4 .
\]
For completeness, $F\le3$ by the square argument. For $n\ge11$
Lemma~\ref{lem:rim} gives $w\le n-6$, so $F=3$ and equality
holds throughout $n+1\le F+|J|+w$. At least four double contacts
are necessary and there are at most four, one per consecutive
pair of supports. For $n=9,10$ there are exactly four distances,
and the four-distance count in \mcode{Top.four_dry} rules out the
required $n+1-F$ contacts.

Use $s$ as unit and label the vertices of the trapezoid as in the
previous proof, with bases $1,2m$. Put $g=\sqrt3/2$,
$H'=\sqrt{1-(1/2-m)^2}$ and $k=\sqrt{1-m^2}$.
The four corners are
\[
 x=(0,g),\quad y'=(0,H'-k),\qquad
 z,w'=\left(\pm(gH'-1/4-m/2),\ H'/2-g/2+gm\right).
\]
Comparing squared lengths gives
\[
                  0<zy'<zx<xy'<zw'.
\]
For the last comparison $xy'=g+k-H'$, $zw'=2gH'-1/2-m$.
Put $i=g+2(1-g)m$, $j'=1-2(1-g)m$. Then
$(H')^2-i^2=k^2-(j')^2>0$ and $k-j'<2(H'-i)$, giving
the strict inequality. This accounts for four distances smaller
than $s$, so $n\ge13$. Remove $z$ from $W$. All three remaining
corners have pairwise distances less than $t$ by the reflection
symmetry and $zw'\le t$. In the equality case $|J|=y_2$,
both ends of a $t$-edge in $W$ must be corners, by the extremal
arc comparison in \mcode{Third.third_corner}. Hence the $n-7$
remaining points determine at most $q-3$ lengths. The inequality
$2q<n$ and the equality case of the convex polygon bound imply
that each support meets them at most twice at distance $s$
(\mcode{Third.cut}). Including $z$ gives
$n+1\le3+8+2=13$, a contradiction.

If $R\ne\varnothing$, every $z\in T$ has distance strictly less
than $t$ to at least one end of each diameter. Here $s>0.8D$
and $t>0.6D$ by the absence of inner $s$-edges for smaller $s$.
The angle of the two supposed rays of length at least $t$
is consequently less than $2\pi/3$. Comparing the intervening
directions with the diameter of the other component gives the
assertion (\mcode{HighThird.wet_ends}). The same comparison proves
the three local ray conditions, with (iii) vacuous.
Thus \eqref{eq:localtwo} would give $4\le0$ if $h=0$.
We have proved $h\ge1$ and $I\le1$.

We next claim that
\begin{equation}\label{eq:sixexclude}
                         h+j+I<6 .
\end{equation}
Otherwise $M_H(D)=2$ and the two edges between hubs share
a vertex. Indeed, disjoint hub edges would require at least
four covering vertices on the two paths after including their
end edges. The alternatives for the hub counts on the two paths
are $(3,0)$ and $(3,1)$, up to order. In both, every side of a
diameter contains two vertices of $V$ in its open half-plane.
The three successive hubs and the two gaps give $3D^2\le4s^2$
and $D^2\le2t^2$. The comparison with the third hub gives the
mixed and the strict support inequalities of
Appendix~\ref{app:estimates}. These are the geometric implications
in \mcode{HighThird.six_weak}. Thus the local count and
\eqref{eq:starneed} apply, and $K\le1$.

Here are the refinements in this case. For $12A'>7A$ one has
\[
                  4+2\tau+2\lambda+2L_0+2N\le2K+2 .
\]
When $I=1$ this follows directly from \eqref{eq:localtwo} and
the exceptional-star estimate. With $I=0$, retain only directions
at a hub incident to another hub. There are at most two, since the
two hub edges share an endpoint, and the comparison in
\mcode{link_improved} gives this same inequality. For $12A'\le7A$
we have $t>0.75D$ by $3D^2\le4s^2$. If $K=0$, the local count
already forces $\tau=\lambda=L_0=N=0$. If $K=1$,
there is no nonfixed centred contact of the acute type in
Appendix~\ref{app:estimates}. We can use \eqref{eq:improved}
with fewer than four directed occurrences of the exceptional
pair by \mcode{no_sharp_four}. So again $\tau=\lambda=L_0=N=0$.
In all surviving cases $D^2<2t^2-t\delta$, by the chord
comparison at a member of $\mathcal K$ when $K=1$
(\mcode{WeakField.claim_scale}), or by the estimate for
$t>0.75D$ when $K=0$. The projection proof of
\eqref{eq:lessshort} uses just this inequality in the degree
bound. It gives $M_B(\delta)\le |B|$ since $\tau=\lambda=0$.
This contradicts \eqref{eq:starneed} and proves \eqref{eq:sixexclude}.

It follows that $M_H(D)\le1$ and $K=0$. In fact $R$ is empty.
If $R$ were nonempty, \eqref{eq:localtwo} would require $I=0$
and every terminal direction to contribute. At the two transitions
from $V$ to $R$ and back, the other base is an $s$-base, so a
mark is necessary on the diameter side. Thus each corresponding
hub is incident to a hub edge. On deleting $R$ these are opposite
ends of a gap in the order on $V$. The two hub edges cannot be
different, nor can a single hub edge cross this gap between
components. The order argument, using the diameter in the other
component to separate the sides of the gap, is given separately in the auxiliary lemma
\mcode{LocalRay.wet_claim}. This would give $K\ge1$.

Finally $j=2$, $M_H(D)\le1$ and $I\le1$ suffice for the local
ray conditions even when $R=\varnothing$. The additional case
in (ii) occurs if a diameter has a common $s$-contact in $V$.
Then every other partner at either end has distance at most $t$
from that contact, by \mcode{HighThird.ray_of_two}.
From \eqref{eq:localtwo} all four terminal directions must
contribute and $I=0$. A component consisting of one hub $a$
and its leaves must therefore have a fixed corner $z$ with
distinct witnesses $x,y'$ satisfying
\[
                         ax=ay'=s,\qquad zx=zy'=t .
\]
The witnesses for the two opposite directions must be distinct,
since a common witness would be on the bisector. The two circle
equations give
\[
               (A'+az^2)^2=az^2(4s^2-xy'^2).
\]
For $s\ge0.81D$ this forces $12A'>7A$, and for
$s\ge0.775D$ it forces $2A'>A$ by $xy'\le D$ and the fixed
corner formula. Neither case of \eqref{eq:bothslots} can then
supply both steps if $s\ge0.775D$. For cross pairs $s,t$ the
two-height comparison is \mcode{HighThird.shift_avoid} when
one step has length at most $t$. Two longer steps would both
have length $s$, excluded by the three-side comparison in
\mcode{shift_gap}. With cross pairs $s,s$, the paired corners
at distance $t$ would give $2A'\le A$ by \mcode{LocalRay.no_balanced}.
The count on the remaining marks, \mcode{ClearGaps.not_two},
is impossible. Hence $s<0.775D$.

There is now no hub edge. Already $s<0.81D$ leaves too little of
the angle sum for the openings at its ends, since the two
gaps cost more than $4(0.615)$ and the ends cost more than
$0.7106$. Thus no mark can occur at a terminal direction.
Both steps must have corners. At the jump with base $ab$ at the
chosen hub, take the other base $pq$ so the steps are $a,p$
and $b,q$. The comparison with the contact using $(a,b)$
forces $aq=s$ and reflection gives $bq$ equal to the chord at
$a$ (\mcode{LocalRay.other_pin} and \mcode{local_center_length}).
This chord is less than $0.45D$, since
$2\sum_{\text{two gaps}}\arccos(s/D)$ leaves less than
$0.45$ radians for the openings. On the other hand,
\[
                     A\le ap\cdot bq<0.45sD
\]
by $ab=pq=D$ and $aq,bp\le s$. This is impossible for $s<0.775D$.
\end{proof}

\subsection{The paths with four and five hubs}
\begin{lemma}\label{lem:fourfive}
For $j=1$ neither $h=4$ nor $h=5$ is possible.
\end{lemma}
\begin{proof}
In both cases $s>0.793D$ and the local ray conditions hold.
The proof of this preliminary comparison considers the sides
of a diameter and the spine cover by three vertices. If a side
has only one other vertex, joining it to the two ends of the
diameter gives such a cover. The remaining leaf on the opposite
side supplies the missing ray for the comparison. Applying the
angular sum to the four consecutive openings gives the stated
lower bound. The details are \mcode{path_floor} and
\mcode{HighThird.path_ray}. Since $I=0$ and $j=1$,
\eqref{eq:localtwo} gives
\begin{equation}\label{eq:pathcount}
            1+2\tau+\lambda+L_0\le K\le h-2.
\end{equation}
Only internal hubs of the hub path can belong to $\mathcal K$.

\smallskip\noindent
\emph{Four hubs.}
Write the vertices of the spine in order as $b,u,a,v,c,d$,
choosing the orientation so that $a\in\mathcal K$. Write $z,w'$
for the fixed corners at $u,v$ respectively. Thus $za=zb=s$,
$w'a=w'c=s$, $zc=w'b=t$ and $bv=uc=s$.
For the comparison of lengths we claim that
\begin{equation}\label{eq:fourpath}
                   ab=ac=uv=vd=:l,\qquad ad=s.
\end{equation}
The first equality is the reflection at $a$ used for
\eqref{eq:arcforest}. If $v\in\mathcal K$ the same reflection
at $v$ gives the remaining ones. Otherwise $K=1$ and both
terminal directions must contribute in \eqref{eq:localtwo}.
If the next vertex after $u$ at the jump belongs to $V$, the
opposite step and the two contacts of \eqref{eq:bothslots}
give \eqref{eq:fourpath} by reflection in the bases.
If it belongs to $R$, both transitions carry marks. The
projections of the two marked contacts give $vd=ab$ and $ad=s$,
then the middle opening gives $uv=ab$. These comparisons are
proved in \mcode{PathFour.equal_chords}.

Put $\rho=s/D$. By \eqref{eq:deficit} with equal angles,
and by the product of the bases in the two trapezoids,
\[
          l^2=(1-\rho)D^2,\qquad bc=ud=(1+\rho)l .
\]
Thus $\rho>0.8$ since $bc\le s$. We explain why equality $bc=s$
is necessary. Otherwise if $K=1$ both remainders in
\eqref{eq:localtwo} are zero. If $K=2$, neither end can
contribute, by the mark comparison at both interior hubs
(\mcode{PathFour.no_left_bill}), so again the remainders vanish.
The vanishing internal remainder supplies a point $y'\in Y$
using $(a,u)$, with
\[
                         y'u=s,\qquad y'v=t .
\]
No second $s$-neighbour is possible at this point. A further
$t$-neighbour would supply a point $x\ne v$ with
$bx=s$, $y'x=t$ by the comparison at the leaf $b$
(\mcode{PathFour.only_v}). In that case $by'<D-t$ and comparing
the feet of the two equal chords on the axis through $b,y'$
gives
\begin{align*}
        ux&=bc,\qquad vx=(\rho^2+2\rho)l,\\
        dx^2&=(1+\rho)^2(\rho^2+2\rho-1)^2(1-\rho)D^2 .
\end{align*}
Here $vx\ge t\ge(2\rho-1)D$ by the two-circle comparison.
For $\rho\ge0.91$ this contradicts
$(\rho^2+2\rho)^2(1-\rho)<(2\rho-1)^2$.
For $0.8<\rho<0.91$ one has
\[
                  \rho^2<(1+\rho)^2(\rho^2+2\rho-1)^2(1-\rho).
\]
For example, the difference of right and left sides factors as
$\rho^2+\rho-1$ times
\[
 0.0863274149+(0.91-\rho)(v'^4+8.11v'^3+
       22.0921v'^2+22.710131v'+6.57811441),
       \qquad v'=\rho-0.8 .
\]
Hence $dx=D$ and $x=c$ since $d$ is a leaf, forcing $bc=s$.
Thus $y'$ has only its two stated contacts. Its contribution
to $L'_Y$ is positive, which proves $bc=s$ in all cases.

We have obtained
\begin{equation}\label{eq:cubic}
             \rho^3+2\rho^2-\rho-1=0,\qquad
                       0.80193<\rho<0.80194 .
\end{equation}
The bounds follow by substitution and strict monotonicity on this
interval and its continuation for $\rho>0.8$. The two equal
cross pairs now rule out $R$ and there is a fixed corner $i$
at $c$ (\mcode{PathFour.dry_path} and \mcode{PathFour.last_corner}).
All four hubs have degree two, so $v=6$. For the distance
count we give disjoint intervals for the indicated squared
lengths divided by $D^2$.
\[
\begin{array}{@{}lrrrr@{}}
\toprule
       &uz&zw'&zv&ab\\
\midrule
\text{lower}&0.0417&0.069&0.160&0.198\\
\text{upper}&0.0419&0.075&0.162&0.1981\\
\midrule
      &iz&iw'&t&s\\
\midrule
\text{lower}&0.230&0.360&0.428&0.64308\\
\text{upper}&0.235&0.364&0.429&0.64312\\
\bottomrule
\end{array}
\]
For example $z=u+k(a+b-2u)$,
$k=uz/(2\sqrt{D^2-l^2/4})\in[0.1048,0.105]$.
For any $x$ substitute
\[
        zx^2=uz^2+ux^2-k(2D^2+2ux^2-ax^2-bx^2)
\]
and the two analogous formulas at $v,c$. Use \eqref{eq:cubic}
and $zc=t$. This gives the table, with all decimal endpoints
interpreted as rationals. Including $D$ gives $q\ge9$, hence $n\ge19$.

On the other hand, $W$ has at most six double contacts.
Only $u,c$ can support a single contact and each supports at
most one. Here is the short verification. A support $p$ other
than $u,c$ has two vertices $p_1,p_2$ at distance $l$ with
$p_1p_2=s$, using also $bd=l$. For a single contact $y'$,
both $y'p_i\le t$. Therefore
\[
       0\le\nn{p+y'-p_1-p_2}^2\le2l^2+2t^2-2s^2<0 .
\]
For $p=u$ take $(p_1,p_2)=(v,c)$ and for $p=c$ take
$(p_1,p_2)=(a,u)$. Now $pp_1=l$, $pp_2=s$, $p_1p_2=D$.
If $x,y'$ are distinct single contacts at $p$, then
$xy'>0.14D$ by Lemma~\ref{lem:pocketscale} and the table.
Expanding the square gives
\[
  0\le\nn{7p+3x+3y'-8p_1-5p_2}^2
     \le56l^2-7s^2-40D^2+78t^2-9xy'^2<0 .
\]
Thus $w\le8$. By Lemmas~\ref{lem:rim} and~\ref{lem:scount},
$n+1\le5+6+8$, the desired contradiction.

\smallskip\noindent
\emph{Five hubs.}
Write the path in order as $a,b,c,d,p,q',u'$. Here $s>0.835D$
by the angular sum at the five openings. The projection inequalities
needed are
\begin{equation}\label{eq:fiveproj}
       \sqrt3s\,r'\le A'+(r')^2\qquad(r'=\delta,\ D-s).
\end{equation}
For a terminal mark these follow by projection along the central
ray. If either bound fails, the terminal estimate in
\eqref{eq:localtwo} forces at least two members of $\mathcal K$.
The only possible pairs are $c,p$ and, up to reflection, $c,d$.
For $c,p$ compare the two corners at $d$ (\mcode{PathFive.sides}).
For $c,d$ the shared chord has square $D(D-s)$ as above.
Resolving the projections on the two equal chords gives the
bound of \mcode{JointFive.fixed_projection}. These three cases
prove \eqref{eq:fiveproj} in \mcode{FiveRun.projected}.
Taking $r'=D-s$ yields $12A'>7A$. Hence
$u+E+1\le M_H(D)+j=5$ by \mcode{Third.lock_cost}.

Let $O$ be the set of supports of $W_1$ which have no diameter
partner that is a leaf. Let $P_*$ consist of the points of
$W\setminus W_1$ having two $s$-neighbours among the supports
of $W_1$ separated by at least $s-\delta$. Put $o'=|O|$ and
$p'=|P_*|$. We use
\begin{align}
 8+u+w_2+o'&\le M_U(\delta)+J(U)+E+h_\delta,            \label{eq:fivemass}\\
 J(U)&\le2u+p',\qquad h_\delta+p'\le w_2.             \label{eq:fivecharge}
\end{align}
For \eqref{eq:fivemass}, shortest pairs in $W$ are on arcs with
a common support in $W_1$'s support set. Deduct one for each
such support and restore it only when an incident leaf uses
the support. The term $o'$ is what remains. The inequality
$M_V(\delta)\le f(L)\le E$ and $v=7+E$ give the stated form
(\mcode{FiveMin.mass}).

For \eqref{eq:fivecharge} apply \eqref{eq:fiveproj} with
$r'=\delta$ at $x\in U$. If $x$ has three shortest neighbours
in $W$, at least one of them is supported by the supports of
both the others. This follows from the vanishing of the Gram
determinant for the three planar directions, with consecutive
shortest-edge directions at least $\pi/3$ apart. The two supports
are at distance at least $s-\delta$ by the bisector comparison
in \mcode{FifthTrio.long}. Each such double contact accounts
for just one additional incidence, since it can be used by at
most one $x$. It cannot be the corner of a hub counted in
$h_\delta$. These are the injectivity and disjointness assertions
in \mcode{FiveMin.charge} and \mcode{FiveMin.joint_count}.
They apply also when $R\ne\varnothing$.

Combining the estimates with $u+E\le4$ gives
\[
        4+w_2+o'\le M_U(\delta)+h_\delta+p'\le M_U(\delta)+w_2 .
\]
Thus $u=4$, $E=0$, $v=7$, $M_U(\delta)\le5$ and $o'\le1$.
Equation~\eqref{eq:multifloor} gives $w_2\ge6+\mu_1$.
If $p'\le o'$, all five hubs must have a shortest neighbour in
$B$, with $\mu_1=0$ and both steps open. This gives $M_V(s)=6$.
All five chords are again equal and the same seven-vertex
frequency calculation as in Lemma~\ref{lem:pocketscale} excludes
this possibility. For the five-step chords the corresponding
intersection test here is \mcode{FifthEven.five}.

Finally $p'>o'$. Each support of $W_1$ is $b,q'$ or in $O$.
The pair $b,q'$ cannot itself supply both supports of a point
of $P_*$, by the two steps at the ends of the spine
(\mcode{PathFive.no_pair_owner}). Hence $o'=1$ and every
point of $P_*$ has the unique member of $O$ as a support
and also one of $b,q'$. The preceding inequalities now force
$w_2=h_\delta+p'$. Thus every multiple contact is either a
fixed corner at radial distance $\delta$ or a member of $P_*$.
The latter contacts are fixed corners at $c$ or $p$ by the
end-step comparison in \mcode{PathFive.fixed_long}. There is at
most one at each. Since $p'>1$, both occur, so neither $c$
nor $p$ is counted in $h_\delta$. This gives
$6\le w_2=h_\delta+p'\le3+2$, a contradiction.
\end{proof}

\section{Correspondence with Lean}\label{app:correspondence}
The following declarations belong to the transitive dependency
closure of the conjunction. Each link points to the corresponding
lines of the source in version~1.0.0. The names in the table are
fully qualified. The text often omits the surrounding namespace.
The references identify the point at which a result enters the
proof, and can lead to a formal argument using different intermediate
steps. A more detailed index is in \mcode{docs/proof-map.json}.

\begingroup\small
\begin{longtable}{@{}p{0.34\textwidth}p{0.63\textwidth}@{}}
\toprule Result & Lean declaration\\\midrule\endhead
The conjunction~(\ref{sec:formal}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L85052-L85055}{\nolinkurl{OMA.S_erdos_132.main}}}\\[0.75pt]
Finite theorem~(\ref{th:finite}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L77511-L77518}{\nolinkurl{Erdos132.First.erdos132_first}}}\\[0.75pt]
Limit theorem~(\ref{th:growth}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L85040-L85042}{\nolinkurl{OMA.S_erdos_132.tendsto_minRareCount_atTop}}}\\[0.75pt]
Diameter multiplicity~(\ref{lem:hp}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L626-L641}{\nolinkurl{Matematyka.Erdos132.diameter_multiplicity_le_card}}}\\[0.75pt]
Convex distance bound~(\ref{prop:altman}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L3557-L3569}{\nolinkurl{Erdos132.First.Held.altman}}}\\[0.75pt]
Common endpoint~(\ref{lem:hub}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L3571-L3586}{\nolinkurl{Erdos132.First.Hub.impossible}}}\\[0.75pt]
A frequent length~(\ref{lem:zig}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L5202-L5214}{\nolinkurl{Erdos132.First.frequent_zig}}}\\[0.75pt]
Diameter triangles~(\ref{lem:notriangle}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L5802-L5805}{\nolinkurl{Erdos132.First.Bad.no_triangle}}}\\[0.75pt]
Width of the remainder~(\ref{lem:width}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L6408-L6419}{\nolinkurl{Erdos132.First.Nonbip.width}}}\\[0.75pt]
Square~(\ref{lem:square}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L7772-L7776}{\nolinkurl{Erdos132.First.Square.impossible}}}\\[0.75pt]
Five active vertices~(\ref{lem:barefive}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L8432-L8441}{\nolinkurl{Erdos132.First.Pentagon.impossible}}}\\[0.75pt]
Double star~(\ref{lem:bridge}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L19717-L19719}{\nolinkurl{Erdos132.First.Bridge.impossible}}}\\[0.75pt]
Separated diameters~(\ref{prop:prelim}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L19725-L19726}{\nolinkurl{Erdos132.First.Top.loose}}}\\[0.75pt]
Five-cycle~(\ref{lem:five}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L22273-L22310}{\nolinkurl{Erdos132.First.Bad.no_pentagon}}}\\[0.75pt]
Long odd cycles~(\ref{lem:seven}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L29779-L29804}{\nolinkurl{Erdos132.First.Pattern.impossible}}}\\[0.75pt]
Diameter forest~(\ref{prop:forest}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L29911-L29930}{\nolinkurl{Erdos132.First.Bad.forest}}}\\[0.75pt]
Ordered bases~(\ref{lem:jumps}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L30519-L30538}{\nolinkurl{Erdos132.First.Paired.count}}}\\[0.75pt]
Frame or jump~(\ref{lem:frame}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L33718-L33730}{\nolinkurl{Erdos132.First.Third.frame}}}\\[0.75pt]
Outer count~(\ref{eq:outer}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L34167-L34181}{\nolinkurl{Erdos132.First.Third.outer_budget}}}\\[0.75pt]
Diameter frames~(\ref{prop:outerhigh}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L34388-L34401}{\nolinkurl{Erdos132.First.HighThird.frame_limit}}}\\[0.75pt]
Inner multiplicities~(\ref{lem:inner}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L36478-L36502}{\nolinkurl{Erdos132.First.Third.nodes_total}}}\\[0.75pt]
Angular sum~(\ref{eq:span}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L39487-L39497}{\nolinkurl{Erdos132.First.Top.span}}}\\[0.75pt]
Component bound~(\ref{lem:manypaths}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L46361-L46366}{\nolinkurl{Erdos132.First.HighThird.few_components}}}\\[0.75pt]
Cover bound~(\ref{lem:coverlarge}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L50839-L50842}{\nolinkurl{Erdos132.First.HighThird.small_spine}}}\\[0.75pt]
Shortest distance~(\ref{lem:pocketscale}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L53461-L53464}{\nolinkurl{Erdos132.First.HighThird.weak_min}}}\\[0.75pt]
Connectedness~(\ref{lem:disconnect}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L60989-L60998}{\nolinkurl{Erdos132.First.HighThird.connected}}}\\[0.75pt]
Four hubs~(\ref{lem:fourfive}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L63059-L63062}{\nolinkurl{Erdos132.First.HighThird.not_four}}}\\[0.75pt]
Five hubs~(\ref{lem:fourfive}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L65248-L65252}{\nolinkurl{Erdos132.First.HighThird.not_five}}}\\[0.75pt]
Three hubs~(\ref{lem:threepath}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L65292-L65298}{\nolinkurl{Erdos132.First.HighThird.hubs_eq_three}}}\\[0.75pt]
Algebraic elimination~(\ref{lem:wet}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L65842-L65845}{\nolinkurl{Erdos132.First.WetEq.impossible}}}\\[0.75pt]
No inner second length~(\ref{lem:wet}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L65925-L65928}{\nolinkurl{Erdos132.First.HighThird.dry}}}\\[0.75pt]
Larger third distance~(\ref{prop:large}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L69765-L69767}{\nolinkurl{Erdos132.First.HighThird.impossible}}}\\[0.75pt]
No fixed corner~(\ref{lem:isolation}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L33448-L33454}{\nolinkurl{Erdos132.First.LowThird.no_fixed}}}\\[0.75pt]
Isolated edges~(\ref{eq:isolation}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L33476-L33481}{\nolinkurl{Erdos132.First.LowThird.isolation}}}\\[0.75pt]
Retained pairs~(\ref{eq:lowrows}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L72252-L72258}{\nolinkurl{Erdos132.First.LowThird.pay_sum}}}\\[0.75pt]
Residual terms~(\ref{eq:invoice}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L72942-L72959}{\nolinkurl{Erdos132.First.LowThird.invoice}}}\\[0.75pt]
Paired jumps~(\ref{eq:lowpair}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L73792-L73812}{\nolinkurl{Erdos132.First.Jump.low_pair}}}\\[0.75pt]
Sum over diameters~(\ref{eq:residual}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L74994-L75001}{\nolinkurl{Erdos132.First.LowThird.after_ends}}}\\[0.75pt]
Middle contact~(\ref{lem:mid}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L75666-L75678}{\nolinkurl{Erdos132.First.LowArc.margin_two}}}\\[0.75pt]
Short contact arcs~(\ref{lem:wide}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L76046-L76057}{\nolinkurl{Erdos132.First.LowWide.impossible}}}\\[0.75pt]
Excluding a diameter~(\ref{lem:nodiameter}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L76705-L76717}{\nolinkurl{Erdos132.First.LowDiameter.impossible}}}\\[0.75pt]
Remaining contacts~(\ref{sec:small}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L76946-L76949}{\nolinkurl{Erdos132.First.LowSparse.limit}}}\\[0.75pt]
Final count~(\ref{eq:smallfinal}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L77126-L77140}{\nolinkurl{Erdos132.First.LowThird.short_bill}}}\\[0.75pt]
Six outer points~(\ref{prop:small}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L77332-L77333}{\nolinkurl{Erdos132.First.LowThird.outer_pins}}}\\[0.75pt]
Terminal contradiction~(\ref{sec:finish}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L77480-L77503}{\nolinkurl{Erdos132.First.LowThird.impossible}}}\\[0.75pt]
Convex layers~(\ref{lem:chain}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L83469-L83529}{\nolinkurl{OMA.Local132ConvexLayers.rare_ge_of_small_peel}}}\\[0.75pt]
Chain density~(\ref{lem:chain}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L83631-L83656}{\nolinkurl{OMA.S_erdos_132.acute_chain_of_thick_layers}}}\\[0.75pt]
Grid incidence bound~(\ref{lem:cells}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L80517-L80560}{\nolinkurl{Erdos132.circle_grid_incidence}}}\\[0.75pt]
Two projections~(\ref{lem:projection}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L80574-L80600}{\nolinkurl{Erdos132.projection_pair_cap}}}\\[0.75pt]
Finite translates~(\ref{lem:tables}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L80647-L80718}{\nolinkurl{Erdos132.translated_table_overlap}}}\\[0.75pt]
Table comparison~(\ref{eq:divide}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L80806-L80819}{\nolinkurl{Erdos132.compare_finite_tables}}}\\[0.75pt]
Circle occupancy~(\ref{prop:circles}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L82446-L82449}{\nolinkurl{Erdos132.finite_circle_occupancy}}}\\[0.75pt]
Two circles~(\ref{prop:twocircles}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L84184-L84250}{\nolinkurl{Erdos132.two_circles_input}}}\\[0.75pt]
Matching triples~(\ref{lem:affine}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L77941-L77959}{\nolinkurl{Erdos132.three_matches}}}\\[0.75pt]
Conic rigidity~(\ref{lem:conic}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L78279-L78321}{\nolinkurl{Erdos132.conic_affine_rigidity}}}\\[0.75pt]
Noncircular conics~(\ref{prop:locus}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L82504-L82535}{\nolinkurl{Erdos132.acute_noncircle_sparsity}}}\\[0.75pt]
Rank variation~(\ref{eq:variation}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L81964-L81979}{\nolinkurl{Erdos132.RankTable.corner}}}\\[0.75pt]
Small products~(\ref{lem:products}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L78721-L78789}{\nolinkurl{Erdos132.small_products}}}\\[0.75pt]
Common centre~(\ref{prop:centre}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L81499-L81554}{\nolinkurl{Erdos132.common_centre}}}\\[0.75pt]
Dyadic width~(\ref{sec:motions}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L84480-L84550}{\nolinkurl{Erdos132.chosenScale}}}\\[0.75pt]
Contradiction at scale~(\ref{sec:motions}) & {\small\href{https://github.com/shijc25/erdos-132/blob/v1.0.0/Erdos132.lean\#L84902-L84928}{\nolinkurl{Erdos132.section8}}}\\[0.75pt]
\bottomrule
\end{longtable}
\endgroup

\raggedbottom
\section*{Acknowledgements and use of AI tools}
The author thanks the Lean and Mathlib contributors and the authors
credited in Section~\ref{sec:formal}. OpenAI ChatGPT and Codex were
used extensively in the research, formalization, verification and
writing. These systems generated substantial parts of the arguments,
code and manuscript under the author's direction. The author takes
responsibility for the work.

\clearpage
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}